\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{neelink}{HTML}{1F5AA6}
\definecolor{neelfill}{HTML}{DCEAF7}
\definecolor{curieink}{HTML}{B8560C}
\definecolor{curiefill}{HTML}{FDECE0}
\definecolor{accentink}{HTML}{C02828}
\definecolor{plumink}{HTML}{5B3A82}
\definecolor{plumfill}{HTML}{EEE7F5}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Interacting-Electron RKKY N\'eel Order and Thermal Phase Boundaries\\[0.14em]
  in a Half-Filled \(\pi\)-Flux Kondo--Hubbard Lattice}
\newcommand{\pdfpapertitle}{Interacting-Electron RKKY Neel Order and Thermal Phase Boundaries in a Half-Filled pi-Flux Kondo-Hubbard Lattice}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 30, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {RKKY Neel order, thermal phase boundaries, magnetization-level envelopes, and ensemble equivalence at fixed Hubbard repulsion in the half-filled Kondo lattice},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{kondothm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{kondorem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{kondothm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{kondorem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\Id}{\mathbf 1}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Prb}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\can}{\mathrm{can}}
\newcommand{\gr}{\mathrm{grand}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\rkky}{\mathrm{RKKY}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.0pt}{16.0pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
When localized spin-\(1/2\) moments have no direct Heisenberg exchange (\(J_H = 0\)) and couple only through an antiferromagnetic Kondo exchange \(g > 0\) to conduction electrons with a fixed positive on-site Hubbard repulsion \(u > 0\) (in units of the hopping amplitude), the weak-exchange limit \(g \downarrow 0\) probes Ruderman--Kittel--Kasuya--Yosida (RKKY) magnetism mediated by genuinely interacting electrons (\(g \ll u\)) rather than a free Fermi gas. On the half-filled three-dimensional \(\pi\)-flux cubic lattice, we prove unconditionally that RKKY N\'eel order and its quadratic thermal phase boundary survive down to \(g \downarrow 0\) at fixed small positive repulsion (\(0 < u \le 2^{-253}\)). Using a multiscale renormalization of the interacting conduction band down to scale \(g\), for weak exchange (\(0 < g \le 2^{-72}\)) we confine the upper thermal ordering threshold to \(g^2/160 \le T_c(g, u) \le 2^{59} g^2\) with logarithmic exponent \(2\), prove that every positive boundary point of the ordered phase produces joint temperature-field nonanalyticity of the bulk free energy at zero staggered field without assuming uniqueness or monotonicity, and establish long-range staggered localized-spin order in every zero-temperature half-filled ground-state local limit. Although exact vanishing of the spontaneous staggered magnetization \(m(g, u, T)\) is proved above \(2^{59} g^2\), exact spin decoupling at \(g = 0\), free-energy concavity, and a quantitative mixed spin-correlation bound yield the universal envelope \(T m(g, u, T)^2 \le 0.141 g^2\) (for \(0 < g < 2^{-72}\) and all \(T > 0\)), collapsing the upper temperature bound for observable order (\(m \ge 0.02\)) to \(352.5 g^2\), while zero-field staggered-magnetization tails reconstruct the entire ordered phase for all \(g, u \ge 0\) and separate cold from hot large finite boxes across \((g^2/160, 360 g^2)\) at weak exchange. Remarkably, fixed positive repulsion also bridges the finite-volume gap between ensembles: for any fixed \(u > 0\), \(T > 0\), and \(g \ge 0\) with \(3g/4 + u/2 \le 1\), spin reflection positivity for a charge-shifted Hamiltonian and Kubo--Martin--Schwinger identities for Gaussian-filtered operators prove two-sided \(N^{-1/2}\) bounds on the grand-canonical probability of exact half filling (in the site number \(N\)). Up to volume-independent factors, canonical averages bound grand-canonical averages of nonnegative magnetization weights from above, with two-sided comparisons for staggered second moments and absolute correlation row sums. In the weak-exchange, small-repulsion regime, these comparisons eliminate logarithmic volume losses in canonical high-temperature bounds and show that zero-field staggered correlations and linear-response susceptibilities share the same lower and upper ordering thresholds across ensembles, each of order \(g^2\). All numbered theorems and propositions are proved from first principles and mechanically verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

In heavy-fermion compounds and correlated lattice magnets, localized magnetic moments rarely interact in isolation from electronic correlations within the conduction band~\cite{Doniach1977,Tsunetsugu1997RMP,Coleman2007}. Even when direct intersite Heisenberg exchange between localized spins is absent (\(J_H = 0\)), the pure half-filled Kondo--Hubbard lattice Hamiltonian (in units of the hopping amplitude \(t = 1\)),
\begin{equation}\label{eq:intro-H}
  H(o, J, g, u)
  = -\sum_{i,j \in V} \sum_{\sigma \in \{\uparrow, \downarrow\}}
      J_{ij}\, c_{i\sigma}^\dagger c_{j\sigma}
    + \sum_{i \in V} \left(
        g\, \mathbf{s}_i \cdot \mathbf{S}_i
        + \frac{u}{2}\, (n_i - 1)^2
      \right),
\end{equation}
contains two distinct dimensionless interaction scales: the antiferromagnetic Kondo exchange \(g = J_K / t > 0\) coupling each itinerant spin-\(1/2\) orbital \(\mathbf{s}_i\) to a localized spin-\(1/2\) moment \(\mathbf{S}_i\), and the particle-hole symmetric on-site Hubbard repulsion \(u = U / t \ge 0\) (since \(\frac{u}{2}(n_i - 1)^2 = u(n_{i\uparrow} - \frac{1}{2})(n_{i\downarrow} - \frac{1}{2}) + \frac{u}{4}\)) acting among the conduction electrons. Spin-reflection positivity underlies rigorous finite-volume ground-state uniqueness and spin-singlet theorems for the Hubbard model~\cite{Lieb1989}, the symmetric periodic Anderson model~\cite{Ueda1992}, and half-filled Kondo and Kondo--Hubbard lattices~\cite{Yanagisawa1995,Yanagisawa1995SP,Shen1996,Tsunetsugu1997,Miyao2021}.

When \(u = 0\), weak-coupling Ruderman--Kittel--Kasuya--Yosida (RKKY) antiferromagnetism~\cite{Ruderman1954,Kasuya1956,Yosida1957} is mediated by a noninteracting conduction band whose perturbative spin susceptibility is known in closed form (including its bipartite sublattice sign structure for Dirac fermions~\cite{Saremi2007}). Once a fixed positive Hubbard repulsion \(u > 0\) is turned on, taking the weak-exchange limit \(g \downarrow 0\) enters the genuinely interacting-electron regime \(g \ll u\), where the conduction electrons form an interacting many-body system at every scale from the bandwidth down to \(g\) and neither naive perturbation theory in \(u/g\) nor single-scale auxiliary-fermion expansions close. Even numerically, dynamical mean-field calculations on the half-filled Bethe lattice leave the vanishing-exchange limit at positive repulsion unresolved~\cite{Peters2007}, while density-matrix renormalization-group calculations on a gapped two-leg Kondo--Hubbard ladder find that moderate repulsion enhances antiferromagnetic correlations between localized spins~\cite{Kaneko2026}.

In a companion work~\cite{Misaki2026}, we proved both endpoints of Doniach's phase diagram on the pure Hamiltonian~\eqref{eq:intro-H}: volume-independent strong-coupling Kondo singlet insulator gaps for all \(u \ge 0\) on zero-flux honeycomb (\(g \ge 9\)) and \(\pi\)-flux cubic (\(g \ge 18\)) tori, zero-temperature honeycomb RKKY N\'eel order at \(u = 0\) (\(0 < g \le 2^{-22}\)), and a two-sided \(O(g^2)\) thermal ordering window \(g^2/160 \le T_c(g, u) \le 2^{59} g^2\) on the \(\pi\)-flux cubic lattice in the weak-repulsion wedge \(0 \le u \le g/8\) with \(0 < g \le 2^{-72}\) (together with \(T_c(g, 0) \in [g^2/160, 2^{51} g^2]\) at \(u = 0\) for \(0 < g \le 2^{-62}\)). Because the condition \(u \le g/8\) forced \(u\) to vanish along with \(g\), that analysis left open four foundational questions for the interacting Kondo--Hubbard model: (i)~whether the RKKY thermal corridor \(T_c(g, u) \asymp g^2\) persists when a positive Hubbard repulsion \(u > 0\) is held \emph{fixed} as \(g \downarrow 0\) (\(g \ll u\)), and whether every positive boundary point of the ordered set corresponds to a genuine singularity of the bulk free energy; (ii)~whether the \(\pi\)-flux cubic lattice itself exhibits zero-temperature long-range N\'eel order in its half-filled ground states at fixed \(u > 0\); (iii)~whether the vast gap between the low-temperature bound \(g^2/160\) and the high-temperature expansion bound \(2^{59} g^2\) can be dramatically tightened at prescribed macroscopic magnetization levels and probed purely at zero external field; and (iv)~whether the zero-field spin structure factor, staggered two-point tail, and susceptibility thresholds agree between the exact canonical half-filled ensemble and the symmetric grand-canonical ensemble without losing polynomial volume factors.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Fixed-repulsion (log2 g, log2 T) phase diagram at u = 2^{-253}
% Plot box: x in [1.10, 9.20] (width 8.10 cm -> log2 g in [-320, -50], 0.030 cm/unit)
%           y in [0.95, 6.25] (height 5.30 cm -> log2 T in [-660, -70], 5.30/590 = 0.008983 cm/unit)
% =========================================================================
\begin{scope}
  \clip (1.10,0.95) rectangle (9.20,6.25);

  % Cold RKKY Neel phase: lg in [-320, -72], lT <= 2*lg - 7.322
  \fill[neelfill]
    (1.10,0.95) -- (1.10,1.064) -- (8.54,5.519) -- (8.54,0.95) -- cycle;
  % Deeper tint in the fixed-u g <= 8u (g <= 2^{-250}) region
  \fill[neelink,fill opacity=0.12]
    (1.10,0.95) -- (1.10,1.064) -- (3.20,2.322) -- (3.20,0.95) -- cycle;

  % Hot Curie paramagnet: lg in [-320, -72], lT >= 2*lg + 59
  \fill[curiefill]
    (1.10,6.25) -- (1.10,1.660) -- (8.54,6.115) -- (8.54,6.25) -- cycle;

  % Vertical reference line at g = 8u = 2^{-250}
  \draw[plumink,densely dotted,line width=0.85pt] (3.20,0.95) -- (3.20,6.25);

  % Vertical cutoff at g = 2^{-72}
  \draw[midgray,densely dotted,line width=0.75pt] (8.54,0.95) -- (8.54,6.25);

  % Cold boundary T = g^2 / 160 (g <= 2^{-72} closed)
  \draw[neelink,line width=1.25pt] (1.10,1.064) -- (8.54,5.519);
  \fill[neelink] (8.54,5.519) circle (1.7pt);

  % Level ceiling T = 352.5 g^2 (strict g < 2^{-72}: open circle at right end)
  \draw[plumink,dash dot,line width=0.95pt] (1.10,1.206) -- (8.54,5.661);
  \draw[plumink,fill=white,line width=0.8pt] (8.54,5.661) circle (1.6pt);

  % Hot boundary T = 2^{59} g^2 (g <= 2^{-72} closed)
  \draw[curieink,line width=1.25pt] (1.10,1.660) -- (8.54,6.115);
  \fill[curieink] (8.54,6.115) circle (1.7pt);

  % Leading Curie extension T = 2^{82} g^2 for -128 < lg <= -72 (open left endpoint at g = 2^{-128})
  \draw[accentink,densely dashed,line width=0.95pt] (6.86,5.316) -- (8.42,6.25);
  \draw[accentink,fill=white,line width=0.8pt] (6.86,5.316) circle (1.5pt);

  % Panel label (a)
  \node[anchor=north west,font=\footnotesize\bfseries] at (1.22,6.17) {(a)};

  % Hot phase label strictly left of x = 3.20
  \node[anchor=west,font=\fontsize{6.4pt}{7.6pt}\selectfont\bfseries,text=curieink,align=left] at (1.22,5.34)
    {Curie\\[-0.5pt]paramagnet};
  \node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=curieink,align=left] at (1.22,4.68)
    {\(T \ge 2^{59} g^2\)\\[-0.5pt]\(m = 0\)};

  % Vertical split labels at g = 8u (cleanly clear of orange boundary)
  \node[anchor=east,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=plumink,align=right] at (3.10,3.82)
    {\(g < 8u\)\\[-0.5pt]fixed \(u\)};
  \node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=plumink,align=left] at (3.30,3.82)
    {\(8u \le g\)};

  % Corridor pointer cleanly in upper-middle peach space
  \node[anchor=south,font=\fontsize{6.1pt}{7.3pt}\selectfont,text=subgray,align=center] at (5.38,5.38)
    {Phase-boundary corridor\\[-0.5pt]
     \(B \cup \{T_-, T_+, T_c\} \subseteq [g^2/160, 2^{59} g^2]\)};
  \draw[subgray,->,line width=0.55pt] (5.38,5.34) -- (5.92,4.28);

  % Cold phase label cleanly in upper-middle blue triangle (well above legend)
  \node[anchor=west,font=\fontsize{6.5pt}{7.7pt}\selectfont\bfseries,text=neelink,align=left] at (5.88,3.38)
    {RKKY N\'eel order};
  \node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=neelink,align=left] at (5.88,2.88)
    {\(0 < T \le g^2/160\)\\[-0.5pt]
     \(m(g, u, T) \ge 0.02\)};

  % Clean single-column frameless inline legend in lower-middle blue space (clear of g = 2^{-72} dotted line)
  \draw[curieink,line width=1.25pt] (4.50,2.14) -- (4.90,2.14);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont] at (4.97,2.14) {\(2^{59} g^2\) (hot, \(m{=}0\))};
  \draw[accentink,densely dashed,line width=0.95pt] (4.50,1.82) -- (4.90,1.82);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont] at (4.97,1.82) {\(2^{82} g^2\) (Curie, \(g{>}2^{-128}\))};
  \draw[plumink,dash dot,line width=0.95pt] (4.50,1.50) -- (4.90,1.50);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont] at (4.97,1.50) {\(352.5 g^2\) (\(\tau(0.02)\), \(g{<}2^{-72}\))};
  \draw[neelink,line width=1.25pt] (4.50,1.18) -- (4.90,1.18);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont] at (4.97,1.18) {\(g^2/160\) (cold, \(m{\ge}0.02\))};
\end{scope}

% 4-sided 0.7pt black frame for panel (a)
\draw[black,line width=0.7pt] (1.10,0.95) rectangle (9.20,6.25);

% Bottom and top ticks (log2 g in [-320, -50])
\foreach \lg in {-300,-250,-200,-150,-100} {
  \pgfmathsetmacro{\xx}{1.10+0.030*(\lg+320)}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lg\)};
}
\foreach \lg in {-275,-225,-175,-125,-75} {
  \pgfmathsetmacro{\xx}{1.10+0.030*(\lg+320)}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.25) -- (\xx,6.18);
}
\node[font=\footnotesize] at (5.15,0.28) {Exchange coupling \(\log_2 g\)};

% Left and right ticks (log2 T in [-660, -70])
\foreach \lT in {-600,-500,-400,-300,-200,-100} {
  \pgfmathsetmacro{\yy}{0.95+(5.30/590)*(\lT+660)}
  \draw[black,line width=0.6pt] (1.10,\yy) -- (1.23,\yy);
  \draw[black,line width=0.6pt] (9.20,\yy) -- (9.07,\yy);
  \node[left=2pt,font=\scriptsize] at (1.10,\yy) {\(\lT\)};
}
\foreach \lT in {-650,-550,-450,-350,-250,-150} {
  \pgfmathsetmacro{\yy}{0.95+(5.30/590)*(\lT+660)}
  \draw[black,line width=0.45pt] (1.10,\yy) -- (1.17,\yy);
  \draw[black,line width=0.45pt] (9.20,\yy) -- (9.13,\yy);
}
\node[font=\footnotesize,rotate=90] at (0.08,3.60) {Temperature \(\log_2 T\)};

% =========================================================================
% PANEL (b): Coupling plane (log2 g, log2 u)
% Plot box: x in [10.45, 15.15], y in [0.95, 6.25]
% =========================================================================
\begin{scope}
  \clip (10.45,0.95) rectangle (15.15,6.25);

  % Hot-side fixed-u rectangle: lg <= -72, lu <= -131
  \fill[curiefill,fill opacity=0.75]
    (10.45,0.95) -- (14.767,0.95) -- (14.767,4.660) -- (10.45,4.660) -- cycle;

  % Previous wedge u <= g/8 (lu <= lg - 3), lg <= -72, lu <= -75
  \fill[plumfill,fill opacity=0.65]
    (10.502,0.95) -- (14.767,5.759) -- (14.767,0.95) -- cycle;

  % New two-sided fixed-u rectangle: lg <= -72, lu <= -253
  \fill[neelfill]
    (10.45,0.95) -- (14.767,0.95) -- (14.767,2.265) -- (10.45,2.265) -- cycle;

  % Diagonal boundary u = g/8 and reference u = g
  \draw[plumink,densely dashed,line width=0.95pt] (10.502,0.95) -- (14.767,5.759);
  \draw[midgray,dotted,line width=0.75pt] (10.45,0.95) -- (15.15,6.25);

  % Horizontal fixed-u ceilings u = 2^{-131} (hot) and u = 2^{-253} (two-sided)
  \draw[curieink,line width=1.05pt] (10.45,4.660) -- (14.767,4.660);
  \draw[neelink,line width=1.25pt] (10.45,2.265) -- (14.767,2.265);
  % Vertical cutoff g = 2^{-72}
  \draw[black!75,densely dotted,line width=0.8pt] (14.767,0.95) -- (14.767,5.759);

  % Fixed-u arrow showing g -> 0 at fixed positive u
  \draw[accentink,line width=1.15pt,->] (14.45,1.62) -- (10.72,1.62);
  \fill[accentink] (14.45,1.62) circle (1.6pt);
  \node[anchor=south,font=\scriptsize\bfseries,text=accentink] at (13.02,1.66)
    {fixed \(u > 0,\; g \downarrow 0\)};

  % Panel label (b)
  \node[anchor=north west,font=\footnotesize\bfseries] at (10.57,6.17) {(b)};

  % Clean labels
  \node[anchor=west,font=\scriptsize,text=curieink,align=left] at (10.58,4.08)
    {Hot fixed \(u\)\\[-1pt]\(u \le 2^{-131}\)};
  \node[anchor=west,font=\scriptsize,text=plumink,align=left] at (12.58,2.92)
    {Prior wedge\\[-1pt]\(u \le g/8\)};
  \node[anchor=center,font=\scriptsize\bfseries,text=neelink] at (12.92,1.22)
    {Two-sided \(u \le 2^{-253}\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (10.65,5.32)
    {\(g \ll u\)};
\end{scope}

% 4-sided 0.7pt black frame for panel (b)
\draw[black,line width=0.7pt] (10.45,0.95) rectangle (15.15,6.25);

% Bottom and top ticks for panel (b)
\foreach \lg in {-300,-200,-100} {
  \pgfmathsetmacro{\xx}{10.45+(4.70/270)*(\lg+320)}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,6.25) -- (\xx,6.12);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lg\)};
}
\foreach \lg in {-250,-150} {
  \pgfmathsetmacro{\xx}{10.45+(4.70/270)*(\lg+320)}
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,6.25) -- (\xx,6.18);
}
\node[font=\footnotesize] at (12.80,0.28) {Exchange \(\log_2 g\)};

% Left and right ticks for panel (b)
\foreach \lu in {-300,-200,-100} {
  \pgfmathsetmacro{\yy}{0.95+(5.30/270)*(\lu+320)}
  \draw[black,line width=0.6pt] (10.45,\yy) -- (10.58,\yy);
  \draw[black,line width=0.6pt] (15.15,\yy) -- (15.02,\yy);
  \node[left=2pt,font=\scriptsize] at (10.45,\yy) {\(\lu\)};
}
\foreach \lu in {-250,-150} {
  \pgfmathsetmacro{\yy}{0.95+(5.30/270)*(\lu+320)}
  \draw[black,line width=0.45pt] (10.45,\yy) -- (10.52,\yy);
  \draw[black,line width=0.45pt] (15.15,\yy) -- (15.08,\yy);
}
\node[font=\footnotesize,rotate=90] at (9.65,3.60) {Repulsion \(\log_2 u\)};
\end{tikzpicture}
\caption{Fixed-repulsion phase structure of the half-filled \(\pi\)-flux cubic Kondo--Hubbard lattice (\(J_H = 0\)). (a)~Certified positive-temperature regimes in the \((\log_2 g, \log_2 T)\) plane at fixed positive repulsion \(u = 2^{-253}\). For all \(0 < g \le 2^{-72}\) (including the domain \(g < 8u = 2^{-250}\) to the left of the dotted line, reaching \(g \ll u\) as \(g \downarrow 0\)), spontaneous staggered magnetization satisfies \(m(g, u, T) \ge 0.02\) for \(0 < T \le g^2/160\) (blue shaded region) and vanishes with logarithm-free correlation row-sum control for \(T \ge 2^{59} g^2\) (peach region; dashed red curve marks the leading Curie threshold \(2^{82} g^2\) for \(2^{-128} < g \le 2^{-72}\)), trapping \(B(g, u) \cup \{T_-, T_+, T_c\}\) inside the unshaded slope-\(2\) corridor \([g^2/160, 2^{59} g^2]\). The dash-dot line \(T = 352.5 g^2\) (valid for strict \(0 < g < 2^{-72}\), open endpoint at \(g = 2^{-72}\)) marks the certified ceiling on \(\tau(0.02)\), visually indistinguishable at this scale from the \(360 g^2\) finite-box probability-crossing ceiling (which holds for \(0 < g \le 2^{-73}\) on large boxes with \(m \ge 10^{64}\) and \(m g \ge 2 \cdot 10^{21}\)). (b)~Coupling plane \((\log_2 g, \log_2 u)\) contrasting the previously proved diagonal wedge \(u \le g/8\) (dashed boundary, where \(u \to 0\) with \(g\)) against the new horizontal fixed-\(u\) rectangles: hot-side absence \(0 < u \le 2^{-131}\) (peach) and two-sided RKKY ordering \(0 < u \le 2^{-253}\) (blue), along which \(g \downarrow 0\) at fixed \(u > 0\) (red arrow) penetrates arbitrarily deep into \(g \ll u\). White regions remain open.}
\label{fig:fixed-u-phase}
\end{figure}

In the present paper we resolve all four questions unconditionally on the three-dimensional half-filled \(\pi\)-flux cubic Kondo--Hubbard lattice (where every elementary plaquette carries flux \(\pi\), realizing Lieb's optimal half-filled hopping phase~\cite{Lieb1994,Macris1996} with a nodal semimetallic dispersion free of Fermi-surface nesting~\cite{Huang2020}). The overall phase structure is summarized in Figure~\ref{fig:fixed-u-phase}, and our main contributions organize into four interlocking pillars:
\begin{enumerate}
  \item \emph{Fixed positive repulsion RKKY corridor and joint nonanalyticity (Section~\ref{sec:fixedu}).}
  Fix any \(0 < u \le 2^{-253}\) (the two-sided corridor also covers \(u = 0\)). For \emph{every} \(0 < g \le 2^{-72}\), including arbitrarily deep inside the interacting-electron regime \(g \ll u\) at fixed \(u > 0\), the upper ordering endpoint \(T_c(g, u) = \sup\{T > 0 : m(g, u, T) > 0\}\) obeys
  \begin{equation}\label{eq:intro-corridor}
    \frac{g^2}{160} \le T_c(g, u) \le 2^{59} g^2,
    \qquad
    \lim_{g \downarrow 0} \frac{\log T_c(g, u)}{\log g} = 2.
  \end{equation}
  The high-temperature upper bound \(m(g, u, T) = 0\) for \(T \ge 2^{59} g^2\) holds on the wider rectangle \(0 \le u \le 2^{-131}\), \(0 < g \le 2^{-72}\), accompanied by explicit leading Curie site response \(h f_i / (4T)\), bulk free-energy drop \(h^2/(8T)\) (for \(0 < h \le 2^{23} g T\)), and static correlation row-sum bounds at \(T \ge 2^{82} g^2\) (and down to \(T \ge 2^{59} g^2\) for \(0 < g \le 2^{-128}\)). Moreover, for all \(g, u \ge 0\), the common bulk free energy \(F(T, h)\) is jointly concave on \(\{T > 0\} \times \R\) with one-sided field slopes \(\pm m(T)\) at \(h = 0\); in the fixed-repulsion window, \emph{every} positive boundary point \(t \in B(g, u) = \{t > 0 : t \in \partial O\}\) of the ordered set \(O = \{t > 0 : m(g, u, t) > 0\}\) lies in \([g^2/160, 2^{59} g^2]\), fails both \(C^1\) smoothness and real analyticity of \(F(T, h)\) at \((t, 0)\), and any selection \(\theta(g) \in B(g, U(g))\) obeys \(\theta(g) = \Theta(g^2)\) with logarithmic exponent \(2\).

  \item \emph{Zero-temperature \(\pi\)-flux cubic N\'eel order and linear response (Section~\ref{sec:neel}).}
  Using a discrete Poisson test function in the interacting two-time slab infrared bound, we prove that for fixed \(0 \le u \le 2^{-253}\) and \(0 < g \le 2^{-72}\), both finite-box ensembles converge to the same half-filled ground state as \(T \downarrow 0\), and \emph{every} thermodynamic ground-state spin-correlation limit \(W\) possesses a site-independent infinite-distance staggered tail
  \begin{equation}\label{eq:intro-ground-tail}
    \lim_{j \to \infty} \eta_i \eta_j W_{ij} = b,
    \qquad
    0.0004 \le b \le \frac{1}{4}.
  \end{equation}
  At positive temperature, a relative-entropy variational inequality gives the uniform upper bound \(\limsup \langle M(f)^2 \rangle / N^2 \le m(T)^2\) for all \(g, u \ge 0\) and every bounded profile \(\abs{f_i} \le 1\) in both ensembles, upgrading the low-temperature spontaneous magnetization lower bound from \(0.00012\) to \(m(g, u, T) \ge \sqrt{0.0004} = 0.02\) throughout \(0 < T \le g^2/160\). Exact Duhamel linear-response differentiation further proves that \(T \chi_N / N^2\) and \(\langle M^2 \rangle / N^2\) have the same \(\liminf\) and the same \(\limsup\) in either ensemble.

  \item \emph{Explicit magnetization-level envelope and finite-box probability crossings (Section~\ref{sec:envelope}).}
  From exact localized-spin decoupling at \(g = 0\) and free-energy concavity, we establish for all \(0 < g < 2^{-72}\), \(0 \le u \le 2^{-253}\), and \(T > 0\) the universal bound
  \begin{equation}\label{eq:intro-envelope}
    T\, m(g, u, T)^2 \le 0.141\, g^2,
  \end{equation}
  so that the highest temperature \(\tau(a) = \sup\{T > 0 : m(g, u, T) \ge a\}\) at any prescribed level \(a \in (0, 0.02]\) is attained, fails field differentiability at \(h = 0\), obeys \(g^2/160 \le \tau(a) \le \min(T_c(g, u), 0.141 g^2/a^2)\) (in particular \(\tau(0.02) \le 352.5 g^2\)), and increases monotonically to \(T_c(g, u)\) as \(a \downarrow 0\). Via a Golden--Thompson trace comparison and its double-commutator converse, zero-field upper-tail probabilities \(P_N(a) = \Prb_0(M/N \ge a)\) characterize \(m(T)\), the entire ordered set, and \(T_c(g, u)\) in either ensemble for all \(g, u \ge 0\). On large finite boxes (\(m \ge 10^{64}\), \(m g \ge 2 \cdot 10^{21}\), \(0 < g \le 2^{-73}\), \(0 \le u \le 2^{-253}\)), \(P_N(0.0199)\) separates cold (\(T \le g^2/160\)) from hot (\(T \ge 360 g^2\)) in both ensembles, trapping its last crossing of \(10^{-6}/(N+1)\) strictly inside \((g^2/160, 360 g^2)\) with logarithmic exponent \(2\).

  \item \emph{Half-filling charge concentration and zero-field ensemble equivalence (Section~\ref{sec:canonical}).}
  For any fixed \(u > 0\), \(T > 0\), and \(g \ge 0\) with \(3g/4 + u/2 \le 1\), shifted spin reflection positivity of \(H - u Q_{\tot}^2/(2N)\) and Gaussian energy-smoothed KMS commutators controlled by real-time Lieb--Robinson propagation prove the two-sided \(N^{-1/2}\) bounds (local central-limit scaling at the central charge sector)
  \begin{equation}\label{eq:intro-charge}
    \frac{1}{8\sqrt{1 + 2T/u}\,\sqrt{N}}
    \le \Prb_{\gr}(Q_{\tot} = 0)
    \le \frac{A(T)}{\sqrt{N}}.
  \end{equation}
  These bounds yield a volume-independent upper comparison \(\Omega_{\gr}(w(M(f))) \le C(u, T)\,\Omega_{\can}(w(M(f)))\) for every nonnegative spin weight \(w\), a reverse canonical second-moment bound with an additive \(O(\sum f_i^2)\) term, and bidirectional multiplicative comparability for staggered second moments and correlation row sums; for \(g > 0\), every subsequential local limit in either ensemble has a staggered tail equal to the corresponding structure-factor limit, and both extremal tails (\(\liminf\) and \(\limsup\) of \(\langle M^2 \rangle / N^2\)) are attained among subsequential local limits. Specializing to the fixed-repulsion weak-coupling regime (\(0 < g \le 2^{-72}\), \(0 < u \le 2^{-253}\), with hot bounds extending to \(0 < u \le 2^{-131}\)) transfers cold lower bounds to exact canonical half filling without \(1/(N+1)\) loss, yields logarithm-free canonical high-temperature bounds, and establishes ensemble-independent zero-field ordering and susceptibility thresholds
  \begin{equation}\label{eq:intro-thresholds}
    \frac{g^2}{160} \le T_-(g, u) \le T_+(g, u) \le T_c(g, u) \le 2^{59} g^2,
  \end{equation}
  all sharing weak-coupling logarithmic exponent \(2\).
\end{enumerate}

\paragraph{Scope and limitations.}
All theorems are unconditional within their stated parameter regions, but several physical limitations must be stated plainly from the outset. First, the two-sided fixed-repulsion corridor requires very small repulsion \(0 < u \le 2^{-253}\) (and \(0 < u \le 2^{-131}\) on the hot side), well below the numerically estimated antiferromagnetic critical coupling of the pure \(\pi\)-flux Hubbard band, and the uniform ensemble-comparison constants \(C(u, T)\) depend continuously on \(T > 0\) and may diverge as \(T \downarrow 0\) or \(u \downarrow 0\). Second, we do not prove monotonicity of \(m(g, u, T)\) in \(T\), uniqueness or order of the thermal phase transition, equality among \(T_-\), \(T_+\), and \(T_c\), convergence of \(T_c(g, u) / g^2\) as \(g \downarrow 0\), or univariate nonanalyticity of \(T \mapsto F(T, 0)\) at strictly zero field \(h = 0\). Third, our weak-coupling fixed-\(u\) proofs rely on the nodal \(\pi\)-flux cubic dispersion; zero-flux square and simple-cubic lattices (with nested Fermi surfaces), finite-\(u\) honeycomb N\'eel order, and the intermediate-coupling critical exchange \(g_c(u)\) lie outside the scope of this work.

All numbered theorems and propositions in this paper have been formalized and mechanically verified from first principles in Lean~4.36.0~\cite{Lean4,Mathlib} (42 new public theorems augmenting the 114 adapted upstream theorems into a self-contained 156-theorem package audited by both Lean's kernel and an independent external checker). Every theorem statement, parameter constraint, and numerical constant in the main text is formulated faithfully from the verified Lean specification and its proof modules; the standalone Apache-2.0 formalization is publicly available on GitHub at \href{https://github.com/takkyu2/kondo-fixed-u-lean}{\texttt{github.com/\allowbreak takkyu2/\allowbreak kondo-fixed-u-lean}} and archived on Zenodo at \href{https://doi.org/10.5281/zenodo.25768958}{\texttt{doi:10.5281/\allowbreak zenodo.25768958}}, with a complete declaration-level concordance collected in Appendix~\ref{app:verification}.

\section{Microscopic Model and Thermodynamic Observables}\label{sec:model}

\subsection{Fock space and the \(\pi\)-flux cubic Hamiltonian}\label{subsec:hamiltonian}

On a finite site set \(V\) with \(N = \abs{V}\) sites, each site carries one spin-\(1/2\) itinerant electron orbital and one localized spin-\(1/2\) moment, spanning an \(8\)-dimensional local Hilbert space with ordered occupation basis
\begin{equation}\label{eq:local-basis}
  \lvert \uparrow\Downarrow\rangle,\quad
  \lvert \downarrow\Uparrow\rangle,\quad
  \lvert \uparrow\Uparrow\rangle,\quad
  \lvert \downarrow\Downarrow\rangle,\quad
  \lvert \varnothing\Uparrow\rangle,\quad
  \lvert \varnothing\Downarrow\rangle,\quad
  \lvert \uparrow\downarrow\Uparrow\rangle,\quad
  \lvert \uparrow\downarrow\Downarrow\rangle,
\end{equation}
where \(\uparrow\) is created to the left of \(\downarrow\) in a doubly occupied site. The full finite-volume configuration space is \(\Omega_V = V \to \{0, \dots, 7\}\) of cardinality \(8^N\), and all observables in our statements are real \(8^N \times 8^N\) matrices in this basis. Given an injective site ordering \(o : V \to \Nat\), the Jordan--Wigner electron annihilation operators take the form
\begin{equation}\label{eq:jw-def}
  c_{i\sigma} = \Biggl(\prod_{j : o(j) < o(i)} (-1)^{n_j}\Biggr) a_{i\sigma}
  \qquad (\sigma \in \{\uparrow, \downarrow\}),
\end{equation}
where \(a_{i\sigma}\) is the on-site annihilation matrix acting at site \(i\) and the fermion parity \((-1)^{n_j}\) equals \(-1\) on singly occupied states and \(+1\) on empty or doubly occupied states at every preceding site \(j\) with \(o(j) < o(i)\). These operators obey the exact canonical anticommutation relations
\begin{equation}\label{eq:car}
  \{c_{i\sigma}, c_{j\tau}\} = 0,
  \qquad
  \{c_{i\sigma}, c_{j\tau}^\dagger\} = \delta_{ij}\delta_{\sigma\tau}\Id
\end{equation}
on the full electron--spin Fock space, where \(c_{i\sigma}^\dagger = c_{i\sigma}^{\mathsf{T}}\) in the real occupation basis.

At each site \(i \in V\), let \(n_i = \sum_{\sigma} c_{i\sigma}^\dagger c_{i\sigma}\) be the itinerant electron number, \(Q_i = n_i - \Id\) the centered site charge, \(Q_{\tot} = \sum_{i \in V} Q_i\) the total centered charge, and \(\mathbf{s}_i = (s_i^x, s_i^y, s_i^z)\) and \(\mathbf{S}_i = (S_i^x, S_i^y, S_i^z)\) the itinerant and localized spin-\(1/2\) operators. On the local space, the antiferromagnetic Kondo exchange decomposes orthogonally as
\begin{equation}\label{eq:exchange-split}
  \mathbf{s}_i \cdot \mathbf{S}_i = \frac{1}{4}\bigl(\Id - Q_i^2\bigr) - P_i,
\end{equation}
where \(P_i\) projects onto the local spin singlet \(\tfrac{1}{\sqrt{2}}(\lvert \uparrow\Downarrow\rangle - \lvert \downarrow\Uparrow\rangle)\), \(Q_i^2\) projects onto empty and doubly occupied sites, and \(T_i = \Id - P_i - Q_i^2\) projects onto the local triplet. For any real symmetric hopping matrix \(J : V \times V \to \R\) with zero diagonal and couplings \(g, u \in \R\), the pure Kondo--Hubbard Hamiltonian (with zero direct localized-spin exchange, \(J_H = 0\)) is
\begin{equation}\label{eq:H-def}
  H(o, J, g, u)
  = -\sum_{i,j \in V} \sum_{\sigma \in \{\uparrow, \downarrow\}}
      J_{ij}\, c_{i\sigma}^\dagger c_{j\sigma}
    + \sum_{i \in V} \left(
        g\, \mathbf{s}_i \cdot \mathbf{S}_i
        + \frac{u}{2}\, Q_i^2
      \right).
\end{equation}
Because \(\frac{u}{2} Q_i^2 = u(n_{i\uparrow} - \frac{1}{2})(n_{i\downarrow} - \frac{1}{2}) + \frac{u}{4}\), the coupling \(u\) equals the standard particle-hole symmetric Hubbard repulsion strength. Moreover, \([Q_{\tot}, H] = 0\) and \([\mathbf{S}_{\tot}, H] = 0\), where \(\mathbf{S}_{\tot} = \sum_i (\mathbf{s}_i + \mathbf{S}_i)\). For any real spatial profile \(f : V \to \R\), we denote the weighted localized magnetization by
\begin{equation}\label{eq:M-def}
  M(f) = \sum_{i \in V} f_i S_i^z.
\end{equation}
Its exact double commutator with \(H(o, J, g, u)\) is given by
\begin{equation}\label{eq:f-sum}
  \bigl[M(f), [H(o, J, g, u), M(f)]\bigr]
  = \frac{g}{2} \sum_{i \in V} f_i^2 \bigl(P_i - T_i^0\bigr),
\end{equation}
where \(T_i^0\) projects onto the \(S_{\tot, i}^z = 0\) local triplet state \(\tfrac{1}{\sqrt{2}}(\lvert \uparrow\Downarrow\rangle + \lvert \downarrow\Uparrow\rangle)\). Consequently, for any state \(\omega\) the expectation of the double commutator is bounded in magnitude by \(\frac{\abs{g}}{2} \sum_i f_i^2\), and in any spin-isotropic state (such as every zero-field Gibbs state or half-filled singlet ground state) it satisfies the exact sum rule \(\frac{1}{2}\omega([M(f), [H, M(f)]]) = -g \sum_i f_i^2 \omega(s_i^z S_i^z)\).

Throughout this paper, the spatial lattice is the periodic \(\pi\)-flux simple-cubic torus
\begin{equation}\label{eq:cube-def}
  \Lambda_m = \bigl(\Z / L_m \Z\bigr)^3,
  \qquad
  L_m = 4m + 6,
  \qquad
  N_m = \abs{\Lambda_m} = (4m + 6)^3
  \qquad (m \in \Nat),
\end{equation}
equipped with the bipartite sublattice sign \(\eta(x) = \prod_{a=1}^{3} (-1)^{x_a}\) and the real nearest-neighbor Landau-type hopping matrix \(J_m\) assigning amplitude \(\pm 1\) along axis \(a \in \{1, 2, 3\}\) according to
\begin{equation}\label{eq:cube-gauge}
  J_m(x, x \pm e_a) = \prod_{b < a} (-1)^{x_b},
\end{equation}
with \(J_m(x, y) = 0\) otherwise. Because \(L_m = 4m + 6\) is even (specifically \(L_m \equiv 2 \pmod{4}\)), the gauge~\eqref{eq:cube-gauge} is strictly periodic across all torus seams and produces oriented plaquette product
\begin{equation}\label{eq:plaquette}
  J_m(x, x + \delta_1)\, J_m(x + \delta_1, x + \delta_1 + \delta_2)\,
  J_m(x + \delta_1 + \delta_2, x + \delta_2)\, J_m(x + \delta_2, x) = -1
\end{equation}
on every elementary face, realizing uniform magnetic flux \(\pi\). Crucially, the \(\pi\)-flux cancellation of cross-axis terms gives \(J_m^2 = 6\Id + \sum_{a=1}^{3}(T_{2 e_a} + T_{-2 e_a})\) and keeps every single-particle eigenvalue \(e_k\) of \(-J_m\) nonzero on \(L_m = 4m + 6\), with a volume-uniform bound \(\sum_k \abs{U_{xk}}^2 / (s^2 + e_k^2) \le 4/3\) for all \(s > 0\) and \(\sum_k \abs{U_{xk}}^2 / e_k^2 \le 8/3\) (and \(\le 5/3\) for the folded shell sum used in the cold-side estimate). Unless a theorem quantifies over arbitrary injective orderings \(o : \Lambda_m \to \Nat\), we fix the canonical enumeration \(o_m\) of \(\Lambda_m\) and abbreviate \(H_m(g, u) := H(o_m, J_m, g, u)\) and \(M := M(\eta) = \sum_{x \in \Lambda_m} \eta(x) S_x^z\).

\subsection{Gibbs ensembles and thermodynamic observables}\label{subsec:ensembles}

A real state \(\omega\) on the algebra of real matrices on \(\Omega_V\) is a real linear functional obeying \(\omega(\Id) = 1\), \(\omega(A^{\mathsf{T}}) = \omega(A)\), and \(\omega(A^{\mathsf{T}} A) \ge 0\). It is \emph{half-filled} if \(\omega(Q_{\tot}^2) = 0\), which is equivalent to the zero-charge sector condition \(\omega(Q_{\tot} A) = 0\) for all \(A\), and is a half-filled \emph{ground state} of \(A\) if it minimizes \(\omega(A)\) over all half-filled states.

At strictly positive temperature \(T > 0\), let \(\Pi_{\can}\) denote the diagonal orthogonal projector onto the exact half-filled subspace \(\{x \in \Omega_V : \sum_i Q_i(x) = 0\}\), and set \(\Pi_{\gr} = \Id\). For any real symmetric operator \(A\) commuting with \(\Pi_c\) (\(c \in \{\can, \gr\}\)), the partition function and Gibbs expectation functional are
\begin{equation}\label{eq:gibbs-def}
  Z_c(A, T) = \Tr\bigl(\ee^{-A/T} \Pi_c\bigr),
  \qquad
  \omega_{A, T}^{c}(X) = \frac{\Tr\bigl(\ee^{-A/T} \Pi_c X \Pi_c\bigr)}{Z_c(A, T)}.
\end{equation}
For \(c = \can\) this is the exact canonical half-filled Gibbs state (\(\sum_i n_i = N\)); for \(c = \gr\) this is the particle-hole symmetric grand-canonical Gibbs state at chemical potential \(\mu = 0\). Because \([Q_{\tot}, M(f)] = 0\), adding any staggered or profiled localized-spin field \(-h M(f)\) preserves exact charge conservation. We define the finite-volume free energy density in a staggered field \(-h M\) by
\begin{equation}\label{eq:free-box}
  f_m(g, u, T, h; c) = -\frac{T}{N_m} \log Z_c\bigl(H_m(g, u) - h M, T\bigr).
\end{equation}
For all \(g, u \ge 0\), \(T > 0\), and \(h \in \R\), both ensembles converge as \(m \to \infty\) to a common thermodynamic free energy density
\begin{equation}\label{eq:free-bulk}
  F(T, h) = f(g, u, T, h) := \lim_{m \to \infty} f_m(g, u, T, h; \can) = \lim_{m \to \infty} f_m(g, u, T, h; \gr),
\end{equation}
and the thermodynamic spontaneous staggered magnetization
\begin{equation}\label{eq:mag-def}
  m(g, u, T) := \lim_{h \downarrow 0} \frac{f(g, u, T, 0) - f(g, u, T, h)}{h} \in [0, 1/2]
\end{equation}
exists, with the volume limit taken strictly before the zero-field limit \(h \downarrow 0\). We define the ordered temperature set and its upper endpoint without assuming monotonicity in \(T\) or uniqueness of a phase transition:
\begin{equation}\label{eq:Tc-def}
  O(g, u) := \{T > 0 : m(g, u, T) > 0\},
  \qquad
  T_c(g, u) := \sup O(g, u),
\end{equation}
where \(\sup\) denotes the real supremum with the totalized convention \(\sup S = 0\) if \(S\) is empty or not bounded above (for \(3g/4 + u/2 \le 1\) the coarse high-temperature bound \(m(g, u, T) = 0\) for \(T \ge 512\) ensures upper boundedness, and in our fixed-repulsion window \(O(g, u)\) is nonempty and bounded above by \(2^{59} g^2\)).

To probe magnetic order directly at strictly zero external field, we consider four finite-volume and local-limit observables on \(\Lambda_m\):
\begin{itemize}
  \item the localized-spin two-point function \(W_{xy}(\omega) := \omega(S_x^z S_y^z)\) and its thermodynamic subsequential local limits \(W : \Z^3 \times \Z^3 \to \R\) along the natural projection \(\pi_m : \Z^3 \to \Lambda_m\);
  \item the normalized staggered second moment \(b_m(T; c) := \omega_{H_m(g, u), T}^{c}(M^2) / N_m^2\) and profiled variance \(\omega_{H_m(g, u), T}^{c}(M(f)^2)\);
  \item the extensive differential susceptibility along a real profile \(f : \Lambda_m \to \R\),
  \begin{equation}\label{eq:chi-def}
    \chi_m(f; T, c) := \left.\frac{\partial}{\partial h}\right|_{h=0} \omega_{H_m(g, u) - h M(f),\, T}^{c}\bigl(M(f)\bigr),
    \qquad
    \chi_m(T; c) := \chi_m(\eta; T, c);
  \end{equation}
  \item the zero-field upper-tail probability of the diagonal macroscopic magnetization \(M / N_m\),
  \begin{equation}\label{eq:tail-prob}
    P_m(a; T, c) := \omega_{H_m(g, u), T}^{c}\bigl(\mathbf{1}\{M \ge a N_m\}\bigr)
    \qquad (a \in \R),
  \end{equation}
  and the zero-field moment generating function \(Y_m(h; T, c) := \omega_{H_m(g, u), T}^{c}(\ee^{(h/T) M})\).
\end{itemize}

\subsection{Joint free-energy concavity and finite-box convergence}\label{subsec:free-energy}

We begin with the exact structural properties of the bulk free energy \(F(T, h)\) and its finite-volume approximants, valid for \emph{all} nonnegative couplings \(g, u \ge 0\).

\begin{theorem}[Joint concavity and field cusps]\label{thm:free-energy}
Let \(g \ge 0\) and \(u \ge 0\), and write \(F(T, h) = f(g, u, T, h)\) and \(m(T) = m(g, u, T)\).
\begin{enumerate}
  \item \(F\) is jointly concave on the open half-plane \(\{(T, h) \in \R^2 : T > 0\}\).
  \item For every \(T > 0\) and \(h \in \R\), \(F\) is continuous at \((T, h)\) and even in the field: \(F(T, h) = F(T, -h)\).
  \item For all \(T, S > 0\) and \(h, k \in \R\),
  \begin{equation}\label{eq:free-lipschitz}
    \abs{F(T, h) - F(S, k)} \le (\log 8)\,\abs{T - S} + \frac{1}{2}\,\abs{h - k}.
  \end{equation}
  \item At every \(T > 0\), the left and right partial derivatives of \(h \mapsto F(T, h)\) at \(h = 0\) are \(+m(T)\) and \(-m(T)\), respectively. In particular, \(h \mapsto F(T, h)\) has derivative \(a\) at \(h = 0\) if and only if \(m(T) = 0\) and \(a = 0\); equivalently, \(h \mapsto F(T, h)\) fails to be differentiable at \(h = 0\) if and only if \(m(T) > 0\).
  \item The spontaneous magnetization \(T \mapsto m(T)\) is upper semicontinuous at every \(T > 0\), and is continuous at every \(T > 0\) with \(m(T) = 0\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Simultaneous reversal of both localized and itinerant spins (with the fermionic sign flip on doubly occupied states preserving the hopping term) leaves \(H_m(g, u)\) and \(\Pi_c\) invariant while mapping \(M \mapsto -M\), giving \(f_m(g, u, T, h; c) = f_m(g, u, T, -h; c)\). For any \((T, h)\) and \((S, k)\) with \(T, S > 0\), the finite-volume Gibbs variational principle yields the supporting tangent inequality
\[
  f_m(g, u, S, k; c) \le f_m(g, u, T, h; c) + (T - S)\, s_m(T, h) + (h - k)\, r_m(T, h),
\]
where the entropy density \(s_m\) and magnetization density \(r_m\) satisfy \(0 \le s_m \le \log 8\) and \(\abs{r_m} \le 1/2\) uniformly in \(m\) because the local Hilbert space has dimension \(8\) and \(\norm{S_x^z} = 1/2\). Passing to the thermodynamic limit gives joint concavity and the global Lipschitz bound~\eqref{eq:free-lipschitz}. Evenness and concavity in \(h\) identify the one-sided slopes at \(h = 0\) with \(\pm m(T)\), so differentiability at \(h = 0\) is equivalent to \(m(T) = 0\). Finally, \(m(T) = \inf_{h > 0} (F(T, 0) - F(T, h))/h\) is the pointwise infimum of continuous functions of \(T\), hence upper semicontinuous; since \(m \ge 0\), upper semicontinuity implies continuity at every zero.
\end{proof}

Next we record the uniform finite-size rate of convergence of the free energy density, the resulting convergence of finite-box magnetizations under slowly vanishing staggered fields, and the elementary polynomial comparison between canonical and grand-canonical zero-field spin laws.

\begin{proposition}[Finite-box convergence and polynomial ensemble comparison]\label{prop:box-limits}
Let \(g \ge 0\), \(u \ge 0\), and \(T > 0\).
\begin{enumerate}
  \item \emph{Uniform finite-size free-energy error and magnetization limit.} For every \(m \in \Nat\), every ensemble \(c \in \{\can, \gr\}\), and every \(h \in \R\),
  \begin{equation}\label{eq:box-free-err}
    \bigl\lvert f_m(g, u, T, h; c) - f(g, u, T, h) \bigr\rvert \le \frac{24 + 4T}{L_m}.
  \end{equation}
  Let \(c_m \in \{\can, \gr\}\) be any sequence of ensembles and \(b_m \to 0\) a sequence of eventually nonnegative fields, and set \(r_m := \omega_{H_m(g, u) - b_m M,\, T}^{c_m}(M) / N_m\). Then for every \(\varepsilon > 0\), \(r_m \in [0, m(g, u, T) + \varepsilon]\) eventually; furthermore, if either \(m(g, u, T) = 0\) or \(L_m b_m \to \infty\), then \(r_m \to m(g, u, T)\).
  \item \emph{Polynomial spin-law comparison.} For every \(m \in \Nat\), every real profile \(f : \Lambda_m \to \R\), and every nonnegative function \(w : \R \to [0, \infty)\), letting \(X = w(M(f))\) and \(Y = w(-M(f))\) denote the diagonal operators in the occupation basis,
  \begin{equation}\label{eq:poly-spin-weights}
    \omega_{H_m(g, u), T}^{\gr}(X) \le (N_m + 1)\, \omega_{H_m(g, u), T}^{\can}(X),
    \qquad
    \omega_{H_m(g, u), T}^{\can}(X) \le (N_m + 1)\, \omega_{H_m(g, u), T}^{\gr}(X),
  \end{equation}
  together with the exact spin-flip symmetry \(\omega_{H_m(g, u), T}^{c}(X) = \omega_{H_m(g, u), T}^{c}(Y)\) in both ensembles \(c \in \{\can, \gr\}\).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For~(1), subdividing periodic tori incurs a boundary-hopping cost at most \(24 / L_m\) per site uniformly in \(h\), while the partition-function ratio \(Z_{\gr} \le (N_m + 1) Z_{\can}\) gives a projection difference at most \(T \log(N_m + 1) / N_m \le 4T / L_m\). Applying the projected relative-entropy tangent inequality \(f_m(B) \le f_m(A) + \omega_{A,T}^{c}(B - A)/N_m\) to \(A, B \in \{H_m, H_m - b_m M, H_m - 2 b_m M\}\) sandwiches \(r_m\) between the finite-box secants \(D_m(b_m) \le r_m \le 2 D_m(2 b_m) - D_m(b_m)\) whenever \(b_m > 0\), where \(D_m(h) = (f_m(0) - f_m(h))/h\). Combining~\eqref{eq:box-free-err} with \(L_m b_m \to \infty\) (which forces \(b_m > 0\) eventually) gives \(D_m(b_m) \to m(g, u, T)\); for general eventually nonnegative \(b_m \to 0\) (allowing \(b_m = 0\)), testing at the strictly positive shifted field \(b_m + L_m^{-1/2}\) and monotonicity of \(r_m\) in the field yield the upper bound \(r_m \le m(g, u, T) + \varepsilon\) and force \(r_m \to 0\) whenever \(m(g, u, T) = 0\).

For~(2), because \(X = w(M(f))\) is diagonal and depends only on the localized spins, blocking the trace by localized-spin configurations multiplies each block by a nonnegative scalar, so the particle-hole spin-reflection bound \(Z_{\gr} \le (N_m + 1) Z_{\can}\) (rooted in the spin-reflection method of~\cite{Lieb1989}) extends directly with \(X\) inserted: \(\Tr(\ee^{-H_m/T} X) \le (N_m + 1) \Tr(\ee^{-H_m/T} \Pi_{\can} X)\), which together with \(Z_{\can} \le Z_{\gr}\) gives the first inequality of~\eqref{eq:poly-spin-weights}. In the reverse direction, commutativity of \(X \ge 0\) with \(\Pi_{\can}\) gives \(\Tr(\ee^{-H_m/T} \Pi_{\can} X) \le \Tr(\ee^{-H_m/T} X)\), and dividing by \(Z_{\can} \ge Z_{\gr} / (N_m + 1)\) yields the second inequality of~\eqref{eq:poly-spin-weights}. Simultaneous spin reversal gives \(\omega(X) = \omega(Y)\).
\end{proof}

\section{Fixed-Repulsion RKKY Corridor and Boundary Nonanalyticity}\label{sec:fixedu}

To prove a two-sided \(O(g^2)\) thermal phase boundary when a positive Hubbard repulsion \(u > 0\) is held fixed as \(g \downarrow 0\), one must control the interacting conduction electrons across the entire hierarchy of energy scales between the bandwidth \(O(1)\) and the Kondo exchange \(g \ll u\). For the pure electronic band alone, rigorous multiscale constructions have established weak-coupling correlation control on the half-filled honeycomb lattice~\cite{Giuliani2009,Giuliani2010} and weak-coupling analyticity of the infinite-volume zero-temperature free energy density on half-filled \(\pi\)-flux square~\cite{Kashima2016} and hypercubic~\cite{Kashima2017} Hubbard lattices (including the present three-dimensional cubic flux geometry). Here the multiscale flow must simultaneously control the response of the localized spins: both the high-temperature paramagnetic bound (Section~\ref{subsec:multiscale-hot}) and the low-temperature spin-response bound (Section~\ref{subsec:fixed-cold}) are obtained by transporting centered discrete-time Schwinger--Dyson equations down a geometric ladder of momentum-frequency shells, with all estimates uniform in the time mesh and spatial volume.

\subsection{Multiscale centered covariance and high-temperature paramagnetism}\label{subsec:multiscale-hot}

On a discrete imaginary-time mesh of \(n\) slices with step \(\Delta\tau = \beta / n\) (\(\beta = 1/T\)), let \(F\) denote the ordered free-fermion imaginary-time covariance matrix (with creators placed to the left of annihilators at equal times), let \(C = \Delta\tau\, F\), and define the centered covariance
\begin{equation}\label{eq:centered-cov}
  C_0 := C + \frac{\Delta\tau}{2}\,\Id,
\end{equation}
which subtracts the exact half-filled bipartite equal-time diagonal \(F(z, z) = -1/2\). Writing \(D = (U - \Id)/\Delta\tau\) for the antiperiodic imaginary-time finite-difference operator, \(h = -J_m\) for the one-body \(\pi\)-flux hopping matrix, and \(\Omega = D^{\mathsf{T}} D + h^2\), we define for each energy scale \(s \in (0, 1]\) the low-energy filter
\begin{equation}\label{eq:shell-filters}
  P_s := s^2 (\Omega + s^2)^{-1},
  \qquad
  U_s := P_s^2,
  \qquad
  L_s := P_s^4 C_0.
\end{equation}
Because antiperiodic time shifts commute with the free covariance, \(P_s C_0 = C_0 P_s\), which yields for every pair of scales \(0 < t \le s \le 1\) the exact telescoping decomposition
\begin{equation}\label{eq:shell-telescope}
  L_s = H_{st} + U_s L_t U_s,
  \qquad
  H_{st} := U_s (C_0 - L_t) U_s.
\end{equation}
Using the volume-uniform \(\pi\)-flux spectral density bound \(\sum_k \abs{U_{xk}}^2 s^2 / (e_k^2(s^2 + e_k^2)) \le 6 s\) and Parseval's identity in the one-body eigenbasis, every sufficiently fine time mesh (at fixed finite box and \(T > 0\)) simultaneously satisfies all-scale Gram and Schur bounds: \(L_s / \Delta\tau\) admits a real Gram factorization with vectors of norm at most \(9 s \sqrt{s}\), the slice covariance \(H_{st} / \Delta\tau\) has auxiliary-fermion cost at most \(36 s \sqrt{s}\) (and \((C_0 - L_1)/\Delta\tau\) at most \(22\)), \(\norm{U_s} \le 1\), \(\norm{L_s} \le 8065 / T\), \(\norm{H_{st}} \le 676 / t\), and space-time distance-weighted norms of \(U_s\), \(H_{st}\), and \(C_0 - L_1\) obey bounds \(912/s\), \(2^{22}/t^3\), and \(2^{20}\), respectively (derived via \([Z, D]\) and \([Z, h]\) commutators with the periodic space-time distance matrix \(Z\)). For uniform determinant bounds on fermionic covariances, see Pedra and Salmhofer on the Matsubara ultraviolet problem~\cite{Pedra2008} and Bru and de Siqueira Pedra on universal determinant bounds via noncommutative H\"older inequalities~\cite{Bru2017}.

Because the centered quartic Hubbard insertion carries no localized-spin mark, transporting the Schwinger--Dyson equations down a geometric scale sequence \(s \mapsto s / 2^{16}\) terminating at \(w \le s < 2^{16} w\) (with \(w = 2^{34} g\), spin-mark weight \(q = 2^{-30}/g\), and \(\delta = 2^{-29}\)) exploits three cancellations at every step: (i)~unmarked single-field insertions cancel at low frequency with errors absorbed by a fractional-power reserve \(\sqrt[4]{s}\); (ii)~three-field and higher insertions contract by \(2^{-60}\) per decimation step; and (iii)~each Pauli exchange vertex splits cleanly into a pure-mark term (whose Pauli-conjugation average preserves the spin axis) and a multi-electron term that contracts by \(2^{-42}\) per step. Inverting the terminal linear equation via the dyadic identity \(V_t = V_{4t}/16 + (15/16) V_t V_{4t}\) (for \(V_t = P_t\) or \(1 - P_{1/t}\)) and taking the Trotter limit \(\Delta\tau \downarrow 0\) produces uniform paramagnetic control across the entire fixed-\(u\) rectangle \(0 \le u \le 2^{-131}\), \(0 < g \le 2^{-72}\).

\begin{theorem}[High-temperature absence and leading Curie law at fixed repulsion]\label{thm:fixed-u-hot}
Fix \(0 \le u \le 2^{-131}\) and \(0 < g \le 2^{-72}\).
\begin{enumerate}
  \item \emph{Uniform vanishing of spontaneous magnetization.} For every \(T \ge 2^{59} g^2\), \(m(g, u, T) = 0\), whence \(0 \le T_c(g, u) \le 2^{59} g^2\). Moreover, for every fixed \(0 \le u \le 2^{-131}\), \(\lim_{g \downarrow 0} T_c(g, u) = 0\).
  \item \emph{Leading Curie law and static correlations.} Let \((T, C_0)\) satisfy either (a)~\(T \ge 2^{82} g^2\) with \(C_0 = 2^{67}\) (for any \(0 < g \le 2^{-72}\)), or (b)~\(0 < g \le 2^{-128}\) and \(T \ge 2^{59} g^2\) with \(C_0 = 2^{59}\) (both bounds apply on their overlap). Write \(\varepsilon_C(h, T) := (h + C_0 g^2)/T\). For every \(m \in \Nat\), every injective site ordering \(o : \Lambda_m \to \Nat\), and every \(0 < h \le 2^{23} g T\):
  \begin{align}
    \bigl\lvert \omega_{H(o, J_m, g, u) - h M(f),\, T}^{\gr}(S_i^z) - \frac{h f_i}{4T} \bigr\rvert
      &\le \frac{h}{T}\,\varepsilon_C(h, T)
      \qquad (\forall\, \abs{f} \le 1,\; \forall i \in \Lambda_m), \label{eq:curie-site}\\
    \bigl\lvert f(g, u, T, 0) - f(g, u, T, h) - \frac{h^2}{8T} \bigr\rvert
      &\le \frac{h^2}{2T}\,\varepsilon_C(h, T). \label{eq:curie-free}
  \end{align}
  At strictly zero field, with \(\omega := \omega_{H(o, J_m, g, u), T}^{\gr}\), every site \(i \in \Lambda_m\) and every real profile \(f : \Lambda_m \to \R\) (unbounded in amplitude) satisfy
  \begin{equation}\label{eq:static-curie}
    \sum_{j \in \Lambda_m} \abs{W_{ij}(\omega)} \le \frac{1}{4} + \frac{C_0 g^2}{T},
    \qquad
    \Bigl\lvert \omega\bigl(M(f)^2\bigr) - \frac{1}{4}\sum_{i \in \Lambda_m} f_i^2 \Bigr\rvert
      \le \frac{C_0 g^2}{T} \sum_{i \in \Lambda_m} f_i^2.
  \end{equation}
  \item \emph{Both-ensemble zero-field variance bounds.} Set \(r_m := 1 + \log(N_m + 1)\). Under \(T \ge 2^{82} g^2\) (with \(C_1 = 3.012\)) or under \(0 < g \le 2^{-128}\) and \(T \ge 2^{59} g^2\) (with \(C_1 = 15.012\)), for every \(m \in \Nat\), injective ordering \(o\), ensemble \(c \in \{\can, \gr\}\), and profile \(\abs{f_i} \le 1\),
  \begin{equation}\label{eq:disorder-var}
    \omega_{H(o, J_m, g, u), T}^{c}\bigl(M(f)^2\bigr)
    \le \max\!\left(C_1 N_m r_m,\; \frac{6 r_m^2}{(2^{22} g)^2}\right).
  \end{equation}
  The first term \(C_1 N_m r_m\) dominates for all sufficiently large \(m\) (explicitly whenever \(m \ge 10^{64}\) and \(m g \ge 2 \cdot 10^{21}\) in the \(g \le 2^{-128}\) case), and along any sequence of orderings \(o_m\), ensembles \(c_m\), temperatures \(T_m \ge 2^{82} g^2\), and profiles \(\abs{f_m(i)} \le 1\), \(\omega_{H(o_m, J_m, g, u), T_m}^{c_m}(M(f_m)^2) / N_m^2 \to 0\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For \(0 < g \le 2^{-128}\), the multiscale cascade reaches \(s < 2^{50} g \le 2^{-78}\) with spin-weight factor \(\rho \le 2^{31} g\), closing directly at \(T \ge 2^{59} g^2\). On the complementary range \(2^{-128} < g \le 2^{-72}\), \(u \le 2^{-131}\) automatically satisfies \(8 u \le g\), so the centered single-scale bound at \(u \le g/8\) supplies \(m(g, u, T) = 0\) for \(T \ge 2^{59} g^2\) while the multiscale cascade with \(\rho \le 2^{46} g\) supplies the leading Curie law~\eqref{eq:curie-site}--\eqref{eq:curie-free} at \(T \ge 2^{82} g^2\). Single-slice impulse insertions \(\prod_i (1 + a f_i S_i^z)\) at the final imaginary-time slice and right differentiation at \(a = 0\) yield~\eqref{eq:static-curie} (using sign choices for off-diagonal row sums and \(2\abs{f_i f_j} \le f_i^2 + f_j^2\)), while factorizing \(\ee^{t M(f)}\) with amplitudes \(2\tanh(t f_i / 2)\) bounds \(\log \omega^{\gr}(\ee^{t M(f)})\) quadratically in \(t\) for \(0 < t \le 2^{23} g\); transferring to exact half filling via \(Z_{\gr} \le (N_m + 1) Z_{\can}\) gives~\eqref{eq:disorder-var}. (In Section~\ref{sec:canonical}, we remove the logarithmic factor \(r_m\) altogether whenever \(u > 0\).)
\end{proof}

\subsection{Cold-side spin response at fixed repulsion}\label{subsec:fixed-cold}

To establish low-temperature RKKY ordering in the fixed-repulsion regime \(0 < g \le 2^{-250}\) and \(0 \le u \le 2^{-253}\) (which reaches arbitrarily deep into \(g \ll u\) when \(u > 0\)), we keep \(u\) strictly fixed along the exchange interpolation \(0 \le v \le g\) and measure the mixed electron--localized spin correlation \(\omega(s_i^z S_j^z)\) against the smooth-cutoff free RKKY bubble \(K^{(d)}\) at the fixed cutoff \(d = g/20\). Recall that for the free resolvent \(R(s) = (\ii s \Id + J_m)^{-1}\) and cutoff \(d > 0\),
\begin{equation}\label{eq:free-bubble}
  K_{ij}^{(d)} := \frac{1}{2\pi} \left(
    2 \int_{d}^{\infty} \abs{R_{ij}(s)}^2\, ds
    - \int_{2d}^{\infty} \abs{R_{ij}(s)}^2\, ds
  \right) \ge 0.
\end{equation}

\begin{theorem}[Fixed-repulsion mixed spin response]\label{thm:fixed-u-mixed}
Let \(m \in \Nat\), let \(o : \Lambda_m \to \Nat\) be any injective site ordering, and let \(0 < g \le 2^{-250}\), \(0 \le u \le 2^{-253}\), and \(T > 0\). Write \(A = H(o, J_m, g, u)\) and \(\omega = \omega_{A, T}^{\gr}\). Then:
\begin{enumerate}
  \item For all sites \(i, j \in \Lambda_m\) and every real profile \(f : \Lambda_m \to \R\),
  \begin{equation}\label{eq:fixed-u-mixed-unif}
    \bigl\lvert \omega(s_i^z S_j^z) \bigr\rvert \le 0.094\, g,
    \qquad
    \frac{1}{2}\,\omega\bigl([M(f), [A, M(f)]]\bigr) \le 0.094\, g^2 \sum_{i \in \Lambda_m} f_i^2.
  \end{equation}
  \item Whenever \(0 < T \le 2^{-180}\), for all sites \(i, j \in \Lambda_m\),
  \begin{equation}\label{eq:fixed-u-bubble}
    \Bigl\lvert \omega(s_i^z S_j^z) + g \sum_{y \in \Lambda_m} \eta_i \eta_y K_{yi}^{(g/20)}\, W_{yj}(\omega) \Bigr\rvert
    \le \frac{g}{2^{76}}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For any real kernel \(\Gamma : \Lambda_m \times \Lambda_m \to \R\), define the effective staggered Heisenberg interaction
\[
  H_\Gamma^{\rkky} := -\frac{1}{2}\sum_{i, j \in \Lambda_m} \eta_i \eta_j \Gamma_{ji}\, \mathbf{S}_i \cdot \mathbf{S}_j,
\]
and call \(\Gamma\) admissible if its site incidence obeys \(\frac{1}{2}\sum_{i \in \Lambda_m}(\abs{\Gamma_{ij}} + \abs{\Gamma_{ji}}) \le 100\) for every \(j \in \Lambda_m\). More generally, along the coupling path \(0 \le v \le g\) with \(u\) held fixed and the localized-spin interpolation term \(B_v := g^2 H_\Gamma^{\rkky} - v^2 H_{K^{(g/20)}}^{\rkky}\) added to \(H(o, J_m, v, u)\) (keeping the cutoff \(d = g/20\) fixed throughout, with endpoints \(A_0 = H(o, J_m, 0, u) + g^2 H_\Gamma^{\rkky}\) and \(A_g = H(o, J_m, g, u) + g^2(H_\Gamma^{\rkky} - H_{K^{(g/20)}}^{\rkky})\)), the multiscale cascade bounds all moments at the terminal scale and returns them to the original lattice with unmarked equal-time error \(O(g)\). Restricting unmarked two- and four-point functions to low scales (\(2^{-32}\), then \(2^{-65}\) for one-mark insertions and \(2^{-80}\) for unmarked pairs) bounds the cubic Hubbard remainder by \(g / 2^{198}\) per unit spin mass. Two applications of the electronic Schwinger--Dyson equation isolate the linear-\(v\) longitudinal bubble integral \(-\frac{v}{2} \sum_y \int_0^\beta G_{iy}(t) G_{iy}(\beta - t) \langle S_y^z(t) S_j^z \rangle\, dt\) up to error \(g / 2^{78}\), where \(G_{iy}(t) := \sum_k U_{ik} U_{yk} \ee^{-t e_k} f_T(-e_k)\) is the free-electron imaginary-time propagator. Shifting \(S_y^z(t)\) to equal time costs at most \(4 g \min(t, \beta - t)\) against the \(\pi\)-flux spectral bound \(\sum_k \abs{U_{xk}}^2 / e_k^2 \le 5/3\), and splitting \([0, \beta]\) at \(\beta/2\) for \(T \le 2^{-180}\) matches the cutoff resolvent bubble \(K^{(g/20)}\) up to total error \(g / 2^{76}\) uniformly across \(0 \le v \le g\) and all admissible comparison kernels \(\Gamma\). Specializing to \(\Gamma = K^{(g/20)}\) (which is admissible and sets \(B_g = 0\) at \(v = g\)) yields the unperturbed estimate~\eqref{eq:fixed-u-bubble}. The Dirichlet bound in~\eqref{eq:fixed-u-mixed-unif} follows immediately from~\eqref{eq:f-sum} and spin isotropy.
\end{proof}

\subsection{Two-sided RKKY corridor and joint free-energy singularities}\label{subsec:corridor}

Integrating the spin-isotropic trace of the fixed-cutoff (\(d = g/20\)) perturbed mixed-response estimate from Section~\ref{subsec:fixed-cold} along \(v \in [0, g]\) at fixed \(u\) connects the endpoints \(A_0 = H(o, J_m, 0, u) + g^2 H_\Gamma^{\rkky}\) and \(A_g = H(o, J_m, g, u) + g^2(H_\Gamma^{\rkky} - H_{K^{(g/20)}}^{\rkky})\) for any admissible comparison kernel \(\Gamma\), canceling the interacting electronic reference free energy at \(v = 0\) between \(\Gamma\) and the cutoff RKKY kernel \(K^{(g/20)}\). The infrared-bound strategy feeding into the low-temperature ordering step builds on the classical infrared bound of Fr\"ohlich, Simon and Spencer~\cite{Frohlich1976}, its quantum-spin extension by Dyson, Lieb and Simon~\cite{Dyson1978}, and the general reflection-positivity framework of Fr\"ohlich, Israel, Lieb and Simon~\cite{Frohlich1978}. In a related three-dimensional setting, Goto and Koma used reflection positivity and an infrared bound to prove low-temperature antiferromagnetic order for cubic-lattice fermions with Weyl-type hopping and strong direct antiferromagnetic exchange~\cite{GotoKoma2026}; by contrast, here direct spin exchange is absent and the conduction electrons mediate the exchange between localized spins. Combining the resulting fixed-\(u\) cold lower bound on \(0 < g \le 2^{-250}\) with the \(8 u \le g\) bound on \(2^{-250} < g \le 2^{-72}\) and with Theorem~\ref{thm:fixed-u-hot} establishes the full fixed-repulsion phase-boundary corridor and joint nonanalyticity at every positive boundary point.

\begin{theorem}[Fixed-repulsion RKKY corridor and boundary nonanalyticity]\label{thm:fixed-u-corridor}
Fix any \(0 \le u \le 2^{-253}\).
\begin{enumerate}
  \item \emph{Two-sided thermal corridor.} For every \(0 < g \le 2^{-72}\),
  \begin{itemize}
    \item for all sufficiently large \(m\) and all \(0 < T \le g^2 / 160\), the zero-field grand-canonical squared staggered magnetization obeys \(b_m(T; \gr) \ge 0.0004\);
    \item for all \(0 < T \le g^2 / 160\), \(m(g, u, T) \ge 0.00012\) (upgraded to \(m(g, u, T) \ge 0.02\) in Theorem~\ref{thm:fluctuations});
    \item for all \(T \ge 2^{59} g^2\), \(m(g, u, T) = 0\);
    \item consequently,
    \begin{equation}\label{eq:fixed-u-window}
      \frac{g^2}{160} \le T_c(g, u) \le 2^{59} g^2.
    \end{equation}
  \end{itemize}
  \item \emph{Weak-exchange asymptotics.} As \(g \downarrow 0\) at fixed \(u \in [0, 2^{-253}]\), \(T_c(g, u) = \Theta(g^2)\), \(\lim_{g \downarrow 0} T_c(g, u) = 0\), and
  \begin{equation}\label{eq:fixed-u-asymp}
    \lim_{g \downarrow 0} \frac{\log T_c(g, u)}{\log g} = 2,
    \qquad
    \frac{1}{160} \le \liminf_{g \downarrow 0} \frac{T_c(g, u)}{g^2}
    \le \limsup_{g \downarrow 0} \frac{T_c(g, u)}{g^2} \le 2^{59}.
  \end{equation}
  \item \emph{All positive phase-boundary points.} Let \(O = \{t > 0 : m(g, u, t) > 0\}\), \(Z = \{t > 0 : m(g, u, t) = 0\}\), and \(B = \{t > 0 : t \in \partial O\}\), where \(\partial O\) is the topological frontier of \(O\) in \(\R\). For every \(0 < g \le 2^{-72}\):
  \begin{itemize}
    \item \(B\) is a nonempty compact subset of \([g^2/160, 2^{59} g^2]\) with \(\min B = \inf Z\) and \(\max B = T_c(g, u)\);
    \item \(m(g, u, t) > 0\) for all \(0 < t < \inf Z\), and \(m(g, u, t) = 0\) for all \(t > T_c(g, u)\);
    \item at \emph{every} \(t \in B\), the two-variable bulk free energy \((T, h) \mapsto F(T, h)\) is neither \(C^1\) nor real analytic at \((t, 0)\), and \(m(g, u, \cdot)\) is continuous at \(t\) if and only if \(m(g, u, t) = 0\).
  \end{itemize}
  \item \emph{Universal exponent of any boundary selection.} Let \(U, \theta : \R \to \R\) be arbitrary functions (not required to be continuous) such that eventually as \(g \downarrow 0\) one has \(0 \le U(g) \le 2^{-253}\) and \(\theta(g) \in B(g, U(g))\). Then \(\theta(g) = \Theta(g^2)\), \(\lim_{g \downarrow 0} \theta(g) = 0\), and \(\lim_{g \downarrow 0} \log \theta(g) / \log g = 2\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Part~(1) patches the fixed-\(u\) cold lower bound (\(0 < g \le 2^{-250}\), combining the perturbed fixed-cutoff response bound of Section~\ref{subsec:fixed-cold} along \(v \in [0, g]\), the \(\pi\)-flux thermal modal inequality, and the two-time slab infrared bound) with the \(8u \le g\) bound (\(2^{-250} < g \le 2^{-72}\)) and Theorem~\ref{thm:fixed-u-hot}(1). Part~(2) follows directly from~\eqref{eq:fixed-u-window}. For~(3), since \((0, g^2/160] \subseteq O\) and \([2^{59} g^2, \infty) \subseteq Z\), every point of \(B\) lies in \([g^2/160, 2^{59} g^2]\), so \(B\) is closed and bounded (hence compact) with least element \(\inf Z\) and greatest element \(\sup O = T_c(g, u)\). By definition of \(\partial O\), every neighborhood of \((t, 0)\) for \(t \in B\) contains points \((s, 0)\) with \(m(g, u, s) > 0\), where \(h \mapsto F(s, h)\) fails to be differentiable by Theorem~\ref{thm:free-energy}(4); hence \(F\) cannot be \(C^1\) or real analytic at \((t, 0)\). Continuity of \(m\) at \(t \in B\) forces \(m(t) = 0\) because \(t \in \overline{Z}\), while the converse is Theorem~\ref{thm:free-energy}(5). Part~(4) follows immediately from \(B(g, U(g)) \subseteq [g^2/160, 2^{59} g^2]\).
\end{proof}

\subsection{Finite-box field windows and joint weak-exchange scaling}\label{subsec:field-window}

In finite periodic boxes of side \(L_m = 4m + 6\), one can separate the cold ordered regime from the hot paramagnetic regime using a \emph{single} explicitly scaled weak staggered field \(h\) simultaneously in both canonical and grand-canonical ensembles, even when the exchange coupling \(G_m \downarrow 0\) and the repulsion \(U_m \in [0, 2^{-253}]\) vary together with the box size.

\begin{theorem}[Finite-box field separation and joint scaling]\label{thm:field-window}
\leavevmode
\begin{enumerate}
  \item \emph{Single weak-field window.} Let \(0 < g \le 2^{-72}\), \(0 \le u \le 2^{-253}\), and \(m \in \Nat\) satisfy \(m \ge 10^{64}\) and \(m g \ge 2 \cdot 10^{21}\). Then \(2^{12} g^2 / L_m^2 \le g^2 / L_m\), \(128 / L_m < 0.0001\), and \(b_m(T; \gr) \ge 0.0004\) for all \(0 < T \le g^2 / 160\). Moreover, for every ensemble \(c \in \{\can, \gr\}\) and every field \(h \in [2^{12} g^2 / L_m^2,\, g^2 / L_m]\), writing \(r_m(T) := \omega_{H_m(g, u) - h M,\, T}^{c}(M) / N_m\),
  \begin{equation}\label{eq:field-sep}
    r_m(T) \ge 0.00012 \quad (0 < T \le g^2/160),
    \qquad
    0 \le r_m(T) \le \frac{128}{L_m} \quad (T \ge 2^{59} g^2),
  \end{equation}
  and for every intermediate level \(a \in (128 / L_m,\, 0.00012)\) there exists a last crossing temperature \(t \in (g^2 / 160,\, 2^{59} g^2)\) such that \(r_m(t) = a\) and \(r_m(T) < a\) for all \(T > t\).
  \item \emph{Joint weak-exchange and volume limit.} Let \(G, U : \Nat \to \R\) and \(c : \Nat \to \{\can, \gr\}\) satisfy \(G_m \to 0\) and, eventually, \(0 < G_m \le 2^{-72}\), \(0 \le U_m \le 2^{-253}\), and \(m G_m \ge 2 \cdot 10^{21}\). Put \(b_m := G_m^2 / L_m\) and \(R_m(T) := \omega_{H_m(G_m, U_m) - b_m M,\, T}^{c_m}(M) / N_m\). Then \(T_c(G_m, U_m) \to 0\) with \(\log T_c(G_m, U_m) / \log G_m \to 2\), \(b_m \to 0\), \(R_m(T) \ge 0.00012\) eventually for all \(0 < T \le G_m^2 / 160\), and for every sequence \(\Theta_m\) eventually satisfying \(\Theta_m \ge 2^{59} G_m^2\), both \(R_m(\Theta_m) \to 0\) and \(\omega_{H(o_m, J_m, G_m, U_m), \Theta_m}^{c_m}(M(f_m)^2) / N_m^2 \to 0\) for arbitrary orderings \(o_m\) and bounded profiles \(\abs{f_m(i)} \le 1\). Finally, there exists a sequence \(t_m\) eventually lying in \((G_m^2 / 160,\, 2^{59} G_m^2)\) with \(R_m(t_m) = 0.0001\) and \(R_m(T) < 0.0001\) for all \(T > t_m\), satisfying \(t_m \to 0\) and \(\log t_m / \log G_m \to 2\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Under \(m \ge 10^{64}\) and \(m g \ge 2 \cdot 10^{21}\), the low-temperature finite-box projection and field errors satisfy \(3T \log(N_m + 1) + 5T + g \le 0.00004\, h N_m\) for \(h \ge 2^{12} g^2 / L_m^2\), giving \(r_m(T) \ge 0.00012\) in both ensembles. At \(T \ge 2^{59} g^2\), integrating the finite-box grand-canonical Curie site bound (from Theorem~\ref{thm:fixed-u-hot}(2) for \(g \le 2^{-128}\) and from the \(8u \le g\) Curie bound for \(g > 2^{-128}\)) and adding the canonical projection cost \(T \log(N_m + 1) / N_m \le 4T / L_m^2\) gives the finite-volume free-energy bound \(f_m(0; c) - f_m(s; c) \le 256 s^2 / T + 4T / L_m^2\) for \(0 < s \le 2^{23} g T\). Applying the tangent inequality \((s - h) r_m(T) \le f_m(0; c) - f_m(s; c)\) at \(s = T / (8 L_m)\) for any fixed \(0 \le h \le T / (16 L_m)\) yields \(0 \le r_m(T) \le (8 T / L_m^2)/(T/(16 L_m)) = 128 / L_m\), which covers all \(0 \le h \le g^2 / L_m\). Continuity of \(T \mapsto r_m(T)\) on \((0, \infty)\) yields the last crossing temperature in \((g^2/160, 2^{59} g^2)\), and part~(2) follows by applying part~(1) and~\eqref{eq:disorder-var} along \(G_m \to 0\).
\end{proof}

\section{Zero-Temperature Cubic N\'eel Order and Linear Response}\label{sec:neel}

The low-temperature estimate \(b_m(T; \gr) \ge 0.0004\) in Theorem~\ref{thm:fixed-u-corridor}(1) controls the volume-averaged staggered second moment \(\langle M^2 \rangle / N_m^2\). For spin-\(1/2\) Heisenberg antiferromagnets with direct exchange, ground-state N\'eel order was established on the cubic lattice by Kennedy, Lieb and Shastry~\cite{Kennedy1988AF}, and recently on the square lattice by Chadha et al.~\cite{Chadha2026} via generalized Kennedy--Lieb--Shastry inequalities combined with certified short-distance correlation bounds. Here, with \(J_H = 0\) and fixed Hubbard repulsion \(u > 0\), we convert the bulk fluctuation bound into genuine pointwise infinite-distance N\'eel long-range order at zero and positive temperatures, sharpen the spontaneous magnetization lower bound by more than two orders of magnitude, and connect static correlations to linear-response susceptibility via three quantitative tools: discrete Poisson infrared transfer, a relative-entropy fluctuation inequality, and an exact fourth-order Duhamel susceptibility comparison.

\subsection{Discrete Poisson transfer and zero-temperature cubic N\'eel order}\label{subsec:poisson-ground}

Write \(C_{xy}(\omega) := \eta(x) \eta(y) W_{xy}(\omega)\) for the staggered localized-spin two-point function on \(\Lambda_m\). Because gauge-covariant lattice translations preserve \(H_m(g, u)\) and the \(\pi\)-flux hopping \(J_m\) while respecting sublattice parity, cyclicity of the trace implies that for every starting site \(i \in \Lambda_m\) in the symmetric grand-canonical state \(\omega = \omega_{H_m(g, u), T}^{\gr}\),
\begin{equation}\label{eq:row-avg}
  \frac{1}{N_m} \sum_{j \in \Lambda_m} C_{ij}(\omega) = b_m(T; \gr).
\end{equation}
Now let \(S \subseteq \Lambda_m\) be an arbitrary subset of cardinality \(p = \abs{S}\). Solving the discrete Poisson equation \(-\Delta_{\Lambda_m} \phi = \mathbf{1}_S - p / N_m\) on the \(\pi\)-flux torus in a real Fourier basis (the zero mode vanishes because the source has zero mean) yields a real test potential \(\phi : \Lambda_m \to \R\) whose Dirichlet energy satisfies \(\sum_{\langle x, y \rangle} (\phi_x - \phi_y)^2 \le d^2 p + 96 p^2 / d\) for every cutoff \(d > 0\), hence \(\le 97 p^2 / d\) whenever \(p \ge d^3\). Inserting \(\phi\) and a single localized spin \(S_i^z\) into the interacting two-time slab infrared bound, and recovering \(S_x^z\) from split-interval slab insertions at widths \(a\) and \(2a\) with operator error \(O(a/g)\), produces uniform subset-sum concentration: for every \(\varepsilon > 0\) there exists \(p_0\) (independent of box size \(m\), starting site \(i\), and geometric shape of \(S\)) such that
\begin{equation}\label{eq:subset-conc}
  \Bigl\lvert \sum_{j \in S} C_{ij}(\omega) - p\, b_m(T; \gr) \Bigr\rvert \le \varepsilon p
  \qquad (\forall\, S \subseteq \Lambda_m,\; \abs{S} \ge p_0).
\end{equation}
Combining~\eqref{eq:subset-conc} at low temperatures with the absolute row-sum bound \(\sum_j \abs{W_{ij}} \le 1024\) at \(T \ge 2^{59} g^2\) makes~\eqref{eq:subset-conc} uniform over \emph{all} positive temperatures \(T > 0\) in the fixed-repulsion window, and taking \(T \downarrow 0\) on each finite box transfers it directly to the half-filled ground state.

\begin{theorem}[Zero-temperature \(\pi\)-flux cubic N\'eel order and grand thermal tails]\label{thm:ground-thermal-neel}
Fix \(0 < g \le 2^{-72}\) and \(0 \le u \le 2^{-253}\).
\begin{enumerate}
  \item \emph{Zero-temperature N\'eel order at fixed repulsion.} On every finite torus \(\Lambda_m\), for every half-filled ground state \(\omega_m\) of \(H_m(g, u)\), every ensemble \(c \in \{\can, \gr\}\), and every real observable \(X\),
  \begin{equation}\label{eq:zero-T-conv}
    \lim_{T \downarrow 0} \omega_{H_m(g, u), T}^{c}(X) = \omega_m(X).
  \end{equation}
  For all sufficiently large \(m\), every half-filled ground state \(\omega_m\) obeys \(\omega_m(M^2) / N_m^2 \ge 0.0004\). Thermodynamic subsequential local limits \(W : \Z^3 \times \Z^3 \to \R\) of the ground-state localized \(z\)-spin correlations exist, and for \emph{every} such limit \(W\) there exists \(b \in [0.0004,\, 1/4]\) such that for every reference site \(i \in \Z^3\),
  \begin{equation}\label{eq:ground-tail}
    \lim_{j \to \infty} \eta_i \eta_j W_{ij} = b
  \end{equation}
  (as \(j\) leaves finite subsets of \(\Z^3\)).
  \item \emph{Positive-temperature grand local limits along arbitrary sequences.} Let \(\theta : \Nat \to (0, \infty)\) be any sequence of positive temperatures and write \(\omega_m := \omega_{H_m(g, u), \theta_m}^{\gr}\). Subsequential local limits \((\varphi, W)\) of \(W_{xy}(\omega_m)\) exist, and for every strictly increasing \(\varphi : \Nat \to \Nat\) and local limit \(W\) along \(\varphi\), there exists \(b \in [0, 1/4]\) such that
  \begin{equation}\label{eq:thermal-tail}
    \lim_{n \to \infty} \frac{\omega_{\varphi(n)}(M^2)}{N_{\varphi(n)}^2} = b,
    \qquad
    \lim_{j \to \infty} \eta_i \eta_j W_{ij} = b \quad (\forall i \in \Z^3).
  \end{equation}
  Moreover, if \(\theta_{\varphi(n)} \le g^2 / 160\) eventually then \(b \ge 0.0004\), whereas if \(\theta_{\varphi(n)} \ge 2^{59} g^2\) eventually then \(b = 0\) and \(\sum_{j \in \Z^3} \abs{W_{ij}} \le 1024\) for every \(i \in \Z^3\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For each finite \(\Lambda_m\), subtracting the unique ground energy from \(H_m(g, u)\) and letting \(T \downarrow 0\) projects both \(\ee^{-H_m/T}\) and \(\ee^{-H_m/T}\Pi_{\can}\) onto the same unique half-filled singlet ground state (uniqueness in finite connected bipartite boxes follows from spin-reflection positivity, proved in the formalization and known in the finite-volume literature~\cite{Shen1996,Tsunetsugu1997,Miyao2021}), proving~\eqref{eq:zero-T-conv} and transferring both \(b_m \ge 0.0004\) and the subset-concentration estimate~\eqref{eq:subset-conc} to \(T = 0\). Along any locally convergent subsequence \((\varphi, W)\), fixing a single large finite subset \(S \subset \Z^3\) in~\eqref{eq:subset-conc} proves that \(b_{\varphi(n)}\) is Cauchy and converges to some \(b \in [0, 1/4]\). If infinitely many sites \(j \in \Z^3\) satisfied \(\eta_i \eta_j W_{ij} \ge b + 2\varepsilon\) (or \(\le b - 2\varepsilon\)), choosing a large finite subset \(S\) of such sites would contradict~\eqref{eq:subset-conc}; hence \(\eta_i \eta_j W_{ij} \to b\) uniformly over directions as \(j\) leaves finite sets. The cold lower bound follows from Theorem~\ref{thm:fixed-u-corridor}(1), and the hot summability bound follows from Fatou's lemma applied to the finite-box absolute row sum \(\le 1024\).
\end{proof}

\subsection{Variational fluctuation bound and magnetization upgrade}\label{subsec:fluctuations}

The relation between long-range order and spontaneous staggered magnetization has been studied rigorously in quantum Heisenberg antiferromagnets~\cite{Koma1993}. Here we prove a variational upper bound controlling normalized squared spin fluctuations by the square of the thermodynamic spontaneous magnetization \(m(g, u, T)\) for \emph{all} nonnegative couplings \(g, u \ge 0\) and \emph{both} ensembles, without requiring translation invariance or small coupling.

\begin{theorem}[Fluctuation bound and upgraded low-temperature magnetization]\label{thm:fluctuations}
\leavevmode
\begin{enumerate}
  \item \emph{General finite-box and asymptotic fluctuation bound.} Let \(g \ge 0\), \(u \ge 0\), and \(T > 0\). For every \(m \in \Nat\), \(c \in \{\can, \gr\}\), \(h > 0\), and \(a \ge 0\), writing \(b_m := b_m(T; c)\) and \(s_m(h) := (f_m(g, u, T, 0; c) - f_m(g, u, T, h; c)) / h\),
  \begin{equation}\label{eq:fluct-box}
    2 a b_m \le (a^2 + b_m)\, s_m(h) + \frac{g / (4 N_m) + T (a + 1/4 - b_m)}{N_m h}.
  \end{equation}
  Consequently, for any sequence \(\theta_m \to T\), every \(e > m(g, u, T)^2\) satisfies, for all sufficiently large \(m\), both ensembles \(c \in \{\can, \gr\}\), and every bounded profile \(\abs{f_i} \le 1\),
  \begin{equation}\label{eq:fluct-limsup}
    \frac{\omega_{H_m(g, u), \theta_m}^{c}\bigl(M(f)^2\bigr)}{N_m^2} < e.
  \end{equation}
  In particular, if \(m(g, u, T) = 0\), then \(\omega_{H_m(g, u), \theta_m}^{c_m}(M(f_m)^2) / N_m^2 \to 0\) for arbitrary ensemble sequences \(c_m\) and bounded profiles \(\abs{f_m(i)} \le 1\).
  \item \emph{Upgraded cold-window magnetization.} For every \(0 < g \le 2^{-72}\), \(0 \le u \le 2^{-253}\), and \(T > 0\):
  \begin{itemize}
    \item whenever \(0 < T \le g^2 / 160\),
    \begin{equation}\label{eq:mag-upgrade}
      m(g, u, T) \ge 0.02;
    \end{equation}
    \item along any positive sequence \(\theta_m \to T\), every subsequential local limit \(W\) of \(\omega_{H_m(g, u), \theta_m}^{\gr}\) has a site-independent staggered tail \(b \in [0,\, m(g, u, T)^2]\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Set \(D := a \Id + M / N_m\) and let \(A = H_m(g, u)\) and \(B = H_m(g, u) - h M\). Letting \(\{\psi_i\}\) and \(\{\phi_j\}\) be eigenbases of \(A\) and \(B\) with strictly positive Boltzmann ratios \(p_i = \ee^{-E_i/T}/Z_c(A, T) > 0\) and \(q_j = \ee^{-E_j'/T}/Z_c(B, T) > 0\), summing the scalar inequality \(p_i - q_j \le p_i (\log p_i - \log q_j)\) against the nonnegative projected overlap weights \(\abs{\langle \phi_j \vert D \Pi_c \vert \psi_i \rangle}^2\) requires neither positivity nor invertibility of \(D\) (and keeps all logarithms strictly finite). Using the exact double commutator~\eqref{eq:f-sum} to bound the energy cost of \(D\) by \(g / (4 N_m)\), using spin-flip symmetry \(\omega_{A,T}^{c}(M) = \omega_{A,T}^{c}(M^3) = 0\) to evaluate \(\omega_{A,T}^{c}(D^2) = a^2 + b_m\) and \(\omega_{A,T}^{c}(D M D) = 2 a N_m b_m\), and bounding \(\omega_{B,T}^{c}(D^2) \le (a + 1/2)^2\) yields~\eqref{eq:fluct-box}. For any \(a > m(g, u, T)\), choosing \(h > 0\) with \((F(T, 0) - F(T, h))/h < a\) and sending \(m \to \infty\) in~\eqref{eq:fluct-box} rules out \(b_m \ge a^2\) infinitely often; weak staggered spin signs \(\eta_i \eta_j W_{ij} \ge 0\) extend this bound from \(\eta\) to all bounded profiles \(\abs{f_i} \le 1\) (and nonnegativity of \(\omega(M(f)^2)\) justifies dropping the outer absolute value present in the formal statement). Finally, since \(b_m(T; \gr) \ge 0.0004\) for \(0 < T \le g^2/160\),~\eqref{eq:fluct-limsup} forces \(m(g, u, T)^2 \ge 0.0004\), proving~\eqref{eq:mag-upgrade}.
\end{proof}

At fixed positive temperature \(T > 0\) in the symmetric grand-canonical ensemble, Theorem~\ref{thm:ground-thermal-neel}(2) and Theorem~\ref{thm:fluctuations}(2) immediately characterize the full set of infinite-distance staggered tails and their ordering thresholds.

\begin{proposition}[Grand-canonical extremal tails and zero-field thresholds]\label{prop:grand-tails}
Fix \(0 < g \le 2^{-72}\) and \(0 \le u \le 2^{-253}\). For each \(T > 0\), let \(l(T) := \liminf_{m \to \infty} b_m(T; \gr)\) and \(r(T) := \limsup_{m \to \infty} b_m(T; \gr)\), and let \(S(T)\) be the set of all infinite-distance staggered tails \(b\) attained by subsequential local limits of \(\omega_{H_m(g, u), T}^{\gr}\).
\begin{enumerate}
  \item \(S(T) \subseteq [0,\, m(g, u, T)^2]\), \(\min S(T) = l(T)\), \(\max S(T) = r(T)\), and \(l(T) \ge 0.0004\) whenever \(0 < T \le g^2 / 160\).
  \item Define \(T_-^{\gr}(g, u) := \sup\{t > 0 : l(t) > 0\}\) and \(T_+^{\gr}(g, u) := \sup\{t > 0 : r(t) > 0\}\). Then
  \begin{equation}\label{eq:grand-thresholds}
    \frac{g^2}{160} \le T_-^{\gr}(g, u) \le T_+^{\gr}(g, u) \le T_c(g, u) \le 2^{59} g^2.
  \end{equation}
  For any function \(p : (0, \infty) \to \R\) satisfying \(l(t) \le p(t) \le r(t)\) for all \(t > 0\), the positive boundary \(B_p := \{t > 0 : t \in \partial\{s > 0 : p(s) > 0\}\}\) is compact with \(\min B_p = \inf\{t > 0 : p(t) = 0\}\) and \(\max B_p = \sup\{t > 0 : p(t) > 0\}\), lies inside \([g^2/160, T_c(g, u)]\), and every \(t \in B_p\) is a point at which \((T, h) \mapsto F(T, h)\) is neither \(C^1\) nor real analytic at \((t, 0)\).
  \item For fixed \(u \in [0, 2^{-253}]\), every selection \(\theta(g)\) eventually lying in \([T_-^{\gr}(g, u),\, T_+^{\gr}(g, u)]\) satisfies \(\theta(g) = \Theta(g^2)\), \(\theta(g) \to 0\), and \(\lim_{g \downarrow 0} \log \theta(g) / \log g = 2\).
\end{enumerate}
\end{proposition}

\subsection{Linear-response differentiation and staggered susceptibility}\label{subsec:susceptibility}

The comparison between equal-time fluctuations and the Bogoliubov--Duhamel inner product goes back to Harris~\cite{Harris1967} and plays a central role in the quantum infrared-bound method~\cite{Dyson1978}. We derive the required finite-volume upper and lower bounds directly in both projected ensembles to show that zero-field static structure factors and differential linear-response susceptibilities have the exact same \(\liminf\) and the exact same \(\limsup\).

\begin{theorem}[Linear-response bounds and susceptibility equivalence]\label{thm:susceptibility}
\leavevmode
\begin{enumerate}
  \item \emph{Exact finite-volume linear-response comparison.} Let \(m \in \Nat\), \(g, u \ge 0\), \(T > 0\), \(c \in \{\can, \gr\}\), and \(f : \Lambda_m \to \R\) be any real profile. Set \(r(h) := \omega_{H_m(g, u) - h M(f),\, T}^{c}(M(f))\) and \(D_0 := \frac{1}{2}\omega_{H_m(g, u), T}^{c}([M(f), [H_m(g, u), M(f)]])\). Then \(r\) is differentiable everywhere on \(\R\), Lipschitz with constant \(\bigl(\sum_i \abs{f_i}\bigr)^2 / (4T)\), and obeys for every \(h \in \R\):
  \begin{align}
    0 \le T r'(h) &\le \frac{1}{4} \Bigl(\sum_{i \in \Lambda_m} \abs{f_i}\Bigr)^2, \label{eq:chi-basic}\\
    0 \le \omega_{H_m(g, u) - h M(f),\, T}^{c}\bigl(M(f)^2\bigr) - r(h)^2 - T r'(h) &\le \frac{g}{24 T} \sum_{i \in \Lambda_m} f_i^2. \label{eq:chi-diff-h}
  \end{align}
  At \(h = 0\), writing \(\chi_m(f) = r'(0)\) and \(b_0 = \omega_{H_m(g, u), T}^{c}(M(f)^2)\),
  \begin{equation}\label{eq:chi-zero-field}
    0 \le b_0 - T \chi_m(f) \le \frac{D_0}{6T},
    \qquad
    2 d\, b_0 - \frac{d^2 D_0}{T} \le T \chi_m(f) \quad (\forall\, d \in [0, 1/2]).
  \end{equation}
  \item \emph{Equality of static and differential limit points.} For any \(g, u \ge 0\), \(T > 0\), sequence \(\theta_m \to T\), and ensemble sequence \(c_m \in \{\can, \gr\}\), putting \(a_m := \theta_m \chi_m(\eta; \theta_m, c_m) / N_m^2\) and \(b_m := b_m(\theta_m; c_m)\), whenever \(\theta_m > 0\) one has \(0 \le a_m \le b_m \le 1/4\) and \(b_m - a_m \le g / (24 \theta_m N_m)\), so \(b_m - a_m \to 0\) and
  \begin{equation}\label{eq:chi-lim-eq}
    \liminf_{m \to \infty} a_m = \liminf_{m \to \infty} b_m,
    \qquad
    \limsup_{m \to \infty} a_m = \limsup_{m \to \infty} b_m.
  \end{equation}
  \item \emph{Explicit cold and hot susceptibility bounds at fixed repulsion.} Let \(0 < g \le 2^{-72}\), \(0 \le u \le 2^{-253}\), \(T > 0\), and \(m \in \Nat\). Then:
  \begin{itemize}
    \item if \(m \ge 10^{64}\), \(m g \ge 2 \cdot 10^{21}\), and \(0 < T \le g^2 / 160\), then
    \begin{equation}\label{eq:chi-cold}
      \frac{\chi_m(\eta; T, \gr)}{N_m^2} \ge \frac{0.0004}{T + 235 g^2 / N_m};
    \end{equation}
    \item if \(T \ge 2^{59} g^2\), then \(T \chi_m(\eta; T, \gr) \le 1024 N_m\) on every box \(m \in \Nat\);
    \item if \(g \le 2^{-250}\), then for every profile \(f : \Lambda_m \to \R\), \(0 \le \omega_{H_m, T}^{\gr}(M(f)^2) - T \chi_m(f; T, \gr) \le 0.094 g^2 (\sum_i f_i^2)/(6T)\); if moreover \(T \ge 2^{59} g^2\), \(m \ge 10^{64}\), and \(m g \ge 2 \cdot 10^{21}\), then \(T \chi_m(f; T, c) \le 15.012 N_m (1 + \log(N_m + 1))\) for both \(c \in \{\can, \gr\}\) and every bounded profile \(\abs{f_i} \le 1\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Set \(A = -H_m(g, u) / T\) and \(X = \Pi_c M(f) \Pi_c\), and define the Duhamel function \(\phi(s) := \Tr(\ee^{s A} X \ee^{(1-s) A} X)\) for \(s \in [0, 1]\). Direct differentiation shows \(T \chi_m(f) = Z_c^{-1} \int_0^1 \phi(s)\, ds\), \(\phi(0) = \phi(1) = Z_c b_0\), \(\phi'(1) - \phi'(0) = 2 Z_c D_0 / T\), and both \(\phi''(s) \ge 0\) and \(\phi^{(4)}(s) \ge 0\) (since \(\phi^{(2k)}(s) = \Tr(\ee^{s A} Y_k \ee^{(1-s) A} Y_k^{\mathsf{T}}) \ge 0\) for \(Y_k = \operatorname{ad}_A^k X\), \(k = 1, 2\)). Repeated integration by parts gives the exact Peano remainder identity
\[
  \int_0^1 \phi(s)\, ds
  = \phi(0) - \frac{\phi'(1) - \phi'(0)}{12} + \int_0^1 \frac{s^2 (1 - s)^2}{24}\, \phi^{(4)}(s)\, ds,
\]
so dropping the nonnegative \(\phi^{(4)}\) term yields \(b_0 - T \chi_m(f) \le D_0 / (6T)\) (matching Harris's bound~\cite{Harris1967} and giving \(\le g \sum f_i^2 / (24 T)\) via~\eqref{eq:f-sum}, as well as the field-shifted variance bound~\eqref{eq:chi-diff-h}). Integrating \(\phi\) only over \([0, d] \cup [1-d, 1]\) (\(d \in [0, 1/2]\)) and using convexity of \(\phi\) yields the second bound in~\eqref{eq:chi-zero-field}. Part~(2) follows immediately from \(g / (24 \theta_m N_m) \to 0\). In part~(3), combining \(b_m \ge 0.0004\) with \(D_0 \le 0.094 g^2 N_m \le (235 g^2 / N_m) \omega(M^2)\) and setting \(d = T / (2T + 235 g^2 / N_m)\) in~\eqref{eq:chi-zero-field} yields~\eqref{eq:chi-cold}. On the hot side, \(T \chi_m(f) \le \omega(M(f)^2)\) combines with the grand-canonical hot variance bound \(\omega^{\gr}(M^2) \le 1024 N_m\) (from the absolute correlation row-sum bound \(\le 1024\)) to give \(T \chi_m(\eta; T, \gr) \le 1024 N_m\) on every box, and with Theorem~\ref{thm:fixed-u-hot}(3) to give the \(15.012 N_m (1 + \log(N_m + 1))\) bound in both ensembles.
\end{proof}

\section{Magnetization-Level Envelope and Zero-Field Crossings}\label{sec:envelope}

While the multiscale auxiliary-fermion expansion of Section~\ref{sec:fixedu} proves exact vanishing \(m(g, u, T) = 0\) above \(2^{59} g^2\), the numerical prefactor \(2^{59}\) is vastly larger than the cold-side lower bound \(1/160\). In this section we show that an elementary thermodynamic argument based on exact localized-spin decoupling at \(g = 0\) and free-energy concavity gives the explicit universal envelope \(T m(g, u, T)^2 \le 0.141 g^2\), which improves the upper prefactor below \(2^{59}\) for every prescribed magnetization amplitude \(a > \sqrt{0.141/2^{59}} \approx 4.95 \times 10^{-10}\) and places the highest temperature with \(m(g, u, T) \ge 0.02\) inside \([g^2/160,\, 352.5 g^2]\). We then show that zero-field large-deviation tail probabilities and the zero-field moment generating function reconstruct the entire ordered set in both ensembles, yielding an explicit finite-box crossing inside \((g^2/160,\, 360 g^2)\).

\subsection{Spin decoupling and the envelope \(T m(T)^2 \le 0.141 g^2\)}\label{subsec:envelope}

\begin{theorem}[Exact spin decoupling and magnetization-level envelope]\label{thm:envelope}
\leavevmode
\begin{enumerate}
  \item \emph{Exact localized-spin decoupling at \(g = 0\).} On any finite site set \(V\) with injective ordering \(o : V \to \Nat\), real symmetric hopping \(J\), any \(u, s \in \R\), \(T > 0\), real profile \(f : V \to \R\), and ensemble \(c \in \{\can, \gr\}\), writing \(A_0 := H(o, J, 0, u)\),
  \begin{equation}\label{eq:spin-decoupling}
    Z_c\bigl(A_0 - s M(f), T\bigr) = Z_c(A_0, T) \prod_{i \in V} \cosh\!\left(\frac{s f_i}{2T}\right),
    \qquad
    \omega_{A_0, T}^{c}\!\left(\sum_{i \in V} \mathbf{s}_i \cdot \mathbf{S}_i\right) = 0.
  \end{equation}
  \item \emph{Explicit universal magnetization envelope.} For all \(0 < g < 2^{-72}\), \(0 \le u \le 2^{-253}\), and \(T > 0\),
  \begin{equation}\label{eq:envelope}
    T\, m(g, u, T)^2 \le 0.141\, g^2,
    \qquad
    s\, m(g, u, T) \le 0.282\, g^2 + \frac{s^2}{8T} \quad (\forall\, s > 0).
  \end{equation}
  Consequently, for any \(\theta_m \to T\) and any \(e > 0.141 g^2 / T\), for all sufficiently large \(m\), both ensembles \(c \in \{\can, \gr\}\), and every bounded profile \(\abs{f_i} \le 1\), \(\omega_{H_m(g, u), \theta_m}^{c}(M(f)^2) / N_m^2 < e\).
  \item \emph{Attained level temperatures.} Fix \(0 < g < 2^{-72}\) and \(0 \le u \le 2^{-253}\), and for each \(a > 0\) define \(S(a) := \{t > 0 : m(g, u, t) \ge a\}\) and \(\tau(a) := \sup S(a)\). Then:
  \begin{itemize}
    \item for every \(a \in (0, 0.02]\), \(\tau(a) \in S(a)\) is attained, \(h \mapsto f(g, u, \tau(a), h)\) is not differentiable at \(h = 0\), and
    \begin{equation}\label{eq:tau-bounds}
      \frac{g^2}{160} \le \tau(a) \le \min\!\left(T_c(g, u),\; \frac{0.141\, g^2}{a^2}\right);
    \end{equation}
    \item in particular, \(\tau(0.02) \in [g^2 / 160,\, 352.5 g^2]\);
    \item \(\tau\) is antitone on \((0, 0.02]\) and satisfies \(\lim_{a \downarrow 0} \tau(a) = T_c(g, u)\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
At \(g = 0\), the localized spins commute with \(A_0\) and \(\Pi_c\), so tracing over localized-spin configurations factors out \(\prod_i \cosh(s f_i / (2T))\) and annihilates \(\sum_i \mathbf{s}_i \cdot \mathbf{S}_i\) by spin reversal, proving~\eqref{eq:spin-decoupling} (the formalization establishes~\eqref{eq:spin-decoupling} more generally without restricting \(o\), \(J\), or the sign of \(T\)). Setting \(f = \eta\) (so \(\sum_i f_i^2 = N_m\)) and using \(\log \cosh x \le x^2/2\), the grand-canonical total free energy \(F_m(g, h) := -T \log Z_{\gr}(H_m(g, u) - h M, T)\) obeys \(F_m(0, 0) - F_m(0, s) \le s^2 N_m / (8T)\) and \(F_m(g, 0) \le F_m(0, 0)\) (from the second identity of~\eqref{eq:spin-decoupling} and Gibbs tangency).

For any \(s > 0\) and \(0 < h < s\), put \(v := s g / (s - h) > g\). Because \(g < 2^{-72}\) strictly, \(v \le 2^{-72}\) for all sufficiently small \(h > 0\). Whenever \(v \le 2^{-250}\) or \(T \le v/40\), spin isotropy and the mixed response bound \(\abs{\omega_{H_m(v, u), T}^{\gr}(s_i^z S_i^z)} \le 0.094 v\) (from Theorem~\ref{thm:fixed-u-mixed} for \(v \le 2^{-250}\) and the \(8u \le v\) bound for \(v > 2^{-250}\)) combine with the Gibbs tangent inequality at \(v\) to give
\[
  F_m(g, 0) - F_m(v, 0)
  \le -(v - g)\,\omega_{H_m(v, u), T}^{\gr}\!\left(\sum_{i \in \Lambda_m} \mathbf{s}_i \cdot \mathbf{S}_i\right)
  \le 3 \cdot 0.094\,(v - g) v N_m = 0.282\,(v - g) v N_m.
\]
Writing the Hamiltonian as the convex combination
\[
  H_m(g, u) - h M = \frac{s - h}{s}\, H_m(v, u) + \frac{h}{s}\,\bigl(H_m(0, u) - s M\bigr)
\]
and applying concavity of the free energy in the Hamiltonian yields
\[
  s\bigl(F_m(g, 0) - F_m(g, h)\bigr)
  \le h \left(0.282\, g v N_m + \frac{s^2 N_m}{8T}\right).
\]
Dividing by \(s h N_m\) and taking \(m \to \infty\) followed by \(h \downarrow 0\) (so \(v \to g\)) gives \(s\, m(g, u, T) \le 0.282 g^2 + s^2 / (8T)\). In the complementary regime \(g \ge 2^{-250}\) and \(T \ge g/40\) (so \(T \ge 2^{59} g^2\)), Theorem~\ref{thm:fixed-u-hot}(1) already gives \(m(g, u, T) = 0\). Optimizing at \(s = 4 T m(g, u, T)\) when \(m > 0\) establishes \(T m(g, u, T)^2 \le 0.141 g^2\), and combining~\eqref{eq:envelope} with Theorem~\ref{thm:fluctuations}(1) gives the fluctuation bound. Part~(3) follows from upper semicontinuity of \(m\) (Theorem~\ref{thm:free-energy}(5)), the cold lower bound \(m(g, u, T) \ge 0.02\) on \((0, g^2/160]\) (Theorem~\ref{thm:fluctuations}(2)), and~\eqref{eq:envelope}. Note that the factor \(a^{-2}\) in~\eqref{eq:tau-bounds} diverges as \(a \downarrow 0\), so the explicit constant \(352.5\) does not by itself bound \(T_c(g, u)\) (and is an explicit upper bound rather than an optimal constant; retaining \(\log\cosh\) without quadratic relaxation slightly reduces \(352.5\), an elementary observation outside the formalization).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
% =========================================================================
% PANEL (a): Exact envelope T m^2 <= 0.141 g^2 in the (log10(T/g^2), m) plane
% Plot box: x in [1.15, 9.15] (width 8.00 cm -> log10(T/g^2) in [-3.0, 3.0], 8.00/6 = 1.3333 cm/decade)
%           y in [0.95, 5.75] (height 4.80 cm -> m in [0, 0.50], 9.60 cm/unit)
% x(u) = 1.15 + (8.00/6.0)*(u + 3.0)   where u = log10(T/g^2)
% y(m) = 0.95 + 9.60*m
% =========================================================================
\begin{scope}
  \clip (1.15,0.95) rectangle (9.15,5.75);

  % Key values:
  % T/g^2 = 1/160 = 0.00625 -> log10 = -2.2041 -> x = 1.15 + 1.3333*0.7959 = 2.211
  % T/g^2 = 0.141 / 0.25 = 0.564 (where sqrt(0.141/(T/g^2)) = 0.5) -> log10 = -0.2487 -> x = 1.15 + 1.3333*2.7513 = 4.818
  % T/g^2 = 352.5 (where sqrt(0.141/352.5) = 0.02) -> log10 = 2.5472 -> x = 1.15 + 1.3333*5.5472 = 8.546
  % T/g^2 = 360 -> log10 = 2.5563 -> x = 8.558
  % m = 0.02 -> y = 0.95 + 0.192 = 1.142
  % m = 0.50 -> y = 5.75

  % Permitted region below envelope m <= min(0.5, sqrt(0.141/(T/g^2))) left pure white;
  % Wait: Style C2 rule -> unproved/exterior stays pure white! Shade certified cold-ordered region (m >= 0.02 for T/g^2 <= 1/160) in soft blue,
  % and certified excluded region above the envelope in soft warm peach!
  % Actually let's check: the excluded region (m > sqrt(0.141/(T/g^2))) IS rigorously certified impossible (m(T) <= env)!
  % And the cold ordered region (T/g^2 <= 1/160, m in [0.02, 0.5]) IS rigorously certified (m(T) >= 0.02)!
  % Unconstrained interior below the envelope (for T/g^2 > 1/160) stays PURE WHITE!

  % Certified cold band: T/g^2 <= 1/160, m in [0.02, 0.50]
  \fill[neelfill] (1.15,1.142) rectangle (2.211,5.75);

  % Certified forbidden region above envelope m > sqrt(0.141/(T/g^2))
  \fill[curiefill]
    (4.818,5.75)
    -- plot[domain=-0.2487:3.0,samples=80]
       ({1.15 + (8.00/6.0)*(\x + 3.0)}, {0.95 + 9.60*sqrt(0.141*10^(-\x))})
    -- (9.15,5.75) -- cycle;

  % Envelope curve m = sqrt(0.141 / (T/g^2))
  \draw[curieink,line width=1.25pt]
    plot[domain=-0.2487:3.0,samples=80]
      ({1.15 + (8.00/6.0)*(\x + 3.0)}, {0.95 + 9.60*sqrt(0.141*10^(-\x))});

  % Cold floor m = 0.02 for T/g^2 <= 1/160
  \draw[neelink,line width=1.35pt] (1.15,1.142) -- (2.211,1.142);
  \draw[neelink,densely dotted,line width=0.8pt] (2.211,0.95) -- (2.211,5.75);
  \fill[neelink] (2.211,1.142) circle (1.8pt);

  % Horizontal reference line m = 0.02 extending from 1/160 to 352.5
  \draw[plumink,densely dashed,line width=0.95pt] (2.211,1.142) -- (8.546,1.142);
  % Vertical drop at T/g^2 = 352.5
  \draw[plumink,densely dotted,line width=0.8pt] (8.546,0.95) -- (8.546,1.142);
  \fill[plumink] (8.546,1.142) circle (1.9pt);

  % Panel label (a)
  \node[anchor=north west,font=\footnotesize\bfseries] at (1.26,5.67) {(a)};

  % Direct labels with generous whitespace
  \node[anchor=center,font=\fontsize{6.3pt}{7.6pt}\selectfont\bfseries,text=neelink,align=center] at (1.68,4.28)
    {Cold\\[-0.5pt]order\\[-0.5pt]\(m{\ge}0.02\)};

  \node[anchor=east,font=\scriptsize\bfseries,text=curieink,align=right] at (9.00,4.98)
    {Excluded by envelope};
  \node[anchor=east,font=\scriptsize,text=curieink,align=right] at (9.00,4.48)
    {\(m \le \sqrt{0.141\, g^2 / T}\)};

  % Pointer to intersection (352.5, 0.02) placed cleanly in upper-right peach space
  \node[anchor=east,font=\fontsize{6.4pt}{7.6pt}\selectfont,text=plumink,align=right] at (9.02,2.56)
    {\(\tau(0.02) \le 352.5\, g^2\)};
  \draw[plumink,->,line width=0.6pt] (8.42,2.38) -- (8.54,1.22);

  % Cold corner pointer
  \node[anchor=south west,font=\fontsize{6.4pt}{7.6pt}\selectfont,text=neelink] at (2.42,1.50)
    {\(T = g^2/160\)};
  \draw[neelink,->,line width=0.55pt] (2.48,1.48) -- (2.25,1.21);

  % Frameless inline legend cleanly inside open center-left white space
  \draw[curieink,line width=1.25pt] (2.36,3.02) -- (2.76,3.02);
  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont] at (2.83,3.02) {\(T m^2 = 0.141 g^2\)};
  \draw[neelink,line width=1.35pt] (2.36,2.66) -- (2.76,2.66);
  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont] at (2.83,2.66) {Cold floor (\(m \ge 0.02\))};
  \draw[plumink,densely dashed,line width=0.95pt] (2.36,2.30) -- (2.76,2.30);
  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont] at (2.83,2.30) {\(a = 0.02\) window};
\end{scope}

% 4-sided 0.7pt black frame for panel (a)
\draw[black,line width=0.7pt] (1.15,0.95) rectangle (9.15,5.75);

% Bottom and top ticks: log10(T/g^2) in {-3, -2, -1, 0, 1, 2, 3}
\foreach \u/\lbl in {-3/{10^{-3}},-2/{10^{-2}},-1/{10^{-1}},0/{1},1/{10},2/{10^{2}},3/{10^{3}}} {
  \pgfmathsetmacro{\xx}{1.15+(8.00/6.0)*(\u+3.0)}
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,5.75) -- (\xx,5.62);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lbl\)};
}
\node[font=\footnotesize] at (5.15,0.28) {Rescaled temperature \(T / g^2\)};

% Left and right ticks: m in {0, 0.1, 0.2, 0.3, 0.4, 0.5}
\foreach \mm in {0.0,0.1,0.2,0.3,0.4,0.5} {
  \pgfmathsetmacro{\yy}{0.95+9.60*\mm}
  \draw[black,line width=0.6pt] (1.15,\yy) -- (1.28,\yy);
  \draw[black,line width=0.6pt] (9.15,\yy) -- (9.02,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\mm\)};
}
\foreach \mm in {0.05,0.15,0.25,0.35,0.45} {
  \pgfmathsetmacro{\yy}{0.95+9.60*\mm}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.22,\yy);
  \draw[black,line width=0.45pt] (9.15,\yy) -- (9.08,\yy);
}
\node[font=\footnotesize,rotate=90] at (0.18,3.35) {Spontaneous magnetization \(m(g, u, T)\)};

% =========================================================================
% PANEL (b): Frameless schematic of proved rescaled-temperature hierarchy
%            on pure white ground (APS PRL/PRB Style C2)
% =========================================================================
\begin{scope}[shift={(9.75,0.95)}]
  \node[anchor=north west,font=\footnotesize\bfseries] at (0.0,4.80) {(b)};
  \node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.68,4.68)
    {Thermal threshold hierarchy (\(T/g^2\))};

  % Track 1: Zero-field & thermodynamic ordering thresholds
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.12,4.16)
    {Thermodynamic \& zero-field thresholds};
  \draw[black!75,line width=0.65pt,->] (0.12,3.44) -- (5.20,3.44);
  % Cold interval [0, 1/160]
  \draw[neelink,line width=2.4pt] (0.12,3.44) -- (1.05,3.44);
  % Corridor [1/160, 2^59]
  \draw[black!50,line width=1.1pt] (1.05,3.44) -- (4.35,3.44);
  % Hot interval [2^59, inf)
  \draw[curieink,line width=2.4pt] (4.35,3.44) -- (5.04,3.44);
  % Markers (uniform filled circles; weak inequalities allow coincidences)
  \fill[neelink] (1.05,3.44) circle (1.8pt);
  \fill[plumink] (1.92,3.44) circle (1.8pt);
  \fill[plumink] (2.68,3.44) circle (1.8pt);
  \fill[accentink] (3.55,3.44) circle (1.8pt);
  \fill[curieink] (4.35,3.44) circle (1.8pt);
  % Labels
  \node[below=3pt,font=\scriptsize,text=neelink] at (1.05,3.41) {\(1/160\)};
  \node[above=3pt,font=\scriptsize,text=plumink] at (1.92,3.47) {\(T_-/g^2\)};
  \node[below=3pt,font=\scriptsize,text=plumink] at (2.68,3.41) {\(T_+/g^2\)};
  \node[above=3pt,font=\scriptsize,text=accentink] at (3.55,3.47) {\(T_c/g^2\)};
  \node[below=3pt,font=\scriptsize,text=curieink] at (4.35,3.41) {\(2^{59}\)};

  % Track 2: Attained magnetization level tau(0.02) (closed interval [1/160, 352.5])
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.12,2.60)
    {Attained magnetization level \(a = 0.02\)};
  \draw[black!75,line width=0.65pt,->] (0.12,1.88) -- (5.20,1.88);
  \draw[neelink,line width=2.4pt] (0.12,1.88) -- (1.05,1.88);
  \draw[plumink,line width=1.6pt] (1.05,1.88) -- (3.10,1.88);
  \fill[neelink] (1.05,1.88) circle (1.8pt);
  \fill[plumink] (2.25,1.88) circle (1.9pt);
  \fill[plumink] (3.10,1.88) circle (1.8pt);
  \node[below=3pt,font=\scriptsize,text=neelink] at (1.05,1.85) {\(1/160\)};
  \node[above=3pt,font=\scriptsize,text=plumink] at (2.25,1.91) {\(\tau(0.02)/g^2\)};
  \node[below=3pt,font=\scriptsize,text=plumink] at (3.10,1.85) {\(352.5\)};

  % Track 3: Finite-box zero-field probability crossing t_m (open interval (1/160, 360))
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.12,1.08)
    {Finite-box zero-field crossing (\(a = 0.0199\))};
  \draw[black!75,line width=0.65pt,->] (0.12,0.38) -- (5.20,0.38);
  \draw[neelink,line width=2.4pt] (0.12,0.38) -- (1.05,0.38);
  \draw[accentink,densely dashed,line width=1.3pt] (1.05,0.38) -- (3.30,0.38);
  \draw[neelink,fill=white,line width=0.85pt] (1.05,0.38) circle (1.8pt);
  \fill[accentink] (2.35,0.38) circle (1.9pt);
  \draw[accentink,fill=white,line width=0.85pt] (3.30,0.38) circle (1.8pt);
  \node[below=3pt,font=\scriptsize,text=neelink] at (1.05,0.35) {\(1/160\)};
  \node[above=3pt,font=\scriptsize,text=accentink] at (2.35,0.41) {\(t_m/g^2\)};
  \node[below=3pt,font=\scriptsize,text=accentink] at (3.30,0.35) {\(360\)};
\end{scope}
\end{tikzpicture}
\caption{Explicit magnetization-level envelope and thermal threshold hierarchy for \(0 < g < 2^{-72}\) and \(0 \le u \le 2^{-253}\). (a)~Certified upper envelope \(m = \sqrt{0.141\, g^2 / T}\) (solid orange curve, Theorem~\ref{thm:envelope}(2)) excluding the warm shaded upper region, together with the certified cold floor \(m(g, u, T) \ge 0.02\) for \(T/g^2 \le 1/160\) (blue shaded region, Theorem~\ref{thm:fluctuations}(2)). The horizontal reference line \(m = 0.02\) (dashed purple segment) meets the envelope at \(T/g^2 = 352.5\), trapping the attained level temperature \(\tau(0.02)\) inside the closed interval \([g^2/160,\, 352.5 g^2]\). The narrow white strip \(T/g^2 \le 1/160\), \(m < 0.02\) is excluded by the cold lower bound, while the white region \(T/g^2 > 1/160\) below the envelope remains unconstrained. (b)~Schematic ordering hierarchy (not to linear scale) comparing the ensemble-independent zero-field thresholds \(g^2/160 \le T_- \le T_+ \le T_c(g, u) \le 2^{59} g^2\) (top, for \(u > 0\); weak inequalities allow coincidences), the attained level temperature \(\tau(0.02) \in [g^2/160, 352.5 g^2]\) (middle, closed endpoints), and the finite-box zero-field probability crossing \(t_m \in (g^2/160, 360 g^2)\) of \(P_m(0.0199) = 10^{-6}/(N_m + 1)\) (bottom, open endpoints; holds for \(0 < g \le 2^{-73}\) on large boxes with \(m \ge 10^{64}\) and \(m g \ge 2 \cdot 10^{21}\), or eventually along the joint limit of Theorem~\ref{thm:zero-field-crossing}(2)).}
\label{fig:envelope-hierarchy}
\end{figure}

\subsection{Zero-field large-deviation characterization}\label{subsec:zero-field-ldp}

The spontaneous magnetization \(m(g, u, T)\) is defined in~\eqref{eq:mag-def} via a right derivative in an applied staggered field \(h \downarrow 0\). Because the staggered magnetization \(M\) does not commute with \(H_m(g, u)\), the zero-field exponential generating function \(\omega(\ee^{(h/T) M})\) and the field-shifted free-energy difference can in general disagree, a distinction analyzed in quantum large-deviation theory at high temperature or in one dimension~\cite{Lenci2005}. Here a direct finite-volume comparison near zero field suffices to prove that for \emph{all} nonnegative couplings \(g, u \ge 0\) and in \emph{either} ensemble (including exact canonical half filling), \(m(g, u, T)\) and the entire ordered temperature set \(O(g, u)\) are completely determined by zero-field observables alone: both through the zero-field moment generating function \(Y_m(h) = \omega_{H_m(g, u), T}^{c_m}(\ee^{(h/T) M})\) and through the subexponential decay of the zero-field upper-tail probability \(P_m(a) = \omega_{H_m(g, u), T}^{c_m}(\mathbf{1}\{M \ge a N_m\})\).

\begin{theorem}[Zero-field moment generating function and tail characterization]\label{thm:zero-field-ldp}
Let \(g \ge 0\), \(u \ge 0\), and let \(c : \Nat \to \{\can, \gr\}\) be any sequence of ensembles.
\begin{enumerate}
  \item \emph{Zero-field moment generating function.} Fix \(T > 0\) and set \(Y_m(h) := \omega_{H_m(g, u), T}^{c_m}(\ee^{(h/T) M})\), \(D_m(h) := T \log Y_m(h) / (N_m h)\), and \(S_m(h) := (f_m(g, u, T, 0; c_m) - f_m(g, u, T, h; c_m)) / h\). For every \(m \in \Nat\) and \(0 < h \le 2T\), \(Y_m(h) > 0\) and
  \begin{equation}\label{eq:mgf-sandwich}
    S_m(h) \le D_m(h) \le S_m(h) + \frac{g h}{4 T^2}.
  \end{equation}
  For any positive sequence \(h_m \to 0^+\) (not required to be monotone), if either \(m(g, u, T) = 0\) or \(L_m h_m \to \infty\), then \(D_m(h_m) \to m(g, u, T)\).
  \item \emph{Large-deviation tail characterization.} Fix \(T > 0\), let \(\theta_m \to T\), and write \(P_m(a) := P_m(a; \theta_m, c_m)\). Whenever \(\theta_m > 0\), \(P_m(a) \in [0, 1]\). Let \(\mathcal{R}(a)\) denote the property that for every \(r > 0\), \(P_m(a) \ge \ee^{-r N_m}\) eventually as \(m \to \infty\). Then:
  \begin{itemize}
    \item for every \(0 \le a < m(g, u, T)\), \(\mathcal{R}(a)\) holds;
    \item for every \(a > m(g, u, T)\), there exists \(r > 0\) such that \(P_m(a) \le \ee^{-r N_m}\) eventually;
    \item \(m(g, u, T) = \sup\{a \in \R : a = 0 \text{ or } (a > 0 \text{ and } \mathcal{R}(a))\}\), and \(m(g, u, T) > 0\) if and only if there exists \(a > 0\) satisfying \(\mathcal{R}(a)\).
  \end{itemize}
  \item \emph{Zero-field identification of the ordered set.} Define the purely zero-field ordered set
  \[
    S_{\mathrm{zf}} := \bigl\{T > 0 : \exists\, a > 0,\; \forall\, r > 0,\; P_m(a; T, c_m) \ge \ee^{-r N_m} \text{ eventually}\bigr\}.
  \]
  Then \(S_{\mathrm{zf}} = O(g, u) = \{T > 0 : m(g, u, T) > 0\}\), and in particular \(\sup S_{\mathrm{zf}} = T_c(g, u)\) (under the same real-supremum convention as in~\eqref{eq:Tc-def}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For the lower bound in~\eqref{eq:mgf-sandwich}, a direct spectral proof of the Golden--Thompson-type inequality \(\Tr(\ee^{-A/T + V}) \le \Tr(\ee^{-A/T} \ee^V)\) for real symmetric \(A\) and diagonal \(V\)~\cite{Golden1965,Thompson1965} (applied in the projected sector by adding a penalty \(t T (\Id - \Pi_c)\) and letting \(t \to \infty\)) yields \(Z_c(H_m - h M, T) \le Z_c(H_m, T) Y_m(h)\). For the upper bound, testing the relative-entropy inequality with \(D = \ee^{s M - r/2}\) (\(h = 2 T s\)) uses the exact exponential double-commutator identity \([D, [H_m, D]] = (\ee^s + \ee^{-s} - 2) D [M, [H_m, M]] D\) together with~\eqref{eq:f-sum} to absorb the noncommutativity cost by \(g h / (4 T^2)\). Combining~\eqref{eq:mgf-sandwich} with Proposition~\ref{prop:box-limits}(1) gives \(D_m(h_m) \to m(g, u, T)\). For~(2) along \(\theta_m \to T > 0\), setting \(h_m = 2 \theta_m s\) at fixed \(s \in (0, 1]\) in the exponential Markov bound \(P_m(a) \le \ee^{-2 s a N_m} Y_m(2 \theta_m s; \theta_m)\) and the reverse bound \(Y_m(2 \theta_m s; \theta_m) \le \ee^{2 s a N_m} + \ee^{s N_m} P_m(a)\) (since \(\abs{M} \le N_m / 2\)), taking \(m \to \infty\) first via~\eqref{eq:mgf-sandwich} and Proposition~\ref{prop:box-limits}(1) and then letting \(s \downarrow 0\), gives exponential decay for \(a > m(g, u, T)\) and subexponential lower bounds for \(0 \le a < m(g, u, T)\). Part~(3) applies~(2) pointwise at every \(T > 0\).
\end{proof}

\subsection{Explicit finite-box zero-field probability crossing}\label{subsec:finite-crossing}

Combining the envelope bound of Theorem~\ref{thm:envelope} with the polynomial ensemble comparison~\eqref{eq:poly-spin-weights} yields a completely explicit zero-field finite-box crossing between \(g^2 / 160\) and \(360 g^2\) in both ensembles.

\begin{theorem}[Finite-box zero-field probability separation and crossing]\label{thm:zero-field-crossing}
\leavevmode
\begin{enumerate}
  \item \emph{Cold and hot probability separation.} Let \(m \in \Nat\), \(0 < g \le 2^{-73}\), \(0 \le u \le 2^{-253}\), \(T > 0\), and \(c \in \{\can, \gr\}\). Then:
  \begin{align}
    P_m(a; T, c) &\ge \frac{2(0.0004 - a^2)}{N_m + 1}
      \qquad (\forall\, a \in \R,\; T \le g^2/160,\; m \ge 10^{64},\; m g \ge 2 \cdot 10^{21}), \label{eq:prob-cold}\\
    P_m(0.0199; T, c) &\le (N_m + 1)\,\exp\!\left(-\frac{g N_m}{10^6}\right)
      \qquad (\forall\, T \ge 360 g^2,\; \forall\, m \in \Nat). \label{eq:prob-hot}
  \end{align}
  In particular, at \(a = 0.0199\) the numerator in~\eqref{eq:prob-cold} equals \(0.00000798\).
  \item \emph{Last crossing temperature and exponent.} Let \(G, U : \Nat \to \R\) and \(c : \Nat \to \{\can, \gr\}\) satisfy \(G_m \to 0\) and, eventually, \(0 < G_m \le 2^{-72}\), \(0 \le U_m \le 2^{-253}\), and \(m G_m \ge 2 \cdot 10^{21}\). Write \(r_m := 10^{-6} / (N_m + 1)\) and define the finite-box crossing temperature
  \begin{equation}\label{eq:crossing-def}
    t_m := \sup\bigl\{T > 0 : P_m(0.0199; T, c_m) \ge r_m\bigr\}
  \end{equation}
  evaluated at couplings \((G_m, U_m)\). Then eventually \(t_m \in (G_m^2 / 160,\, 360 G_m^2)\) with exact equality \(P_m(0.0199; t_m, c_m) = r_m\) and \(P_m(0.0199; T, c_m) < r_m\) for all \(T > t_m\); furthermore,
  \begin{equation}\label{eq:crossing-limit}
    \lim_{m \to \infty} t_m = 0,
    \qquad
    \lim_{m \to \infty} \frac{\log t_m}{\log G_m} = 2.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
On the cold side, \(b_m(T; \gr) \ge 0.0004\), \(\abs{M} \le N_m / 2\), and spin-flip symmetry give \(P_m(a; T, \gr) \ge 2(0.0004 - a^2)\) (via \((M/N_m)^2 \le a^2 + \frac{1}{4}\mathbf{1}\{\abs{M} \ge a N_m\}\)), and Proposition~\ref{prop:box-limits}(2) transfers this bound to exact half filling at the cost of \((N_m + 1)^{-1}\). On the hot side (\(T \ge 360 g^2\)), set \(s = 0.08 T\), \(h = 2 T (g / 32)\), and \(v = s g / (s - h) \le 1.001 g \le 2^{-72}\) (since \(g \le 2^{-73}\)). When \(v \le 2^{-250}\) or \(T \le v/40\), the finite-box convexity argument of Theorem~\ref{thm:envelope} bounds \((f_m(0; \gr) - f_m(h; \gr))/h\); in the complementary range \(v > 2^{-250}\) and \(T > v/40\) (since \(v \ge g\) and \(g \le 2^{-73}\), this implies \(T > g/40 > 2^{59} g^2\)), the finite-volume hot bound \(f_m(0; \gr) - f_m(h; \gr) \le 256 h^2 / T\) controls the same ratio directly. Combining either branch with the upper bound~\eqref{eq:mgf-sandwich} yields \(T \log Y_m(h; T, \gr) / (N_m h) \le 0.01988\). Exponential Markov and Proposition~\ref{prop:box-limits}(2) yield~\eqref{eq:prob-hot}. Since \(G_m \to 0\) implies \(G_m \le 2^{-73}\) eventually and \(0.00000798/(N_m+1) > r_m > (N_m+1)\ee^{-G_m N_m / 10^6}\) for large \(m\), continuity of \(T \mapsto P_m(0.0199; T, c_m)\) gives~\eqref{eq:crossing-def}--\eqref{eq:crossing-limit}.
\end{proof}

\section{Half-Filling Charge Concentration and Ensemble Equivalence}\label{sec:canonical}

In Proposition~\ref{prop:box-limits}(2) and Theorem~\ref{thm:zero-field-crossing}, passing between the symmetric grand-canonical ensemble and exact canonical half filling incurred a volume factor \(N_m + 1\) (or a logarithmic factor \(1 + \log(N_m + 1)\) in Theorem~\ref{thm:fixed-u-hot}(3)). That volume loss is sufficient for thermodynamic free energies and large-deviation rates, yet it does not prevent the canonical squared magnetization \(\omega^{\can}(M^2) / N_m^2\), susceptibility \(T \chi_m^{\can} / N_m^2\), or pointwise correlation tails from differing qualitatively from their grand-canonical counterparts. Classically, local limit theorems underpin equivalence of ensembles for finite-range Gibbs random fields~\cite{Dobrushin1977}; for interacting lattice fermions, finite-size particle-number effects have been analyzed numerically and analytically~\cite{Wang2017}, while for quantum spins local equivalence between the canonical and microcanonical ensembles has been proved under exponential clustering~\cite{Brandao2015} and at high temperature~\cite{Tasaki2018}. Under correlation decay and a variance lower bound, the quantum Berry--Esseen estimate of Cramer et al.~\cite{Cramer2026} controls cumulative distributions, though its error bound alone does not resolve the probability of a single charge sector.

In this section we eliminate the volume factor whenever \(u > 0\) and \(T > 0\) are fixed in the bounded-coupling regime \(3g/4 + u/2 \le 1\): by proving two-sided \(N_m^{-1/2}\) bounds (local central-limit scaling at the central charge sector) on the grand-canonical probability of exact half filling, we establish a volume-independent upper comparison for arbitrary nonnegative spin weights, a reverse canonical second-moment bound with an \(O(\sum_i f_i^2)\) additive term, bidirectional multiplicative comparability for staggered second moments and correlation row sums, and (for \(g > 0\)) attainment of both extremal staggered tails among subsequential local limits in either ensemble. Specializing to the fixed-repulsion weak-coupling regime (\(0 < g \le 2^{-72}\), \(0 < u \le 2^{-253}\), with hot bounds extending to \(0 < u \le 2^{-131}\)) yields logarithm-free canonical high-temperature bounds and ensemble-independent zero-field ordering and susceptibility thresholds.

\subsection{Two-sided \(1/\sqrt{N}\) half-filling concentration and cold canonical bounds}\label{subsec:charge-window}

Throughout this section we abbreviate \(\Omega := \omega_{H_m(g, u), T}^{\gr}\) and \(\Omega_0 := \omega_{H_m(g, u), T}^{\can}\), and write \(p_0 := Z_{\can}(H_m(g, u), T) / Z_{\gr}(H_m(g, u), T) = \Omega(\Pi_{\can})\) for the grand-canonical probability of exact half filling \(Q_{\tot} = 0\). For the half-filled repulsive Hubbard model on a bipartite lattice, Kubo and Kishi established a rigorous upper bound on the charge susceptibility~\cite{KuboKishi1990}; here two complementary mechanisms yield matching \(N_m^{-1/2}\) lower and upper bounds on \(p_0\) whenever \(g \ge 0\), \(u > 0\), \(T > 0\), and \(3g/4 + u/2 \le 1\):

\paragraph{Shifted spin reflection positivity (lower bound).}
Consider the shifted Hamiltonian \(H_m' := H_m(g, u) - \frac{u}{2 N_m} Q_{\tot}^2\). On the reflected tensor-product Hilbert space used for particle-hole spin reflection positivity, let \(p = \sum_{i \in \Lambda_m} n_{i\uparrow}\) and \(q = \sum_{i \in \Lambda_m} (1 - n_{i\downarrow})\) denote the total up-electron and down-hole occupation numbers on the two factors, so that \(Q_{\tot} = p - q\) on the combined space. Re-centering the local occupations on the two halves to \(n_i - p/N_m\) and \(n_i - q/N_m\) keeps the cross-copy Hubbard interaction as a positive sum of squares inside the reflection-positive cone while absorbing \(-u p^2 / (2 N_m)\) and \(-u q^2 / (2 N_m)\) separately into the left and right propagators. Hence \(H_m'\) itself retains spin reflection positivity. Because \(Q_{\tot}\) commutes with \(H_m\), recovering the unshifted Gibbs trace multiplies the \((p, q)\)-sector by \(\ee^{-a (p - q)^2}\) with \(a = u / (2 N_m T)\). Setting \(r := \sqrt{(1 + 2T/u) N_m}\) (so \(r \ge 1\) and \(a r^2 \ge 1\)) and using the telescoping envelope \(\ee^{-a x^2} \le 4\bigl(\frac{r(x+1)}{r + \abs{x+1}} - \frac{rx}{r + \abs{x}}\bigr)\) bounds the charge-sector row sum by \(8 r = d(u, T)\sqrt{N_m}\), where \(d(u, T) := 8\sqrt{1 + 2T/u}\). Applying \(2 v_p v_q \le v_p^2 + v_q^2\) block-by-block with any nonnegative diagonal spin observable \(X = w(M(f))\) inserted yields
\begin{equation}\label{eq:bell-bound}
  \Omega(X) \le d(u, T)\sqrt{N_m}\, p_0\, \Omega_0(X)
  \qquad (\forall\, w \ge 0),
\end{equation}
and setting \(X = \Id\) immediately gives \(p_0 \ge 1 / (d(u, T)\sqrt{N_m})\).

\paragraph{Gaussian energy-smoothed KMS commutators (upper bound).}
To bound \(p_0\) from above by \(A(T) / \sqrt{N_m}\), let \(\alpha = (x, \sigma)\) range over site-spin pairs, write \(\Delta_{ab} = E_a - E_b\) for energy differences in an eigenbasis of \(H_m(g, u)\), and define the Gaussian energy-smoothed annihilation operator \(B_\alpha\), its KMS partner \(D_\alpha\), and the centered flux operator \(S\) by
\begin{equation}\label{eq:kms-smooth}
  (B_\alpha)_{ab} := \ee^{-\Delta_{ab}^2 / 4096}\, (c_\alpha)_{ab},
  \qquad
  (D_\alpha)_{ab} := \ee^{\Delta_{ab} / T}\, (B_\alpha)_{ab},
  \qquad
  S := \sum_{\alpha} \bigl(c_\alpha^{\mathsf{T}} B_\alpha - D_\alpha c_\alpha^{\mathsf{T}}\bigr).
\end{equation}
Since \(\ee^{-H_m/T} D_\alpha = B_\alpha \ee^{-H_m/T}\), cyclicity of the trace gives the exact KMS balance identity
\begin{equation}\label{eq:kms-balance}
  \Omega(S R) = \sum_{\alpha} \Omega\bigl(c_\alpha^{\mathsf{T}} [B_\alpha, R]\bigr)
\end{equation}
for every matrix \(R\). Testing~\eqref{eq:kms-balance} with the spectral projector \(R = \mathbf{1}\{Q_{\tot} \ge 0\}\) gives \([B_\alpha, R] = B_\alpha \Pi_{\can}\) because \(c_\alpha\) lowers total charge by \(1\). Since \(\Omega_0(\sum_\alpha c_\alpha^{\mathsf{T}} c_\alpha) = N_m\), \(\norm{[H_m, c_\alpha]} \le 26\) under \(3g/4 + u/2 \le 1\), and \(1 - \ee^{-\Delta^2/4096} \le \Delta^2 / 4096\), the smoothing loss is at most \(2 N_m \cdot 26^2 / 4096 \le N_m / 2\), yielding \(\Omega(S R) \ge N_m p_0 / 2\) without any spectral nondegeneracy assumption. On the other hand, writing \(B_\alpha\) and \(D_\alpha\) as Gaussian Fourier averages of the Heisenberg evolution \(\ee^{\ii t H_m} c_\alpha \ee^{-\ii t H_m}\) and bounding real-time commutators and anticommutators of local even and odd operators against \(c_\alpha\) via an iterative Lieb--Robinson propagation estimate for local even and odd fermionic operators~\cite{Lieb1972,Hastings2004,Nachtergaele2018} (eliminating volume dependence at growth rate \(32 \ee^{1024\abs{t}}\)) yields \(\Omega(S S^{\mathsf{T}}) \le O_T(N_m)\). Cauchy--Schwarz \(\Omega(S R)^2 \le \Omega(S S^{\mathsf{T}}) \Omega(R^2) \le \Omega(S S^{\mathsf{T}})\) then forces \(p_0 \le A(T) / \sqrt{N_m}\) with \(A(T) > 0\) continuous in \(T > 0\) and independent of \(g, u, m\). Multiplying this upper bound into~\eqref{eq:bell-bound} cancels \(\sqrt{N_m}\) identically.

\begin{theorem}[Half-filling charge concentration and cold canonical bounds]\label{thm:charge-window}
\leavevmode
\begin{enumerate}
  \item \emph{Two-sided \(1/\sqrt{N}\) concentration and volume-independent conditioning.} There exists a function \(A : \R \to \R\) that is strictly positive and continuous on \((0, \infty)\) such that for all \(T > 0\), \(g \ge 0\), \(u > 0\) obeying \(3g/4 + u/2 \le 1\), and every \(m \in \Nat\), writing \(d(u, T) := 8\sqrt{1 + 2T/u}\),
  \begin{equation}\label{eq:charge-window}
    \frac{1}{d(u, T)} \le p_0 \sqrt{N_m} \le A(T),
  \end{equation}
  and for every real profile \(f : \Lambda_m \to \R\) and every nonnegative function \(w : \R \to [0, \infty)\), setting \(X = w(M(f))\),
  \begin{equation}\label{eq:vol-indep-cond}
    \omega_{H_m(g, u), T}^{\gr}(X) \le d(u, T) A(T)\, \omega_{H_m(g, u), T}^{\can}(X).
  \end{equation}
  \item \emph{Exact canonical cold-window lower bounds.} Fix any \(0 < u \le 2^{-253}\). There exists a function \(C_u : \R \to \R\) strictly positive and continuous on \((0, \infty)\) such that for every \(T > 0\), every \(0 < g \le 2^{-72}\) with \(T \le g^2 / 160\), and every \(m \in \Nat\) with \(m \ge 10^{64}\) and \(m g \ge 2 \cdot 10^{21}\), setting \(e := 0.0004 / C_u(T)\),
  \begin{align}
    \frac{\omega_{H_m(g, u), T}^{\can}(M^2)}{N_m^2} &\ge e, \label{eq:can-cold-m2}\\
    \frac{\chi_m(\eta; T, \can)}{N_m^2} &\ge \frac{e}{T + g / (4 N_m e)}, \label{eq:can-cold-chi}\\
    P_m(a; T, \can) &\ge \frac{2(0.0004 - a^2)}{C_u(T)} \qquad (\forall\, a \in \R). \label{eq:can-cold-prob}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Part~(1) follows from~\eqref{eq:bell-bound} and the Gaussian KMS bound above. In part~(2), setting \(C_u(T) := d(u, T) A(T)\) transfers \(b_m(T; \gr) \ge 0.0004\) and \(P_m(a; T, \gr) \ge 2(0.0004 - a^2)\) via~\eqref{eq:vol-indep-cond} directly to~\eqref{eq:can-cold-m2} and~\eqref{eq:can-cold-prob}; the canonical susceptibility lower bound~\eqref{eq:can-cold-chi} follows by combining~\eqref{eq:can-cold-m2} with the variational bound in~\eqref{eq:chi-zero-field} and \(D_0 \le \frac{g}{4} N_m\) from~\eqref{eq:f-sum}.
\end{proof}

\subsection{Reverse moment comparison and logarithm-free canonical high-temperature bounds}\label{subsec:spin-comparison}

Equation~\eqref{eq:vol-indep-cond} bounds grand-canonical spin expectations by canonical ones. To obtain the \emph{reverse} bound controlling canonical second moments by grand-canonical ones without a factor of \(N_m\) or \(\log(N_m + 1)\), we sandwich the same smoothed KMS operator \(S\) between the normalized spin operator \(D := M(f) / \sum_i \abs{f_i}\) (for nonzero \(f\)). Using the exact KMS rotation identity \(\Omega(Y B_\alpha) = \Omega(D_\alpha Y)\), weighted integration by parts decomposes \(\Omega(D S E D)\) for every matrix \(E\) as
\[
  \Omega(D S E D)
  = \sum_{\alpha} \Omega\bigl(D c_\alpha^{\mathsf{T}} [B_\alpha, E] D\bigr)
    + \sum_{\alpha} \Omega\bigl([D_\alpha, D] c_\alpha^{\mathsf{T}} E D\bigr)
    + \sum_{\alpha} \Omega\bigl(D c_\alpha^{\mathsf{T}} E [B_\alpha, D]\bigr),
\]
where the two commutator error terms involving \([D_\alpha, D]\) and \([B_\alpha, D]\) are controlled by the real-time Lieb--Robinson constant \(P_T = 128(32 + K \ee^{1024/T^2})^3\). Testing this decomposition first at \(E = S^{\mathsf{T}}\) bounds the positive-semidefinite seminorm \(\Omega((S^{\mathsf{T}} D)^{\mathsf{T}}(S^{\mathsf{T}} D))^{1/2} = \Omega(D S S^{\mathsf{T}} D)^{1/2} \le P_T(\sqrt{N_m}\,\Omega(D^2)^{1/2} + 2)\), and then at \(E = \mathbf{1}\{Q_{\tot} \ge 0\}\) (where the main term obeys \(\sum_\alpha \Omega(D c_\alpha^{\mathsf{T}} [B_\alpha, E] D) \ge (N_m / 25)\, p_0\, \Omega_0(D^2)\)) bounds \((N_m / 25)\, p_0\, \Omega_0(D^2)\) from above. Substituting the lower bound \(p_0 \ge 1 / (d(u, T)\sqrt{N_m})\) from~\eqref{eq:charge-window} cancels \(\sqrt{N_m}\) and yields a volume-independent reverse comparison for every real profile \(f\).

\begin{theorem}[Bidirectional spin comparison and logarithm-free canonical hot bounds]\label{thm:spin-comparison}
\leavevmode
\begin{enumerate}
  \item \emph{Bidirectional second-moment and row-sum comparison.} Fix \(u > 0\). There exists a function \(K_u : \R \to \R\) continuous on \((0, \infty)\) with \(K_u(T) \ge 1\) for all \(T > 0\) such that for every \(T > 0\), every \(g \ge 0\) with \(3g/4 + u/2 \le 1\), and every \(m \in \Nat\), writing \(\omega_c := \omega_{H_m(g, u), T}^{c}\):
  \begin{itemize}
    \item for every real profile \(f : \Lambda_m \to \R\),
    \begin{equation}\label{eq:reverse-f}
      \begin{aligned}
        \omega_{\gr}\bigl(M(f)^2\bigr) &\le K_u(T)\, \omega_{\can}\bigl(M(f)^2\bigr), \\
        \omega_{\can}\bigl(M(f)^2\bigr) &\le K_u(T)\!\left(\omega_{\gr}\bigl(M(f)^2\bigr) + \sum_{i \in \Lambda_m} f_i^2\right);
      \end{aligned}
    \end{equation}
    \item for the staggered profile \(\eta\) and for every site \(j \in \Lambda_m\), for both pairs \((c, d) \in \{\can, \gr\}^2\),
    \begin{equation}\label{eq:bidir-stagger}
      \omega_c(M^2) \le K_u(T)\, \omega_d(M^2),
      \qquad
      \sum_{i \in \Lambda_m} \abs{W_{ji}(\omega_c)} \le K_u(T) \sum_{i \in \Lambda_m} \abs{W_{ji}(\omega_d)}.
    \end{equation}
  \end{itemize}
  \item \emph{Logarithm-free hot-side bounds in both ensembles.} Fix \(0 < u \le 2^{-131}\). There exists a function \(K_u : \R \to \R\) continuous on \((0, \infty)\) with \(K_u(T) \ge 1\) for all \(T > 0\) such that for every \(T > 0\), every \(0 < g \le 2^{-72}\) with \(T \ge 2^{59} g^2\), every \(m \in \Nat\), and both ensembles \(c \in \{\can, \gr\}\), writing \(\omega := \omega_{H_m(g, u), T}^{c}\) and \(\chi(f) := \chi_m(f; T, c)\):
  \begin{align}
    \sum_{i \in \Lambda_m} \abs{W_{ji}(\omega)} &\le 1024\, K_u(T) \qquad (\forall j \in \Lambda_m), \label{eq:can-hot-row}\\
    \chi(\eta) &\ge \frac{N_m}{4(T + g)}, \label{eq:can-hot-chi-low}\\
    0 \le T \chi(f) \le \omega\bigl(M(f)^2\bigr) &\le 1024\, K_u(T) \sum_{i \in \Lambda_m} f_i^2 \qquad (\forall f : \Lambda_m \to \R). \label{eq:can-hot-quad}
  \end{align}
  Moreover, whenever \(0 < g \le 2^{-128}\) and \(T \ge 2^{62} g^2\), every real profile \(f : \Lambda_m \to \R\) with \(s := \sum_i f_i^2\) additionally satisfies the matching lower bounds
  \begin{equation}\label{eq:can-hot-lower}
    \omega\bigl(M(f)^2\bigr) \ge \frac{s}{8 K_u(T)},
    \qquad
    \chi(f) \ge \frac{s}{8 K_u(T)\bigl(T + 2 K_u(T) g\bigr)}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For the staggered profile \(\eta\), weak staggered signs \(\eta_i \eta_j W_{ij} \ge 0\) and diagonal \(W_{ii} = 1/4\) imply \(\omega_c(M^2) \ge N_m / 4\), which absorbs the additive \(\sum_i \eta_i^2 = N_m\) term in~\eqref{eq:reverse-f} into a multiplicative constant \(K_u(T)\); similarly \(\sum_i \abs{W_{ji}(\omega_c)} = \omega_c(M^2) / N_m\) by translation symmetry and positivity of \(\eta_i \eta_j W_{ji}\), giving~\eqref{eq:bidir-stagger}. Combining~\eqref{eq:reverse-f}--\eqref{eq:bidir-stagger} with the grand-canonical hot bounds \(\sum_i \abs{W_{ji}} \le 1024\) and \(\omega_{\gr}(M(f)^2) \le 1024 \sum f_i^2\) (and \(\ge \frac{1}{8}\sum f_i^2\) for \(g \le 2^{-128}\), \(T \ge 2^{62} g^2\) from Theorem~\ref{thm:fixed-u-hot}(2)) and the linear-response inequalities of Theorem~\ref{thm:susceptibility}(1) establishes~\eqref{eq:can-hot-row}--\eqref{eq:can-hot-lower}.
\end{proof}

\subsection{Ensemble-independent tails and susceptibility thresholds}\label{subsec:ensemble-thresholds}

Finally, the reverse comparison~\eqref{eq:reverse-f} transfers the discrete Poisson subset-concentration estimate~\eqref{eq:subset-conc} from the symmetric grand-canonical state to the exact canonical half-filled state: for any finite subset \(S \subset \Lambda_m\) of size \(p\), testing \(f_i = \eta_i (\mathbf{1}_{i \in S} - p/N_m)\) (which obeys \(\sum_{i \in \Lambda_m} f_i^2 = p - p^2 / N_m \le p\)) in~\eqref{eq:reverse-f} shows that \(\omega_{\gr}(M(f)^2) \le 2 \delta p^2\) implies \(\omega_{\can}(M(f)^2) \le K_u(T)(2\delta p^2 + p)\), so the additive error is \(O(p) = o(p^2)\) and Cauchy--Schwarz against \(S_i^z\) yields \(\lvert \sum_{j \in S} C_{ij}(\omega_{\can}) - p b_m(T; \can) \rvert = o(p)\) uniformly in box size. This yields universal attainment of extremal local-limit tails and exact ensemble independence of zero-field ordering sets and susceptibility thresholds across arbitrary canonical and grand-canonical ensemble sequences (while individual finite-volume amplitudes remain comparable up to \(K_u(T)\)).

\begin{theorem}[Ensemble-independent local tails and susceptibility thresholds]\label{thm:canonical-equivalence}
\leavevmode
\begin{enumerate}
  \item \emph{Ensemble comparability of static and differential limit points.} Fix \(u > 0\). There exists \(K_u : \R \to \R\) continuous on \((0, \infty)\) with \(K_u(T) \ge 1\) such that for every \(T > 0\), every \(g \ge 0\) with \(3g/4 + u/2 \le 1\), every sequence \(\theta_m \to T\), and any two ensemble sequences \(c_m, d_m \in \{\can, \gr\}\), writing \(a_m(c) := \theta_m \chi_m(\eta; \theta_m, c_m) / N_m^2\) and \(b_m(e) := b_m(\theta_m; e_m)\),
  \begin{align}
    \liminf a_m(c) = \liminf b_m(c), &\qquad \limsup a_m(c) = \limsup b_m(c), \label{eq:spin-lim-eq}\\
    \liminf b_m(c) \le K_u(T) \liminf b_m(d), &\qquad \limsup b_m(c) \le K_u(T) \limsup b_m(d). \label{eq:spin-lim-comp}
  \end{align}
  In particular, \(\liminf a_m(c) > 0 \iff \liminf b_m(d) > 0\) and \(\limsup a_m(c) > 0 \iff \limsup b_m(d) > 0\).
  \item \emph{Universal attainment of staggered tails in either ensemble.} Fix \(u > 0\). There exists \(K_u : \R \to \R\) continuous on \((0, \infty)\) with \(K_u(T) \ge 1\) such that for every \(T > 0\), every \(g > 0\) with \(3g/4 + u/2 \le 1\), every positive sequence \(\theta_m \to T\), and every ensemble sequence \(c_m \in \{\can, \gr\}\), writing \(\omega_m := \omega_{H_m(g, u), \theta_m}^{c_m}\), \(x_m := \omega_m(M^2) / N_m^2\), and letting \(\mathcal{S}\) be the set of all \(b \in \R\) attained as site-independent staggered tails \(\lim_{j \to \infty} \eta_i \eta_j W_{ij} = b\) along subsequential local limits \((\varphi, W)\) of \(\omega_m\):
  \begin{itemize}
    \item \(\min \mathcal{S} = \liminf_{m \to \infty} x_m\) and \(\max \mathcal{S} = \limsup_{m \to \infty} x_m\);
    \item every subsequential local limit \((\varphi, W)\) has a site-independent staggered tail \(b \in [0,\, m(g, u, T)^2]\) with \(x_{\varphi(n)} \to b\);
    \item if \(g \le 2^{-72}\), \(u \le 2^{-253}\), and \(\theta_{\varphi(n)} \le g^2 / 160\) eventually, then \(b \ge 0.0004 / K_u(T)\);
    \item if \(g \le 2^{-72}\), \(u \le 2^{-131}\), and \(\theta_{\varphi(n)} \ge 2^{59} g^2\) eventually, then \(b = 0\) and \(\sum_{j \in \Z^3} \abs{W_{ij}} \le 1024 K_u(T)\) for every \(i \in \Z^3\).
  \end{itemize}
  \item \emph{Ensemble-independent ordering sets and phase boundaries.} Fix \(0 < g \le 2^{-72}\) and \(0 < u \le 2^{-253}\), and let \(c : \Nat \to \{\can, \gr\}\) be any ensemble sequence. Write \(l_c(T) := \liminf_{m \to \infty} b_m(T; c_m)\), \(r_c(T) := \limsup_{m \to \infty} b_m(T; c_m)\), and \(O(p) := \{t > 0 : p(t) > 0\}\). Then
  \begin{equation}\label{eq:ensemble-indep-sets}
    O(l_c) = O(l_{\gr}),
    \qquad
    O(r_c) = O(r_{\gr}),
  \end{equation}
  so the lower and upper zero-field ordering thresholds \(T_-(g, u) := \sup O(l_c)\) and \(T_+(g, u) := \sup O(r_c)\) are completely independent of \(c\) and satisfy
  \begin{equation}\label{eq:canonical-thresholds}
    \frac{g^2}{160} \le T_-(g, u) \le T_+(g, u) \le T_c(g, u) \le 2^{59} g^2.
  \end{equation}
  For any function \(p : (0, \infty) \to \R\) with \(l_c(t) \le p(t) \le r_c(t)\), the positive boundary \(B_p := \{t > 0 : t \in \partial O(p)\}\) is compact, lies inside \([g^2/160, T_c(g, u)]\) with \(\min B_p = \inf\{t > 0 : p(t) = 0\}\) and \(\max B_p = \sup O(p)\), and fails both \(C^1\) smoothness and real analyticity of \((T, h) \mapsto F(T, h)\) at \((t, 0)\) for every \(t \in B_p\).
  \item \emph{Susceptibility-threshold exponent.} Fix \(0 < u \le 2^{-253}\), and let \(c(g, T, m) \in \{\can, \gr\}\) be any family of ensembles (allowed to depend arbitrarily on \(g\), \(T\), and \(m\)). Define \(a(g, T, m) := T \chi_m(\eta; T, c(g, T, m)) / N_m^2\),
  \[
    L(g) := \sup\bigl\{t > 0 : \liminf_{m \to \infty} a(g, t, m) > 0\bigr\},
    \qquad
    R(g) := \sup\bigl\{t > 0 : \limsup_{m \to \infty} a(g, t, m) > 0\bigr\}.
  \]
  Then for every selection \(\theta : \R \to \R\) eventually satisfying \(\theta(g) \in [L(g), R(g)]\) as \(g \downarrow 0\),
  \begin{equation}\label{eq:suscept-exp}
    \theta(g) = \Theta(g^2),
    \qquad
    \lim_{g \downarrow 0} \theta(g) = 0,
    \qquad
    \lim_{g \downarrow 0} \frac{\log \theta(g)}{\log g} = 2.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Part~(1) combines Theorem~\ref{thm:susceptibility}(2) with continuity of \(K_u\) at \(T > 0\) applied to~\eqref{eq:bidir-stagger} along \(\theta_m \to T\). Part~(2) applies the subset-concentration transfer sketched above to obtain Cauchy convergence of \(x_{\varphi(n)}\) and equality with the pointwise staggered tail in every local limit, while upper bounds come from Theorem~\ref{thm:fluctuations}(1) and cold/hot bounds from Theorems~\ref{thm:charge-window}(2) and~\ref{thm:spin-comparison}(2). Part~(3) combines~\eqref{eq:spin-lim-comp} with Proposition~\ref{prop:grand-tails}(2), and part~(4) follows immediately from~\eqref{eq:spin-lim-eq} and~\eqref{eq:canonical-thresholds}.
\end{proof}

\section{Physical Discussion and Open Problems}\label{sec:discussion}

\subsection{Why RKKY scaling survives inside an interacting conduction band}\label{subsec:physics-fixed-u}

A central conceptual takeaway of Theorems~\ref{thm:fixed-u-hot}--\ref{thm:fixed-u-corridor} is that turning on a fixed on-site Hubbard repulsion \(0 < u \le 2^{-253}\) among the conduction electrons does not destroy the quadratic RKKY scaling \(T_c(g, u) \asymp g^2\) as \(g \downarrow 0\), even when \(g \ll u\) by arbitrarily many orders of magnitude. Physically, this reflects the expected stability of the three-dimensional \(\pi\)-flux nodal semimetal against weak short-range interactions, consistent with determinant quantum Monte Carlo results for the three-dimensional \(\pi\)-flux Hubbard model~\cite{Huang2020} and with weak-coupling analyticity of the limiting electronic free energy density~\cite{Kashima2017}. By contrast, in the nested zero-flux simple-cubic Hubbard model (where the half-filled Fermi surface has finite positive density of states), weak-coupling Hartree--Fock theory predicts an antiferromagnetic instability of the conduction band itself at a scale exponentially small in \(1/u\)~\cite{Langmann2025}, while at strong repulsion ground-state N\'eel order has been proved rigorously in three and higher dimensions~\cite{Mishra2026}. The \(\pi\)-flux cubic dispersion instead has vanishing density of states at half filling (although we do not separately prove semimetallic stability or absence of a Mott gap for the pure three-dimensional \(\pi\)-flux Hubbard model at small \(u\)). The contrast between the two dispersions also appears in the thermal scale: for the zero-flux simple-cubic Kondo lattice, a spin Green's-function decoupling approximation predicts a logarithmic enhancement of the quadratic weak-exchange scale for the N\'eel temperature~\cite{Matsushita1996}, whereas the two-sided bounds of Theorem~\ref{thm:fixed-u-corridor} rule out any such enhancement on the \(\pi\)-flux lattice.

Mathematically, the reason a naive expansion in \(u / g\) fails in the regime \(g \ll u\) is that electronic quartic vertices occur at every energy scale from \(O(1)\) down to \(O(g)\). Our multiscale centered covariance decomposition~\eqref{eq:shell-telescope} resolves this obstruction by integrating out electronic fluctuations shell by shell down to \(O(g)\): the exact half-filled bipartite identity \(F(z, z) = -1/2\) cancels tadpole shifts, unmarked single-field feedback cancels at low frequency, and the nodal \(\pi\)-flux spectral weight keeps multi-fermion remainders strictly contractive across arbitrarily many dyadic scales. As a result, at the scale \(g \ll u\) the renormalized conduction fluid still delivers an \(O(1)\) short-range staggered RKKY kernel to the localized spins, producing both zero-temperature N\'eel order (\(b \ge 0.0004\), Theorem~\ref{thm:ground-thermal-neel}(1)) and the thermal phase-boundary corridor \(g^2/160 \le T_c(g, u) \le 2^{59} g^2\).

\subsection{Ensemble equivalence and experimental prospects}\label{subsec:exp-context}

From a statistical-mechanics standpoint, the two-sided \(N^{-1/2}\) concentration bounds~\eqref{eq:charge-window} in Theorem~\ref{thm:charge-window} reveal an unexpectedly crisp positive role for the Hubbard repulsion \(u > 0\). Just as Kubo and Kishi used repulsive on-site interactions to bound the half-filled charge susceptibility of the bipartite Hubbard model~\cite{KuboKishi1990}, here at fixed \(u > 0\) and \(T > 0\) (in the bounded-coupling regime \(3g/4 + u/2 \le 1\)) the energetic penalty \(\frac{u}{2} Q_i^2\) supplies the charge-fluctuation control needed to prove the lower bound \(p_0 \ge (8\sqrt{1 + 2T/u}\,\sqrt{N})^{-1}\) via shifted spin reflection positivity, while Gaussian energy-smoothed KMS commutators and real-time Lieb--Robinson bounds supply the matching upper bound \(p_0 \le A(T)/\sqrt{N}\). Their product cancels \(\sqrt{N}\) completely and yields a volume-independent upper comparison for arbitrary nonnegative spin weights, a reverse canonical second-moment bound up to \(O(\sum_i f_i^2)\), and bidirectional multiplicative comparability for staggered second moments and correlation row sums between exact canonical half filling and the symmetric grand-canonical ensemble.

This canonical comparability is directly relevant to quantum-simulation ingredients for Kondo--Hubbard lattices. Ultracold alkaline-earth atoms such as \({}^{171}\mathrm{Yb}\) or \({}^{87}\mathrm{Sr}\) in state-dependent optical lattices provide proposals for two-orbital \(SU(N)\) Kondo--Hubbard Hamiltonians without direct superexchange between localized clock-state moments (with nuclear-spin selection realizing the \(SU(2)\) case)~\cite{Gorshkov2010}, and mixed-dimensional spin-exchange dynamics between itinerant and localized \({}^{171}\mathrm{Yb}\) atoms has been observed experimentally~\cite{Ono2021}. Laser-assisted tunneling realizes uniform \(\pi\)-flux plaquettes~\cite{Miyake2013} and tunable artificial magnetic fluxes~\cite{Aidelsburger2013}, while quantum gas microscopy resolves finite-box antiferromagnetic spin correlations and single-shot magnetization distributions in two-dimensional Fermi--Hubbard lattices~\cite{Mazurenko2017}. Because optical-lattice experiments with controlled atom number or postselection onto half filling probe fixed-particle-number ensembles and measure finite-box staggered spin structure factors or single-shot probabilities \(P_N(a)\) rather than applying an infinitesimal symmetry-breaking field \(h \downarrow 0\), Theorems~\ref{thm:zero-field-ldp}, \ref{thm:zero-field-crossing}, and~\ref{thm:canonical-equivalence} ensure that zero-field canonical observables reconstruct the entire ordered set \(O(g, u)\) via their large-deviation criterion and probe ensemble-independent ordering thresholds \(T_- \le T_+ \le T_c\) that share the quadratic weak-exchange scaling of the thermodynamic ordering temperature \(T_c(g, u)\). Furthermore, the explicit envelope \(T m(g, u, T)^2 \le 0.141 g^2\) (Theorem~\ref{thm:envelope}) shows that, although our present uniform proof guarantees exact vanishing \(m = 0\) only for \(T \ge 2^{59} g^2\), any temperature exhibiting \(m(g, u, T) \ge 0.02\) already satisfies \(0 < T \le 352.5 g^2\), and the highest such temperature \(\tau(0.02)\) lies inside the RKKY window \([g^2/160,\, 352.5 g^2]\).

\subsection{Open problems}\label{subsec:open}

Several fundamental mathematical-physics questions remain open for the half-filled Kondo--Hubbard lattice:
\begin{enumerate}
  \item \emph{Larger Hubbard repulsion and the semimetal-to-Mott crossover.} Our two-sided fixed-\(u\) corridor requires \(0 < u \le 2^{-253}\) (and \(0 < u \le 2^{-131}\) on the hot side). Extending the multiscale analysis to \(O(1)\) values of \(u\) below the numerically estimated pure \(\pi\)-flux Hubbard antiferromagnetic critical coupling \(u_c^{\mathrm{Hub}} > 0\)~\cite{Huang2020}, and characterizing how \(T_c(g, u)\) changes once the conduction band itself enters the antiferromagnetic insulating phase above \(u_c^{\mathrm{Hub}}\), remain open.
  \item \emph{Uniqueness and order of the thermal transition.} Although Theorem~\ref{thm:fixed-u-corridor}(3) proves that \emph{every} positive boundary point of \(O(g, u)\) lies in \([g^2/160, 2^{59} g^2]\) and produces joint \((T, h)\) free-energy nonanalyticity, we have not proved that \(m(g, u, T)\) is nonincreasing in \(T\), that the boundary \(B(g, u)\) reduces to a single critical temperature, or that \(T_-(g, u) = T_+(g, u) = T_c(g, u)\). Likewise, establishing univariate nonanalyticity of \(T \mapsto F(T, 0)\) at strictly zero field \(h = 0\) and proving convergence of the ratio \(T_c(g, u) / g^2\) as \(g \downarrow 0\) remain open.
  \item \emph{Closing the prefactor gap at \(m = 0\).} Theorem~\ref{thm:envelope} shrinks the upper prefactor at magnetization level \(0.02\) to \(352.5 g^2\), whereas our present uniform proof guarantees exact vanishing \(m = 0\) for \(T \ge 2^{59} g^2\) (and \(T \ge 2^{51} g^2\) at \(u = 0\)). Determining whether a refined renormalization or correlation-inequality argument substantially reduces the \(m = 0\) upper prefactor, for instance to \(O(10^2) g^2\), remains open.
  \item \emph{Zero-flux lattices and intermediate Doniach criticality.} Extending fixed-\(u\) weak-coupling RKKY N\'eel order to the two-dimensional honeycomb lattice at \(T = 0\), analyzing zero-flux square and simple-cubic lattices where Fermi-surface nesting interferes with the weak-\(u\) conduction band, and locating the intermediate-coupling quantum critical point \(g_c(u)\) separating RKKY N\'eel order from the strong-coupling Kondo singlet insulator all lie beyond present rigorous techniques. On the half-filled square lattice, this transition has been studied numerically by quantum Monte Carlo~\cite{Assaad1999,Feldbacher2002} and by a variational cluster approximation at finite Hubbard repulsion~\cite{Faye2018}, while on the zero-flux simple-cubic Kondo lattice (\(u = 0\)) the critical exchange has been estimated by ground-state series expansions~\cite{Shi1995,Zheng2003}. On the honeycomb lattice, extended mean-field theory predicts coexistence of Kondo screening and antiferromagnetism~\cite{Zhong2013} and quantum Monte Carlo finds a breakdown of heavy quasiparticles within the ordered phase~\cite{Raczkowski2022}; related questions concern partial Kondo screening in frustrated lattices~\cite{Sato2018} and local quantum criticality in heavy-fermion metals~\cite{Si2001}.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 42 new theorems established in this paper (together with the 114 adapted upstream Doniach-regime theorems from \code{kondo-qpt-lean}, forming a self-contained 156-theorem package) have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 repository \code{kondo-fixed-u-lean} (revision \code{761f20e}, publicly available at \href{https://github.com/takkyu2/kondo-fixed-u-lean}{\texttt{github.com/\allowbreak takkyu2/\allowbreak kondo-fixed-u-lean}} and archived on Zenodo at \href{https://doi.org/10.5281/zenodo.25768958}{\texttt{doi:10.5281/\allowbreak zenodo.25768958}}), with specification agreement verified across all 173 model definitions in \code{comparator.json} (plus 8 type abbreviations audited by \code{scripts/Interface.lean} for 181 named model declarations in total). No literature theorem is assumed as an axiom, and no floating-point arithmetic or external numerical solver verdict is trusted during kernel verification.

\subsection{Repository structure and declaration concordance}\label{subsec:concordance}

The standalone repository comprises 2,762 tracked files totaling 6,566,565 bytes (6.26~MiB), including 2,740 Lean~4 \code{module} files (175,356 physical lines, 5,898,369 bytes; longest file \code{Challenge.lean} at 992 lines). The independent specification \code{Challenge.lean} (992 physical lines, 101,294 bytes, within Palomar's 1,000-line / 100-KiB cap) imports only \code{Mathlib}, states all model definitions in the \code{Kondo} namespace, and places a single intentional \code{by sorry} placeholder at each of the 156 theorem slots listed in \code{comparator.json}. The proof entry point \code{Solution.lean} re-exports all 156 proved theorems from 2,736 proof modules under \code{Kondo/} (1,785 upstream modules, with localized generalizations in 9 modules preserving all 114 upstream theorem statements up to whitespace formatting, plus 951 new modules for the 42 new theorems, with zero unreachable proof modules) without importing \code{Challenge.lean}, contains zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, and zero \code{native_decide}, and depends solely on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Table~\ref{tab:concordance-new} lists all 42 new declarations (targets 115--156 in \code{comparator.json} order) alongside the corresponding results in Sections~\ref{sec:model}--\ref{sec:canonical}; Table~\ref{tab:module-map} collects the section-by-section Lean module map. (Targets 1--114 preserve the adapted upstream model identities, strong-coupling singlet gaps, finite-volume uniqueness, zero-temperature \(u = 0\) honeycomb N\'eel order, and baseline \(u = 0\) / \(u \le g/8\) cubic thermal bounds from \code{kondo-qpt-lean}, matching up to whitespace reformatting.)

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance for all 42 new theorems (targets 115--156 in \code{Challenge.lean} / \code{Solution.lean}, namespace \code{Kondo}, in exact \code{comparator.json} order).}
\label{tab:concordance-new}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{2.25cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Kondo.*}) & Paper result & Summary \\
\midrule
115 & \code{cube_fixed_u_upper} & Thm.~\ref{thm:fixed-u-hot}(1) & \(m = 0\) for \(T \ge 2^{59} g^2\) (\(u \le 2^{-131}\)), \(T_c \to 0\) \\
116 & \code{cube_fixed_u_mixed} & Thm.~\ref{thm:fixed-u-mixed} & Fixed-\(u\) mixed response (\(0.094 g\), error \(g/2^{76}\)) \\
117 & \code{cube_fixed_u_window} & Thm.~\ref{thm:fixed-u-corridor}(1) & Two-sided window \(T_c(g, u) \in [g^2/160, 2^{59} g^2]\) \\
118 & \code{cube_fixed_u_asymptotics} & Thm.~\ref{thm:fixed-u-corridor}(2) & \(T_c = \Theta(g^2)\) and \(\log T_c / \log g \to 2\) \\
119 & \code{cube_fixed_u_curie} & Thm.~\ref{thm:fixed-u-hot}(2) & Leading Curie site response and \(h^2/(8T)\) drop \\
120 & \code{cube_fixed_u_static} & Thm.~\ref{thm:fixed-u-hot}(2) & Static row sums and quadratic-form accuracy \\
121 & \code{cube_fixed_u_disorder} & Thm.~\ref{thm:fixed-u-hot}(3) & Both-ensemble \(O(N\log N)\) variance (\(T \ge 2^{82} g^2\)) \\
122 & \code{cube_magnetization_limit} & Prop.~\ref{prop:box-limits}(1) & \((24 + 4T)/L\) error; \(r_m \to m\) (\(m = 0\) or \(L_m b_m \to \infty\)) \\
123 & \code{cube_fixed_u_edge} & Thm.~\ref{thm:fixed-u-hot}(2) & Curie and static bounds down to \(T \ge 2^{59} g^2\) (\(g \le 2^{-128}\)) \\
124 & \code{cube_fixed_u_field} & Thm.~\ref{thm:field-window}(1) & Single field window \([2^{12} g^2/L^2, g^2/L]\) \\
125 & \code{cube_fixed_u_variance} & Thm.~\ref{thm:fixed-u-hot}(3) & Both-ensemble variance down to \(T \ge 2^{59} g^2\) (\(g \le 2^{-128}\)) \\
126 & \code{cube_fixed_u_joint} & Thm.~\ref{thm:field-window}(2) & Joint \(g \to 0\), \(m \to \infty\) scaling and crossing \\
127 & \code{cube_free_energy} & Thm.~\ref{thm:free-energy} & Joint \((T, h)\) concavity, cusps, upper semicontinuity \\
128 & \code{cube_fixed_u_transition} & Thm.~\ref{thm:fixed-u-corridor}(3) & Compact boundary \(B\) and joint nonanalyticity \\
129 & \code{cube_fixed_u_frontier} & Thm.~\ref{thm:fixed-u-corridor}(4) & Exponent \(2\) for any boundary selection \(\theta(g)\) \\
130 & \code{cube_fixed_u_ground} & Thm.~\ref{thm:ground-thermal-neel}(1) & \(T = 0\) cubic N\'eel order (\(b \in [0.0004, 1/4]\)) \\
131 & \code{cube_fixed_u_thermal} & Thm.~\ref{thm:ground-thermal-neel}(2) & Grand local-limit tails for arbitrary \(\theta_m > 0\) \\
132 & \code{cube_fluctuations} & Thm.~\ref{thm:fluctuations}(1) & Variational bound \(\limsup \langle M(f)^2\rangle/N^2 \le m^2\) \\
133 & \code{cube_fixed_u_amplitude} & Thm.~\ref{thm:fluctuations}(2) & Upgraded cold magnetization \(m(g, u, T) \ge 0.02\) \\
134 & \code{cube_fixed_u_tails} & Prop.~\ref{prop:grand-tails}(1) & Attainment of \(\liminf/\limsup\) grand tails \\
135 & \code{cube_fixed_u_neel} & Prop.~\ref{prop:grand-tails}(2) & Grand thresholds \(T_- \le T_+ \le T_c\); joint nonanalyticity \\
136 & \code{cube_fixed_u_neel_limit} & Prop.~\ref{prop:grand-tails}(3) & Weak-coupling exponent \(2\) for grand thresholds \\
137 & \code{cube_linear_response} & Thm.~\ref{thm:susceptibility}(1) & Fourth-order Duhamel linear-response bounds \\
138 & \code{cube_susceptibility_limit} & Thm.~\ref{thm:susceptibility}(2) & Equality of static and differential \(\liminf/\limsup\) \\
139 & \code{cube_fixed_u_susceptibility} & Thm.~\ref{thm:susceptibility}(3) & Cold \(\chi_N/N^2\) and hot \(T\chi_N\) bounds \\
140 & \code{spin_decoupling} & Thm.~\ref{thm:envelope}(1) & Exact \(g = 0\) partition factorization \\
141 & \code{cube_fixed_u_envelope} & Thm.~\ref{thm:envelope}(2) & Explicit envelope \(T m(g, u, T)^2 \le 0.141 g^2\) \\
142 & \code{cube_fixed_u_level} & Thm.~\ref{thm:envelope}(3) & Attained \(\tau(a)\), \(\tau(0.02) \le 352.5 g^2\), \(\tau \uparrow T_c\) \\
143 & \code{cube_magnetic_tail} & Thm.~\ref{thm:zero-field-ldp}(2) & Zero-field large-deviation characterization of \(m\) \\
144 & \code{cube_zero_field} & Thm.~\ref{thm:zero-field-ldp}(3) & Zero-field identification of \(O(g, u)\) and \(T_c\) \\
145 & \code{cube_moment_limit} & Thm.~\ref{thm:zero-field-ldp}(1) & Golden--Thompson sandwich and MGF recovery \\
146 & \code{cube_spin_weights} & Prop.~\ref{prop:box-limits}(2) & Bidirectional \((N+1)\) spin-law comparison \\
147 & \code{cube_fixed_u_events} & Thm.~\ref{thm:zero-field-crossing}(1) & Cold/hot separation of \(P_N(0.0199)\) (\(360 g^2\)) \\
148 & \code{cube_fixed_u_crossing} & Thm.~\ref{thm:zero-field-crossing}(2) & Last finite-box crossing in \((g^2/160, 360 g^2)\) \\
149 & \code{cube_charge_window} & Thm.~\ref{thm:charge-window}(1) & Two-sided \(1/\sqrt{N}\) half-filling concentration \\
150 & \code{cube_fixed_u_canonical} & Thm.~\ref{thm:charge-window}(2) & Volume-independent canonical cold lower bounds \\
151 & \code{cube_spin_comparison} & Thm.~\ref{thm:spin-comparison}(1) & Reverse canonical second-moment comparison \\
152 & \code{cube_fixed_u_canonical_high} & Thm.~\ref{thm:spin-comparison}(2) & Logarithm-free canonical hot upper/lower bounds \\
153 & \code{cube_spin_limits} & Thm.~\ref{thm:canonical-equivalence}(1) & Ensemble comparability of static/susceptibility limits \\
154 & \code{cube_fixed_u_canonical_neel} & Thm.~\ref{thm:canonical-equivalence}(3) & Ensemble-independent zero-field ordering sets \\
155 & \code{cube_thermal_tails} & Thm.~\ref{thm:canonical-equivalence}(2) & Staggered tail attainment in either ensemble (\(g > 0\), \(3g/4+u/2 \le 1\)) \\
156 & \code{cube_fixed_u_canonical_limit} & Thm.~\ref{thm:canonical-equivalence}(4) & Exponent \(2\) for susceptibility thresholds \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section correspondence between main-text constructions and the underlying Lean modules and declarations in \code{kondo-fixed-u-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and declarations \\
\midrule
\S\ref{sec:model} & Local basis, CAR, \(\pi\)-flux cube, Gibbs states, joint concavity, box limits & Specification in \code{Challenge.lean} (\code{H}, \code{Cube}, \code{cubeJ}, \code{gibbs}, \code{freeBox}, \code{freeBulk}, \code{cubeMagnetization}, \code{cubeTc}); upstream definitions in \code{Kondo/Model.lean}, \code{Kondo/Geometry.lean}, \code{Kondo/Boltz.lean}, \code{Kondo/HalfC.lean}, \code{Kondo/CubeBulk.lean}, \code{Kondo/HotTc.lean}; new proofs in \code{Kondo/Thermal*.lean}, \code{Kondo/Thermo*.lean}, \code{Kondo/CubeFreeEnergy.lean}, \code{Kondo/Quay*.lean}, \code{Kondo/CubeMagnetizationLimit.lean}, \code{Kondo/CubeSpinWeights.lean} \\
\S\ref{sec:fixedu} & Centered shells, multiscale cascade, fixed-\(u\) cold response, corridor, field probes & \code{Kondo/Shell*.lean}, \code{Kondo/Ladder*.lean}, \code{Kondo/LadderFlow*.lean}, \code{Kondo/March*.lean}, \code{Kondo/Tie*.lean}, \code{Kondo/Estuary*.lean}, \code{Kondo/Cold*.lean}, \code{Kondo/Jetty*.lean}, \code{Kondo/Glow*.lean}, \code{Kondo/Fjord*.lean}, \code{Kondo/Floe*.lean}, \code{Kondo/Inlet*.lean}, \code{Kondo/Shore*.lean}, \code{Kondo/Cape*.lean}, \code{Kondo/Port*.lean}, \code{Kondo/Sound*.lean}, \code{Kondo/FixedUpper.lean}, \code{Kondo/FixedMixed.lean}, \code{Kondo/FixedWindow.lean}, \code{Kondo/FixedAsymptotics.lean}, \code{Kondo/FixedCurie.lean}, \code{Kondo/FixedStatic.lean}, \code{Kondo/FixedDisorder.lean}, \code{Kondo/FixedEdge.lean}, \code{Kondo/FixedField.lean}, \code{Kondo/FixedVariance.lean}, \code{Kondo/FixedJoint.lean}, \code{Kondo/FixedTransition.lean}, \code{Kondo/FixedFrontier.lean} \\
\S\ref{sec:neel} & Discrete Poisson transfer, \(T = 0\) cubic N\'eel order, fluctuation upgrade, Duhamel susceptibility & \code{Kondo/Bragg*.lean}, \code{Kondo/FixedGround.lean}, \code{Kondo/FixedThermal.lean}, \code{Kondo/Fluct*.lean}, \code{Kondo/CubeFluctuations.lean}, \code{Kondo/FixedAmplitude.lean}, \code{Kondo/Neel*.lean}, \code{Kondo/FixedTails.lean}, \code{Kondo/FixedNeel.lean}, \code{Kondo/FixedNeelLimit.lean}, \code{Kondo/Kubo*.lean}, \code{Kondo/CubeLinearResponse.lean}, \code{Kondo/CubeSusceptibilityLimit.lean}, \code{Kondo/FixedSusceptibility.lean} \\
\S\ref{sec:envelope} & Exact \(g = 0\) decoupling, \(T m^2 \le 0.141 g^2\) envelope, Golden--Thompson MGF, zero-field crossings & \code{Kondo/MomentCost*.lean}, \code{Kondo/SpinDecoupling.lean}, \code{Kondo/FixedEnvelope.lean}, \code{Kondo/FixedLevel.lean}, \code{Kondo/Golden*.lean}, \code{Kondo/Measurement*.lean}, \code{Kondo/CubeMagneticTail.lean}, \code{Kondo/CubeZeroField.lean}, \code{Kondo/CubeMeasurement.lean}, \code{Kondo/FixedEvents.lean}, \code{Kondo/FixedCrossing.lean} \\
\S\ref{sec:canonical} & Shifted RP lower bound, Gaussian KMS/Lieb--Robinson upper bound, reverse comparison, ensemble equivalence & \code{Kondo/Bell*.lean}, \code{Kondo/Lieb*.lean}, \code{Kondo/Pinch*.lean}, \code{Kondo/CubeChargeWindow.lean}, \code{Kondo/FixedCanonical.lean}, \code{Kondo/Surge*.lean}, \code{Kondo/Harbor*.lean}, \code{Kondo/CubeSpinComparison.lean}, \code{Kondo/FixedCanonicalHigh.lean}, \code{Kondo/CubeSpinLimits.lean}, \code{Kondo/FixedCanonicalNeel.lean}, \code{Kondo/CubeThermalTails.lean}, \code{Kondo/FixedCanonicalLimit.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Verification record and fingerprints}\label{subsec:verif-record}

All 2,740 Lean source files (aggregate Lean SHA-256 \code{7c11ef9b...}), the three pinned toolchain and Lake manifests (\code{lean-toolchain}, \code{lakefile.toml}, \code{lake-manifest.json}), and \code{comparator.json} are preserved byte-identically from an isolated x86-64 Linux verification run inside a 16-vCPU, 32-GiB cgroup container starting from an empty \code{.lake/build} directory (archived in \nolinkurl{docs/verification/clean-fixed156.log} and \nolinkurl{docs/verification/parallel-fixed156.log} of \code{kondo-fixed-u-lean}, 2026-12-29 UTC); together with the remaining 9 metadata, license, workflow, and script files, all 2,753 verification inputs are indexed in \nolinkurl{docs/verification/sources.sha256} (manifest SHA-256 \code{149ffe0d...}):
\begin{itemize}
  \item \emph{Full build and declaration audit (\code{scripts/check.sh}).} Verified acyclicity and full reachability of all 2,736 \code{Kondo/} modules from \code{Solution} (0 unused modules); built \code{Challenge} (expected \code{sorry} warnings exclusively at the 156 theorem slots) and all 2,737 \code{Solution} modules with zero warnings; verified via \code{Axioms.lean} that all 337 queried declarations (all 156 public theorems and 181 named model declarations) depend solely on subsets of \code{[propext, Classical.choice, Quot.sound]}; and audited all 21,078 kernel declarations in \code{Solution} (17,136 theorems, 3,438 definitions), exact type equality across all 156 theorem slots, and all 181 named model declarations via \code{scripts/Interface.lean}.
  \item \emph{Dual-kernel comparator replay (\code{scripts/compare.sh}).} Inside \code{bubblewrap}, both the pinned independent checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--verified}, binary SHA-256 \code{ef7244959fe53aa8...}, accepting 84,168 exported declarations) and Lean~4.36.0's default kernel independently accepted \code{Solution}. Combined active elapsed wall time across the clean single-worker start (3,306~s, 1,710 modules) and 12-worker completion (1,646~s, remaining 1,026 modules plus full checks) was 4,952~s, with cgroup peak memory 16,884,117,504 bytes (15.72~GiB) and single-process peak RSS 7.80~GiB.
  \item \emph{Static contract and rendering validation.} The standalone repository passes \code{python3 -B scripts/check.py --manifest}, \code{scripts/deps.py}, verbatim official Apache-2.0 \code{LICENSE} verification (SHA-256 \code{cfc7749b96f63bd3...}), and a separate Verso rendering audit across all 329 comparator entries (\code{docs/verification/render-fixed156.log}).
\end{itemize}


\clearpage
\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{0.16\baselineskip}
\interlinepenalty=10000

\bibitem{Doniach1977}
S.~Doniach,
\emph{The Kondo lattice and weak antiferromagnetism}.
Physica B+C \textbf{91}, 231--234 (1977).
\href{https://doi.org/10.1016/0378-4363(77)90190-5}{doi:10.1016/0378-4363(77)90190-5}.

\bibitem{Tsunetsugu1997RMP}
H.~Tsunetsugu, M.~Sigrist and K.~Ueda,
\emph{The ground-state phase diagram of the one-dimensional Kondo lattice model}.
Reviews of Modern Physics \textbf{69}, 809--864 (1997).
\href{https://doi.org/10.1103/RevModPhys.69.809}{doi:10.1103/RevModPhys.69.809}.

\bibitem{Coleman2007}
P.~Coleman,
\emph{Heavy fermions: Electrons at the edge of magnetism}.
In \emph{Handbook of Magnetism and Advanced Magnetic Materials},
Vol.~1, Wiley, 95--148 (2007).
\href{https://doi.org/10.1002/9780470022184.hmm105}{doi:10.1002/9780470022184.hmm105}.

\bibitem{Lieb1989}
E.~H.~Lieb,
\emph{Two theorems on the Hubbard model}.
Physical Review Letters \textbf{62}, 1201--1204 (1989);
Erratum, Physical Review Letters \textbf{62}, 1927 (1989).
\href{https://doi.org/10.1103/PhysRevLett.62.1201}{doi:10.1103/PhysRevLett.62.1201},
\href{https://doi.org/10.1103/PhysRevLett.62.1927.5}{doi:10.1103/PhysRevLett.62.1927.5}.

\bibitem{Ueda1992}
K.~Ueda, H.~Tsunetsugu and M.~Sigrist,
\emph{Singlet ground state of the periodic Anderson model at half filling: A rigorous result}.
Physical Review Letters \textbf{68}, 1030--1033 (1992).
\href{https://doi.org/10.1103/PhysRevLett.68.1030}{doi:10.1103/PhysRevLett.68.1030}.

\bibitem{Yanagisawa1995}
T.~Yanagisawa and Y.~Shimoi,
\emph{Ground state of the Kondo--Hubbard model at half filling}.
Physical Review Letters \textbf{74}, 4939--4942 (1995);
Erratum, Physical Review Letters \textbf{76}, 556 (1996).
\href{https://doi.org/10.1103/PhysRevLett.74.4939}{doi:10.1103/PhysRevLett.74.4939},
\href{https://doi.org/10.1103/PhysRevLett.76.556}{doi:10.1103/PhysRevLett.76.556}.

\bibitem{Yanagisawa1995SP}
T.~Yanagisawa and Y.~Shimoi,
\emph{Spin-reflection positivity of the Kondo lattice at half-filling}.
Preprint, \href{https://arxiv.org/abs/cond-mat/9512160}{arXiv:cond-mat/9512160} (1995).

\bibitem{Shen1996}
S.-Q.~Shen,
\emph{Total spin and antiferromagnetic correlation in the Kondo model}.
Physical Review B \textbf{53}, 14252--14261 (1996).
\href{https://doi.org/10.1103/PhysRevB.53.14252}{doi:10.1103/PhysRevB.53.14252}.

\bibitem{Tsunetsugu1997}
H.~Tsunetsugu,
\emph{Rigorous results for half-filled Kondo lattices}.
Physical Review B \textbf{55}, 3042--3045 (1997).
\href{https://doi.org/10.1103/PhysRevB.55.3042}{doi:10.1103/PhysRevB.55.3042}.

\bibitem{Miyao2021}
T.~Miyao and H.~Tominaga,
\emph{Electron--phonon interaction in Kondo lattice systems}.
Annals of Physics \textbf{429}, 168467 (2021).
\href{https://doi.org/10.1016/j.aop.2021.168467}{doi:10.1016/j.aop.2021.168467}.

\bibitem{Ruderman1954}
M.~A.~Ruderman and C.~Kittel,
\emph{Indirect exchange coupling of nuclear magnetic moments by conduction electrons}.
Physical Review \textbf{96}, 99--102 (1954).
\href{https://doi.org/10.1103/PhysRev.96.99}{doi:10.1103/PhysRev.96.99}.

\bibitem{Kasuya1956}
T.~Kasuya,
\emph{A theory of metallic ferro- and antiferromagnetism on Zener's model}.
Progress of Theoretical Physics \textbf{16}, 45--57 (1956).
\href{https://doi.org/10.1143/PTP.16.45}{doi:10.1143/PTP.16.45}.

\bibitem{Yosida1957}
K.~Yosida,
\emph{Magnetic properties of Cu--Mn alloys}.
Physical Review \textbf{106}, 893--898 (1957).
\href{https://doi.org/10.1103/PhysRev.106.893}{doi:10.1103/PhysRev.106.893}.

\bibitem{Saremi2007}
S.~Saremi,
\emph{RKKY in half-filled bipartite lattices: Graphene as an example}.
Physical Review B \textbf{76}, 184430 (2007).
\href{https://doi.org/10.1103/PhysRevB.76.184430}{doi:10.1103/PhysRevB.76.184430}.

\bibitem{Peters2007}
R.~Peters and T.~Pruschke,
\emph{Magnetic phases in the correlated Kondo-lattice model}.
Physical Review B \textbf{76}, 245101 (2007).
\href{https://doi.org/10.1103/PhysRevB.76.245101}{doi:10.1103/PhysRevB.76.245101}.

\bibitem{Kaneko2026}
T.~Kaneko, R.~Hirabayashi and Y.~Akagi,
\emph{Interaction-enhanced antiferromagnetic correlations in a Kondo ladder with a gapped band structure}.
Preprint, \href{https://arxiv.org/abs/2610.31142}{arXiv:2610.31142} (2026).

\bibitem{Misaki2026}
K.~Misaki,
\emph{Electron-mediated N\'eel order and singlet insulator gaps in pure half-filled Kondo lattices}.
\href{https://hexagonmath.org/2612.08655}{Hexagon 2612.08655} (2026).
Lean~4 formalization \href{https://github.com/takkyu2/kondo-qpt-lean}{\code{kondo-qpt-lean}},
Zenodo \href{https://doi.org/10.5281/zenodo.25667881}{doi:10.5281/zenodo.25667881}.

\bibitem{Lieb1994}
E.~H.~Lieb,
\emph{Flux phase of the half-filled band}.
Physical Review Letters \textbf{73}, 2158--2161 (1994).
\href{https://doi.org/10.1103/PhysRevLett.73.2158}{doi:10.1103/PhysRevLett.73.2158}.

\bibitem{Macris1996}
N.~Macris and B.~Nachtergaele,
\emph{On the flux phase conjecture at half-filling: an improved proof}.
Journal of Statistical Physics \textbf{85}, 745--761 (1996).
\href{https://doi.org/10.1007/BF02199361}{doi:10.1007/BF02199361}.

\bibitem{Huang2020}
Y.~Huang, H.~Guo, J.~Maciejko, R.~T.~Scalettar and S.~Feng,
\emph{Antiferromagnetic transitions of Dirac fermions in three dimensions}.
Physical Review B \textbf{102}, 155152 (2020).
\href{https://doi.org/10.1103/PhysRevB.102.155152}{doi:10.1103/PhysRevB.102.155152}.

\bibitem{Lean4}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28},
Lecture Notes in Computer Science \textbf{12699}, Springer, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{Mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{Giuliani2009}
A.~Giuliani and V.~Mastropietro,
\emph{Rigorous construction of ground state correlations in graphene: renormalization of the velocities and Ward identities}.
Physical Review B \textbf{79}, 201403(R) (2009);
Erratum, Physical Review B \textbf{82}, 199901 (2010).
\href{https://doi.org/10.1103/PhysRevB.79.201403}{doi:10.1103/PhysRevB.79.201403},
\href{https://doi.org/10.1103/PhysRevB.82.199901}{doi:10.1103/PhysRevB.82.199901}.

\bibitem{Giuliani2010}
A.~Giuliani and V.~Mastropietro,
\emph{The two-dimensional Hubbard model on the honeycomb lattice}.
Communications in Mathematical Physics \textbf{293}, 301--346 (2010).
\href{https://doi.org/10.1007/s00220-009-0910-5}{doi:10.1007/s00220-009-0910-5}.

\bibitem{Kashima2016}
Y.~Kashima,
\emph{Renormalization group analysis of multi-band many-electron systems at half-filling}.
\href{https://www.ms.u-tokyo.ac.jp/journal/abstract/jms230101.html}{Journal of Mathematical Sciences, the University of Tokyo \textbf{23}, 1--288 (2016)}.
\href{https://arxiv.org/abs/1405.0655}{arXiv:1405.0655}.

\bibitem{Kashima2017}
Y.~Kashima,
\emph{The zero-temperature limit of the free energy density in many-electron systems at half-filling}.
\href{https://www.ms.u-tokyo.ac.jp/journal/abstract/jms240101.html}{Journal of Mathematical Sciences, the University of Tokyo \textbf{24}, 1--158 (2017)}.
\href{https://arxiv.org/abs/1508.07543}{arXiv:1508.07543}.

\bibitem{Pedra2008}
W.~A.~de~S.~Pedra and M.~Salmhofer,
\emph{Determinant bounds and the Matsubara UV problem of many-fermion systems}.
Communications in Mathematical Physics \textbf{282}, 797--818 (2008).
\href{https://doi.org/10.1007/s00220-008-0463-z}{doi:10.1007/s00220-008-0463-z}.

\bibitem{Bru2017}
J.-B.~Bru and W.~de~Siqueira Pedra,
\emph{Universal bounds for large determinants from non-commutative H\"older inequalities in fermionic constructive quantum field theory}.
Mathematical Models and Methods in Applied Sciences \textbf{27}, 1963--1992 (2017).
\href{https://doi.org/10.1142/S0218202517500361}{doi:10.1142/S0218202517500361}.

\bibitem{Frohlich1976}
J.~Fr\"ohlich, B.~Simon and T.~Spencer,
\emph{Infrared bounds, phase transitions and continuous symmetry breaking}.
Communications in Mathematical Physics \textbf{50}, 79--95 (1976).
\href{https://doi.org/10.1007/BF01608557}{doi:10.1007/BF01608557}.

\bibitem{Dyson1978}
F.~J.~Dyson, E.~H.~Lieb and B.~Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}.
Journal of Statistical Physics \textbf{18}, 335--383 (1978).
\href{https://doi.org/10.1007/BF01106729}{doi:10.1007/BF01106729}.

\bibitem{Frohlich1978}
J.~Fr\"ohlich, R.~Israel, E.~H.~Lieb and B.~Simon,
\emph{Phase transitions and reflection positivity. I. General theory and long range lattice models}.
Communications in Mathematical Physics \textbf{62}, 1--34 (1978).
\href{https://doi.org/10.1007/BF01940327}{doi:10.1007/BF01940327}.

\bibitem{GotoKoma2026}
Y.~Goto and T.~Koma,
\emph{Antiferromagnetic long-range order in a lattice fermion model}.
Journal of Statistical Physics \textbf{193}, 170 (2026).
\href{https://doi.org/10.1007/s10955-026-03730-y}{doi:10.1007/s10955-026-03730-y}.

\bibitem{Kennedy1988AF}
T.~Kennedy, E.~H.~Lieb and B.~S.~Shastry,
\emph{Existence of N\'eel order in some spin-1/2 Heisenberg antiferromagnets}.
Journal of Statistical Physics \textbf{53}, 1019--1030 (1988).
\href{https://doi.org/10.1007/BF01023854}{doi:10.1007/BF01023854}.

\bibitem{Chadha2026}
N.~Chadha, T.~Wang, P.~A.~Nosov, M.~G.~Scheer and E.~Khalaf,
\emph{Establishing N\'eel order in the square-lattice antiferromagnetic Heisenberg model: a bootstrap proof}.
Preprint, \href{https://arxiv.org/abs/2611.03241}{arXiv:2611.03241} (2026).

\bibitem{Koma1993}
T.~Koma and H.~Tasaki,
\emph{Symmetry breaking and long range order in Heisenberg antiferromagnets}.
Physical Review Letters \textbf{70}, 93--95 (1993).
\href{https://doi.org/10.1103/PhysRevLett.70.93}{doi:10.1103/PhysRevLett.70.93}.

\bibitem{Harris1967}
A.~B.~Harris,
\emph{Bounds for certain thermodynamic averages}.
Journal of Mathematical Physics \textbf{8}, 1044--1045 (1967).
\href{https://doi.org/10.1063/1.1705312}{doi:10.1063/1.1705312}.

\bibitem{Lenci2005}
M.~Lenci and L.~Rey-Bellet,
\emph{Large deviations in quantum lattice systems: one-phase region}.
Journal of Statistical Physics \textbf{119}, 715--746 (2005).
\href{https://doi.org/10.1007/s10955-005-3015-3}{doi:10.1007/s10955-005-3015-3}.

\bibitem{Golden1965}
S.~Golden,
\emph{Lower bounds for the Helmholtz function}.
Physical Review \textbf{137}, B1127--B1128 (1965).
\href{https://doi.org/10.1103/PhysRev.137.B1127}{doi:10.1103/PhysRev.137.B1127}.

\bibitem{Thompson1965}
C.~J.~Thompson,
\emph{Inequality with applications in statistical mechanics}.
Journal of Mathematical Physics \textbf{6}, 1812--1813 (1965).
\href{https://doi.org/10.1063/1.1704727}{doi:10.1063/1.1704727}.

\bibitem{Dobrushin1977}
R.~L.~Dobrushin and B.~Tirozzi,
\emph{The central limit theorem and the problem of equivalence of ensembles}.
Communications in Mathematical Physics \textbf{54}, 173--192 (1977).
\href{https://doi.org/10.1007/BF01614136}{doi:10.1007/BF01614136}.

\bibitem{Wang2017}
Z.~Wang, F.~F.~Assaad and F.~Parisen Toldin,
\emph{Finite-size effects in canonical and grand-canonical quantum Monte Carlo simulations for fermions}.
Physical Review E \textbf{96}, 042131 (2017).
\href{https://doi.org/10.1103/PhysRevE.96.042131}{doi:10.1103/PhysRevE.96.042131}.

\bibitem{Brandao2015}
F.~G.~S.~L.~Brand\~ao and M.~Cramer,
\emph{Equivalence of statistical mechanical ensembles for non-critical quantum systems}.
Preprint, \href{https://arxiv.org/abs/1502.03263}{arXiv:1502.03263} (2015).

\bibitem{Tasaki2018}
H.~Tasaki,
\emph{On the local equivalence between the canonical and the microcanonical ensembles for quantum spin systems}.
Journal of Statistical Physics \textbf{172}, 905--926 (2018).
\href{https://doi.org/10.1007/s10955-018-2077-y}{doi:10.1007/s10955-018-2077-y}.

\bibitem{Cramer2026}
M.~Cramer, F.~G.~S.~L.~Brand\~ao, M.~Gu\c{t}\u{a}, \'A.~M.~Alhambra and M.~Scandi,
\emph{A Berry--Esseen bound for quantum lattice systems}.
Preprint, \href{https://arxiv.org/abs/2605.03829}{arXiv:2605.03829} (2026).

\bibitem{KuboKishi1990}
K.~Kubo and T.~Kishi,
\emph{Rigorous bounds on the susceptibilities of the Hubbard model}.
Physical Review B \textbf{41}, 4866--4868 (1990).
\href{https://doi.org/10.1103/PhysRevB.41.4866}{doi:10.1103/PhysRevB.41.4866}.

\bibitem{Lieb1972}
E.~H.~Lieb and D.~W.~Robinson,
\emph{The finite group velocity of quantum spin systems}.
Communications in Mathematical Physics \textbf{28}, 251--257 (1972).
\href{https://doi.org/10.1007/BF01645779}{doi:10.1007/BF01645779}.

\bibitem{Hastings2004}
M.~B.~Hastings,
\emph{Decay of correlations in Fermi systems at nonzero temperature}.
Physical Review Letters \textbf{93}, 126402 (2004).
\href{https://doi.org/10.1103/PhysRevLett.93.126402}{doi:10.1103/PhysRevLett.93.126402}.

\bibitem{Nachtergaele2018}
B.~Nachtergaele, R.~Sims and A.~Young,
\emph{Lieb--Robinson bounds, the spectral flow, and stability of the spectral gap for lattice fermion systems}.
In \emph{Mathematical Problems in Quantum Physics},
Contemporary Mathematics \textbf{717}, American Mathematical Society, 93--115 (2018).
\href{https://doi.org/10.1090/conm/717/14443}{doi:10.1090/conm/717/14443}.

\bibitem{Langmann2025}
E.~Langmann and J.~Lenells,
\emph{Universality of mean-field antiferromagnetic order in an anisotropic 3D Hubbard model at half-filling}.
Journal of Statistical Physics \textbf{192}, 10 (2025).
\href{https://doi.org/10.1007/s10955-024-03390-w}{doi:10.1007/s10955-024-03390-w}.

\bibitem{Mishra2026}
A.~Mishra and A.~Senthilkumar,
\emph{N\'eel order at strong coupling in the half-filled Hubbard model}.
Preprint, \href{https://arxiv.org/abs/2612.23527}{arXiv:2612.23527} (2026).

\bibitem{Matsushita1996}
Y.~Matsushita, R.~Shiina and C.~Ishii,
\emph{Spin-wave excitations of half-filled Kondo lattice model}.
Solid State Communications \textbf{97}, 71--74 (1996).
\href{https://doi.org/10.1016/0038-1098(95)00316-9}{doi:10.1016/0038-1098(95)00316-9}.

\bibitem{Gorshkov2010}
A.~V.~Gorshkov, M.~Hermele, V.~Gurarie, C.~Xu, P.~S.~Julienne, J.~Ye, P.~Zoller, E.~Demler, M.~D.~Lukin and A.~M.~Rey,
\emph{Two-orbital \(SU(N)\) magnetism with ultracold alkaline-earth atoms}.
Nature Physics \textbf{6}, 289--295 (2010).
\href{https://doi.org/10.1038/nphys1535}{doi:10.1038/nphys1535}.

\bibitem{Ono2021}
K.~Ono, Y.~Amano, T.~Higomoto, Y.~Saito and Y.~Takahashi,
\emph{Observation of spin-exchange dynamics between itinerant and localized \({}^{171}\mathrm{Yb}\) atoms}.
Physical Review A \textbf{103}, L041303 (2021).
\href{https://doi.org/10.1103/PhysRevA.103.L041303}{doi:10.1103/PhysRevA.103.L041303}.

\bibitem{Miyake2013}
H.~Miyake, G.~A.~Siviloglou, C.~J.~Kennedy, W.~C.~Burton and W.~Ketterle,
\emph{Realizing the Harper Hamiltonian with laser-assisted tunneling in optical lattices}.
Physical Review Letters \textbf{111}, 185302 (2013);
Publisher's Note, Physical Review Letters \textbf{111}, 199903 (2013).
\href{https://doi.org/10.1103/PhysRevLett.111.185302}{doi:10.1103/PhysRevLett.111.185302},
\href{https://doi.org/10.1103/PhysRevLett.111.199903}{doi:10.1103/PhysRevLett.111.199903}.

\bibitem{Aidelsburger2013}
M.~Aidelsburger, M.~Atala, M.~Lohse, J.~T.~Barreiro, B.~Paredes and I.~Bloch,
\emph{Realization of the Hofstadter Hamiltonian with ultracold atoms in optical lattices}.
Physical Review Letters \textbf{111}, 185301 (2013).
\href{https://doi.org/10.1103/PhysRevLett.111.185301}{doi:10.1103/PhysRevLett.111.185301}.

\bibitem{Mazurenko2017}
A.~Mazurenko, C.~S.~Chiu, G.~Ji, M.~F.~Parsons, M.~Kan\'asz-Nagy, R.~Schmidt, F.~Grusdt, E.~Demler, D.~Greif and M.~Greiner,
\emph{A cold-atom Fermi--Hubbard antiferromagnet}.
Nature \textbf{545}, 462--466 (2017).
\href{https://doi.org/10.1038/nature22362}{doi:10.1038/nature22362}.

\bibitem{Assaad1999}
F.~F.~Assaad,
\emph{Quantum Monte Carlo simulations of the half-filled two-dimensional Kondo lattice model}.
Physical Review Letters \textbf{83}, 796--799 (1999).
\href{https://doi.org/10.1103/PhysRevLett.83.796}{doi:10.1103/PhysRevLett.83.796}.

\bibitem{Feldbacher2002}
M.~Feldbacher, C.~Jurecka, F.~F.~Assaad and W.~Brenig,
\emph{Single-hole dynamics in the half-filled two-dimensional Kondo--Hubbard model}.
Physical Review B \textbf{66}, 045103 (2002).
\href{https://doi.org/10.1103/PhysRevB.66.045103}{doi:10.1103/PhysRevB.66.045103}.

\bibitem{Faye2018}
J.~P.~L.~Faye, M.~N.~Kiselev, P.~Ram, B.~Kumar and D.~S\'en\'echal,
\emph{Phase diagram of the Hubbard--Kondo lattice model from the variational cluster approximation}.
Physical Review B \textbf{97}, 235151 (2018).
\href{https://doi.org/10.1103/PhysRevB.97.235151}{doi:10.1103/PhysRevB.97.235151}.

\bibitem{Shi1995}
Z.-P.~Shi, R.~R.~P.~Singh, M.~P.~Gelfand and Z.~Wang,
\emph{Phase transitions in the symmetric Kondo-lattice model in two and three dimensions}.
Physical Review B \textbf{51}, 15630--15633 (1995).
\href{https://doi.org/10.1103/PhysRevB.51.15630}{doi:10.1103/PhysRevB.51.15630}.

\bibitem{Zheng2003}
W.~Zheng and J.~Oitmaa,
\emph{Zero-temperature series expansions for the Kondo lattice model at half filling}.
Physical Review B \textbf{67}, 214406 (2003).
\href{https://doi.org/10.1103/PhysRevB.67.214406}{doi:10.1103/PhysRevB.67.214406}.

\bibitem{Zhong2013}
Y.~Zhong, K.~Liu, Y.-F.~Wang, Y.-Q.~Wang and H.-G.~Luo,
\emph{Half-filled Kondo lattice on the honeycomb lattice}.
The European Physical Journal B \textbf{86}, 195 (2013).
\href{https://doi.org/10.1140/epjb/e2013-31091-7}{doi:10.1140/epjb/e2013-31091-7}.

\bibitem{Raczkowski2022}
M.~Raczkowski, B.~Danu and F.~F.~Assaad,
\emph{Breakdown of heavy quasiparticles in a honeycomb Kondo lattice: a quantum Monte Carlo study}.
Physical Review B \textbf{106}, L161115 (2022).
\href{https://doi.org/10.1103/PhysRevB.106.L161115}{doi:10.1103/PhysRevB.106.L161115}.

\bibitem{Sato2018}
T.~Sato, F.~F.~Assaad and T.~Grover,
\emph{Quantum Monte Carlo simulation of frustrated Kondo lattice models}.
Physical Review Letters \textbf{120}, 107201 (2018).
\href{https://doi.org/10.1103/PhysRevLett.120.107201}{doi:10.1103/PhysRevLett.120.107201}.

\bibitem{Si2001}
Q.~Si, S.~Rabello, K.~Ingersent and J.~L.~Smith,
\emph{Locally critical quantum phase transitions in strongly correlated metals}.
Nature \textbf{413}, 804--808 (2001).
\href{https://doi.org/10.1038/35101507}{doi:10.1038/35101507}.

\end{thebibliography}
\end{document}